\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks,	linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}

\usepackage{bookmark}
\bookmarksetup{depth=2,open,openlevel=1}
\hypersetup{pdfauthor={JiaRui Fei},pdftitle={Affine cluster tensor products and their fusion degenerations}}
\numberwithin{equation}{section}
\allowdisplaybreaks

\newcommand{\op}[1]{\operatorname{#1}}
\newcommand{\mb}[1]{\mathbb{#1}}
\newcommand{\mc}[1]{\mathcal{#1}}
\newcommand{\mf}[1]{\mathfrak{#1}}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\g}{\mf{g}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mc{A}}
\newcommand{\OO}{\mc{O}}
\newcommand{\LL}{\mc{L}}
\newcommand{\CC}{\mb{C}}
\newcommand{\ZZ}{\mb{Z}}
\newcommand{\QQ}{\mb{Q}}
\newcommand{\s}{\mathbf s}
\newcommand{\bt}{\mathbf t}
\newcommand{\ee}{\mathbf e}
\newcommand{\up}{\mc{U}}
\newcommand{\midalg}{\operatorname{Mid}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ch}{\operatorname{ch}}

\begin{document}
\renewcommand{\S}{\ensuremath{\mathsection}}

\title[Affine cluster tensor products]{Affine Cluster Tensor Products\\and Their Fusion Degenerations}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No. 12571038)}

\date{}
\dedicatory{}

\begin{abstract}
We determine the spectral parameters selected by full amalgamation of Kirillov--Reshetikhin seeds in every affine type. Each quantum loop module keeps its original spectral center. The tensor product isomorphism preserves the crystal lattice and restricts to an inclusion of Laurent forms. In the classical limit the dual of the glued module is a tensor product of fusion products, one at each support point. We compute the vanishing orders of the specialized denominator of the exchange determinant from coenergy. At each cut we classify the common prime divisors of the joining variables and give a minimal set of generators for the ring of functions regular off these divisors. For two columns in type $A$ we determine the invariant factors over the Laurent ring.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
% !TeX spellcheck = en_GB 

\section*{Introduction}

A tensor product of quantum loop modules can become reducible when
we change the relative spectral parameter \cite[\S\S4.7--4.11]{CP91}.
The tensor product of the crystals does not determine that parameter.
Which value does a cluster realization select?

A \emph{full amalgamation} joins two seeds along every affine color.
For seeds admitting reddening and exact boundary pairs with matching
Cartan data and symmetrizers, it realizes the tensor product crystal
\cite[Theorems~2.3, 5.3 and~6.2]{CT}. On finite-dimensional homogeneous
components Fei and Liu construct a quantum tensor product isomorphism
by normalized multiplication and prove absolute simplicity when the
factor crystals are connected \cite[Theorem~10.5 and Corollary~10.6]{QT}.

For Kirillov--Reshetikhin (KR) seeds we prove that each factor keeps
its \emph{spectral center}, the parameter about which its Drinfeld
string is symmetric. The isomorphism restricts to an inclusion of
Laurent forms. Upon specialization at $v=1$ this inclusion loses
rank precisely when two factors of positive width have the same
support point.

We treat every finite node in every affine type. We use the translated
seeds of \cite{KR} in untwisted type and the transposed seeds in
$A_{2n-1}^{(2)},D_{n+1}^{(2)},E_6^{(2)},D_4^{(3)}$.
At the ends of finite type $A$ all variables are frozen. We prove
exactness after the first gluing, reddening and simultaneous splitting
(Proposition~\ref{lem:tropical-iteration}). For $A_{2n}^{(2)}$ we
construct exact seeds at every node (Theorem~\ref{thm:even}). At
the spin node for $n\ge2$ we glue two $C_n^{(1)}$ evaluation
seeds. Fusion forces the two highest weight variables to have equal
exchange rows in a common chart. We merge them and rescale the matrix.

\smallskip\noindent\textbf{The quantum loop module.}
Fix an ordered list of finite nodes $r_1,\ldots,r_m$, allowing repetitions and any parenthesization. The \emph{width} is the degree in the Cartan algebra of the chosen seed. At the spin node of $A_{2n}^{(2)}$, width $s$ corresponds to Cartan degree $2s$ in the realization of \cite[\S2.6]{KR}. On the full amalgamation we use the tuple $\s=(s_1,\ldots,s_m)$ of widths.

In each width we take the span of the regular quantum theta functions
on a compatible coefficient extension and identify vectors related
by normalized translations of the auxiliary exponents.
The boundary operators make this quotient a quantum loop module
\cite[Proposition~2.1 and \S10]{QT}. We call it the
\emph{quantum boundary module} (Section~\ref{sec:action}).
The theta vectors span its \emph{Laurent form} over
$\A=\QQ[w^{\pm1}]$, where $w=v^{1/N}$ for the quantum parameter
$v$ and $N$ as in Section~\ref{sec:data}. The \emph{global
cluster basis} of \cite{FL} gives a second basis of this form by
integral bar-invariant lifts of the common crystal basis.

Write $C_{r,s}$ for the module of a single seed at node $r$ in width $s\ge0$, and $Q_{\s}$ for that of the full amalgamation. Let $\eta_r=\omega_r$, the $r$th finite fundamental weight, except at the spin node of $A_{2n}^{(2)}$, where $\eta_n=2\omega_n$. The \emph{tops} are the unique theta vectors of weights $s\eta_r$ and $\lambda_{\s}=\sum_p s_p\eta_{r_p}$, respectively. The \emph{top functional} takes value one on the top and vanishes on all other weight spaces.

\begin{mainthm}\label{main:quantum}
For $s>0$, $C_{r,s}$ is a KR module with spectral center $b_r$ independent of $s$. In untwisted type $b_r/b_j=o(r)/o(j)$ for any sign assignment $o$ taking opposite values at adjacent finite nodes. There is a unique isomorphism of quantum loop modules
\[ \Psi_{\s}:\bigotimes_{p=1}^m C_{r_p,s_p}\longrightarrow Q_{\s} \]
sending the tensor of the tops to the top. Both modules are absolutely simple. The map identifies the upper tensor crystal lattice with the lattice generated by Kashiwara paths from the top. This lattice, its bar conjugate and the Laurent form of $Q_{\s}$ form a balanced triple. The global cluster basis descends to the upper global basis of this triple.

The negative divided powers generate the transpose dual of the Laurent form of $Q_{\s}$ from the top functional. In particular, $\Psi_{\s}$ embeds the tensor product of the factor Laurent forms into the Laurent form of $Q_{\s}$.
\end{mainthm}

The affine product rule and translation of the auxiliary exponents each contribute a rotation. Between distinct positions these rotations cancel. Within one position they place the shorter strings consecutively. Write $V(z)$ for rotation by $z$, which multiplies $E_0,F_0$ by $z,z^{-1}$, respectively. It multiplies $b_r$ by $z^{\nu_r}$, where $\nu_r$ is the order of the stabilizer of a vertex over $r$ in the diagram folding, equal to one in untwisted type. For positive widths $a,b$ we obtain a surjection
\[ C_{r,a}(\widehat q_r^{\,b})\otimes C_{r,b}(\widehat q_r^{-a})\longrightarrow C_{r,a+b}, \]
where $\widehat q_r=v^{d_r/\nu_r}$ for the translated and transposed seeds, with $d_i$ the primitive symmetrizers, and $\widehat q_r=v^2$ throughout $A_{2n}^{(2)}$. Theorem~\ref{thm:module} treats arbitrary subdivisions. Simultaneous splitting places all factor tops in one cluster (Lemma~\ref{lem:common}). Maximal raises over residue fields give cyclicity of the dual (Theorem~\ref{thm:dual}) and equality of the quantum upper and middle algebras on the compatible extension (Corollary~\ref{cor:quantumupper}).

\smallskip\noindent\textbf{Fusion at the support points.}
At $w=1$ the Laurent form specializes to the width component $M_{\s}$ of the classical middle algebra. Write $M_{\s}^{\vee}$ for its contragredient dual twisted by opposition. If $e$ is the order of the diagram automorphism defining the loop algebra, we measure support in the invariant coordinate $t^e$ for the loop variable $t$. At $c\ne0$ a branch of $t^e=c$ identifies local currents with ordinary currents of the covering Lie algebra. Denote this action by $\operatorname{sh}_c$, the graded KR module of the cover at zero by $K_{i,s}$, and Feigin--Loktev fusion by $*$.

\begin{mainthm}\label{main:fusion}
In the Chevalley normalization of Sections~\ref{sec:kr-support} and~\ref{sec:even-proof}, the support $c_r$ of a positive-width factor at $r$ is a sign. In untwisted type the signs alternate along the finite diagram. In the four transposed families let $p_*$ be the short node adjacent to a long node. Then
\[ c_r=(-1)^{(e/\nu_r)(\operatorname{dist}(p_*,r)+\nu_r-1)} . \]
In type $A_{2n}^{(2)}$ all $c_r=1$. For the lifts $\widehat r$ specified in Section~\ref{sec:kr-support} and Theorem~\ref{thm:even}, there is an isomorphism of loop modules
\[ M_{\s}^{\vee}\simeq \bigotimes_{c=\pm1}\operatorname{sh}_c\left(\mathop{*}_{p:\,c_{r_p}=c}K_{\widehat r_p,s_p}\right). \]
We omit zero widths and take an empty product to be trivial. With the normalization of Theorem~\ref{thm:fusion}, the transpose of multiplication sends the cyclic generator to the tensor of the two cyclic generators.

Outside type $A_{2n}^{(2)}$, the associated graded of $M_{\s}^{\vee}$ for total current degree is the fusion product of the whole list for the original affine type.
\end{mainthm}

Naoi \cite[Theorem~A(ii)]{Naoi} groups untwisted KR factors by
their limiting centers. Here the cluster algebra determines the
centers, the Laurent form and the multiplication maps. Each local
grading records coenergy on the covering crystal. Outside
$A_{2n}^{(2)}$, fusion in groups \cite[Proposition~9.2]{XM}
shows that the filtration by total current degree records coenergy
on the original crystal \cite[Theorem~A]{XM}. This filtration is
the specialization of the quantum filtration by the number of
occurrences of $E_0$ (Corollary~\ref{cor:strict}).
Theorem~\ref{thm:global} and Corollary~\ref{cor:even-equality}
determine when it agrees with the filtration by the sum of the local degrees.

For exact pairs with connected crystals and cyclic duals graded at a
common support point, Theorem~\ref{th:fusion} identifies the glued
dual with a fusion product at arbitrary distinct shifts.
For two factors, varying the relative rotation gives \emph{marked
multiplication}. At a collision the relative position of the current
and internal filtrations gives its Smith exponents (Lemma~\ref{lem:rees}).
Their sum is the vanishing order of the specialized denominator of the
quantum exchange determinant \cite[Theorem~4.4]{QR}. For KR factors
Theorem~\ref{thm:cut-det} computes this order in each weight as
a difference of first moments of coenergy.

\smallskip\noindent\textbf{The algebra at a cut.}
Cut the list into a nonempty prefix $L$ and a nonempty suffix $R$.
The frozen variables $x_h$ of $L$, one for each affine color $h$,
become mutable at the join. Let $A$ be the classical upper cluster
algebra of the full list. Write $\ell_p$ for its lowest weight
variable of width one at $p$ and zero elsewhere.
The ring of functions regular off the common zero locus of
the $x_h$ is $\mathcal N=\bigcap_h A[x_h^{-1}]$.

\begin{mainthm}\label{main:cut}
For each finite node $i$ let $P_i=\{p:r_p=i\}$. The common prime divisors of the $x_h$ are indexed by pairs $(i,S)$ with
\[ S\subseteq P_i,\qquad S\cap L\ne\varnothing,\qquad (P_i\cap R)\setminus S\ne\varnothing . \]
If $i$ occurs $a$ times on the left and $b$ times on the right, it contributes $(2^a-1)(2^b-1)$ divisors. The ratios $\ell_q/\ell_p$ with $p\in L,\ q\in R,\ r_p=r_q$ generate $\mathcal N$ over $A$, and no smaller set of generators suffices.
\end{mainthm}

Regular theta functions form a basis of $A$ (Corollary~\ref{thm:upper}).
Using matrix coefficients on a jet group, we construct a function
with a simple pole at just one prescribed common divisor
(Theorem~\ref{thm:kr-divisors}) and determine the width spaces
and loop invariants of $\mathcal N$ (Theorem~\ref{thm:ratios}).

\smallskip\noindent\textbf{Specialization of the tensor product.}
At $w=1$ the inclusion of Theorem~\ref{main:quantum} becomes
multiplication of the \emph{pure components}, each supported in one
position. Proposition~\ref{cor:rank} gives a sharp lower bound for its
rank. When the cover has type $A$, the rank is the product of the
dimensions of the highest weight summands at the occupied support points.

For $r\ge0$ let $\mathcal K_r$ consist of classical tensors admitting a lift $x$ such that $\Psi_{\s}(x)$ vanishes to order at least $r$ at $w=1$. Thus $\mathcal K_1$ is the kernel of multiplication. Section~\ref{sec:smith} computes the first obstruction to lifting by Poisson brackets. Let $V(\lambda)$ denote the simple finite-type module of highest weight $\lambda$.

\begin{mainthm}\label{main:columns}
Take two width-one columns of heights $1\le k\le l<n$ in type $A_{n-1}^{(1)}$. Set $q=v$, $a=\min(k,n-l)$ and $\lambda_t=\omega_{k-t}+\omega_{l+t}$, with $\omega_0=\omega_n=0$.
The inclusion of Laurent forms induced by $\Psi_{(1,1)}$ has invariant factors
\[ \prod_{j=1}^t\bigl(1-(-q)^{-(l-k+2j)}\bigr) \quad\text{with multiplicity}\quad \dim V(\lambda_t),\qquad 0\le t\le a. \]
For opposite parities multiplication at $q=1$ is an isomorphism. For equal parities $\mathcal K_{a+1}=0$ and, as $\mathfrak{sl}_n$-modules,
\[ \mathcal K_r/\mathcal K_{r+1}\simeq V(\lambda_r)\qquad(0\le r\le a). \]
\end{mainthm}

For two copies of the cone over $\operatorname{Gr}(2,4)$, multiplication in bidegree $(1,1)$ has rank $36$ for the finite gluing \cite[Theorem~3.3]{CT} and $20$ for the full gluing \cite[Example~10.8]{QT}. In the latter case the kernel has the adjoint module at order one and the trivial module at order two. Theorem~\ref{thm:smith} allows a variable relative parameter. Corollary~\ref{cor:columns-fusion} identifies the layers with the graded pieces of local fusion.

\section{Full amalgamations}\label{sec:data}

\subsection{Conventions}
Through Section~\ref{sec:cut-det} our KR factors are the translated and transposed seeds. We treat $A_{2n}^{(2)}$ in Sections~\ref{sec:even}--\ref{sec:even-proof}.

Let $\mathfrak a$ be a complex simple Lie algebra with a pinned diagram automorphism $\varsigma$ of order $e$. Write $\g=\mathfrak a^{\varsigma}$ and let $I_0$ be its set of simple nodes. We call $\mathfrak a$ the \emph{cover}. In untwisted type $e=1$. For the four transposed families the covers have types $A_{2n-1},D_{n+1},E_6,D_4$, respectively. The $o_i$ vertices over $i\in I_0$ form a single orbit and are pairwise nonadjacent. Each vertex in the orbit has stabilizer of order $\nu_i=e/o_i$.

Let $I=I_0\sqcup\{0\}$ index the affine diagram, $C=(c_{ij})$ its Cartan matrix, $d_i$ its relatively prime positive symmetrizers and $\delta=\sum_i a_i\alpha_i$ the null root. We have $a_0=1$. In the four transposed families $d_0=1$ and $d_i=\nu_i$ for $i\in I_0$. On level-zero weights modulo $\delta$ we write
\[ \bar\alpha_0=-\theta,\qquad \bar\alpha_i=\alpha_i\ (i\in I_0),\qquad (\bar\alpha_i,\mu)=d_i\wt_i(\mu), \]
where $\theta$ is the highest root for $e=1$ and the highest short root for $e>1$, and $\wt_i$ is the simple coroot coordinate. Write $\omega_r$ for the finite fundamental weights.

Let $U$ be the quantum loop algebra of this diagram. Set $q_i=v^{d_i}$ for $i\in I$ and $\widehat q_i=v^{d_i/\nu_i}$ for $i\in I_0$. For a Chevalley generator $X=E_i,F_i$ of color $i$ write $X^{(j)}=X^j/[j]_{q_i}!$. Here $[j]_q=(q^j-q^{-j})/(q-q^{-1})$ and $[j]_q!=\prod_{a=1}^j[a]_q$. Our coproduct is
\begin{equation}\label{eq:cop}
 \Delta E_i=E_i\otimes K_i^{-1}+1\otimes E_i,\qquad
 \Delta F_i=F_i\otimes1+K_i\otimes F_i.
\end{equation}
Here $K_i$ acts on weight $\mu$ by $q_i^{\wt_i(\mu)}$. We use upper crystal bases at $v=\infty$. Write $\widetilde e_i,\widetilde f_i$ for the Kashiwara operators and $\eps_i,\varphi_i$ for the raising and lowering lengths. On $x\otimes y$, raising acts on $x$ if $\eps_i(x)>\varphi_i(y)$ and on $y$ otherwise. Lowering acts on $x$ for $\eps_i(x)\ge\varphi_i(y)$ and on $y$ otherwise. Reversing the order of the factors gives the tensor convention of \cite[\S2.6]{KR}. A \emph{rotation} $V(b)$ multiplies $E_0,F_0$ on $V$ by $b,b^{-1}$, respectively.

A crystal is \emph{regular} if its restriction to every finite-type set of colors is a disjoint union of highest weight crystals. A vertex is \emph{extremal} if each of its Weyl translates lies at an end of every simple string. We use \emph{simple crystal} in the sense of \cite[Definition~4.9]{Kas}. Such a crystal is regular. Its extremal weights form a single Weyl orbit and have multiplicity one. Tensor products of simple crystals are simple and connected \cite[Lemmas~4.10--4.11]{Kas}.

Choose $w=v^{1/N}$, with $N$ sufficiently divisible to clear denominators in the forms below. We use the rings
\[ \A=\QQ[w^{\pm1}],\quad K=\QQ(w),\quad \A_\infty=\QQ[w^{-1}]_{(w^{-1})},\quad \OO=\CC[w^{\pm1}]_{(w-1)}. \]
Specialization at $v=1$ means setting $w=1$. By $U_\A$ we mean the divided-power form, and we use $U_R$ for its extension to a coefficient ring $R$. We keep the weight grading under specialization, even when distinct weights give the same torus eigenvalues. For Drinfeld polynomials we allow a splitting field.

\subsection{The seeds}\label{sec:seeds}

We follow the seed conventions of \cite{CT,QT}.
The rows of the exchange matrix $B$ correspond to mutable vertices and its columns to all vertices.
For frozen rows we use a skew-symmetrizable completion with $b_{uv}d_v=-b_{vu}d_u$, where the positive integers $d_u$ agree with the prescribed symmetrizers on the boundary. We ignore entries between frozen vertices.
Write $x_u$ for a chart variable and $e_u$ for its coordinate vector.
An \emph{integral tropical point} $b$ has a \emph{$g$-vector} $g(b)$ of integral coordinates in each chart, including the frozen coordinates.
With $g=g(b)$ and $[a]_+=\max(a,0)$, mutation at $k$ gives
\[ g'_k=-g_k,\qquad g'_j=g_j+[b_{kj}]_+g_k-b_{kj}[g_k]_+\quad(j\ne k). \]
A \emph{cluster monomial} $P$ is a monomial in the variables of one chart with all exponents nonnegative, including the frozen exponents. Its exponent vector there determines its $g$-vector $g(P)$ in every chart by mutation.

The \emph{upper cluster algebra} $\up(\Sigma)$ is the intersection of the chart rings, Laurent in the mutable variables and polynomial in the original frozen variables.
For a point with $g$-vector $g$, the \emph{principal lift} is the theta series with principal coefficients and initial exponent $(g,0)$, with zeros in the added coordinates.
The point is \emph{regular} if the principal lift is a Laurent polynomial and its specialization $\vartheta_g$ at principal coefficients one belongs to $\up(\Sigma)$.
The latter condition excludes poles at the original frozen variables.
The span of the regular theta functions is the \emph{regular middle algebra} $M=\midalg(\Sigma)$ \cite{GHKK,Theta}.
We use \emph{valuative independence} at each frozen divisor, meaning that the order of a nonzero finite linear combination of distinct theta functions is the minimum of their orders \cite[\S1]{Theta}.
In a principal lift, a term of \emph{charge} $n$, a nonnegative integral row on the mutable set, has projected exponent $g-nB$.
The lift is \emph{pointed} at $g$, meaning that its coefficient at charge zero is one.
The \emph{exchange degree} $[g]$ is the class of $g$ modulo the rational span of the exchange rows.
An \emph{exchange grading} is a linear map vanishing on those rows.
We use the column convention for principal coefficients, with top matrix $-B_{\rm mut,mut}^{\mathsf T}$.
A \emph{reddening sequence} is a mutation sequence that ends with the negative coordinate vectors as principal coefficient vectors, up to permutation.

A frozen vertex $i$ is a \emph{sink} when $b_{iu}\le0$ for all mutable $u$, and a \emph{source} when $b_{iu}\ge0$ for all such $u$.
For a sink $i$ and a source $j$, in their respective charts the boundary monomials are
\[ M_i=\prod_{u\ {\rm mutable}}x_u^{-b_{iu}},\qquad M_j^*=\prod_{u\ {\rm mutable}}x_u^{b_{ju}}. \]
An \emph{exact seed} has a reachable sink for every color $i$ and an \emph{exact source partner} $\sigma(i)$.
This means that a $\sigma(i)$-source chart is reachable and that $N_i:=M_{\sigma(i)}^*$ satisfies
\[ g(N_i)=e_i+e_{\sigma(i)}-g(M_i)\qquad\text{in an $i$-sink chart}. \]
When all frozen vertices are boundary vertices, $\sigma$ permutes them and preserves their symmetrizers by \cite[Theorem~6.8]{Theta}.
For $i\ne j$ the boundary Cartan entry $c_{ij}$ is minus the greatest exponent of $x_i$ in $M_j$ in an $i$-sink chart.
At $v=1$ the raising and lowering derivations in the two adapted charts are $M_i\partial_{x_i}$ and $N_i\partial_{x_{\sigma(i)}}$.
Their commutator defines a coroot grading $\wt_i$ that vanishes on every exchange row \cite[Theorems~6.5 and~6.8]{Theta}.
For a regular tropical point $b$ in a factor crystal, we have $\eps_i(b)=g_i(b)$ in an $i$-sink chart.
A raise, when defined, adds $\tau_i=g(M_i)-e_i$ to the $g$-vector, and $\varphi_i=\eps_i+\wt_i$ \cite[Theorems~7.1--7.2 and Corollary~7.7]{Theta}.

We amalgamate an ordered list of KR Cartan seeds at nodes $r_1,\ldots,r_m$ along a binary tree with these ordered leaves.
Our \emph{seed hypotheses} are as follows.
\begin{enumerate}
\item The frozen variables are the polynomial boundary variables indexed by $I$.
The factor has full mutable row rank and admits a reddening sequence. It is an exact seed with boundary Cartan matrix $C$, or one of the polynomial seeds $P_r$ of type $A$ described below.
The Cartan grading, called the \emph{width}, is an integer-valued exchange grading. It is nonnegative on the regular tropical points, positive on each frozen variable and zero on the raising shifts.
For $s>0$ the regular tropical points of width $s$ form the simple KR crystal $B^{r,s}$ of finite character $\ch W^{r,s}$, where $W^{r,s}$ denotes the corresponding KR module at any spectral center.
In width zero we require the one-element crystal $B^{r,0}$.
\item We match all colors with the same symmetrizing integers at each join. We use the full amalgamation of \cite[\S2]{CT} with the multipliers specified below.
\end{enumerate}

For the translated and transposed seeds write $k_i=a_i d_i/d_0$
for the comark and set $t_r=d_0\nu_r/d_r$.
In untwisted type $\nu_r=1$, so $t_r=d_0/d_r$ and
$x_i$ has width $t_r k_i$. For the translated seed $\Sigma_a$,
$a\ne0$, let $\pi$ be the length-zero diagram automorphism of
\cite[\S2.1]{KR}. Full row rank, reddening and adapted charts follow
from \cite[Theorems~4.11, 4.13 and~4.22]{KR}, and the simple KR
crystals from \cite[Theorem~4.24, Proposition~5.2 and Theorem~5.6]{KR}.
By \cite[Proposition~5.3]{KR} the pairs are exact with
$\sigma=\pi^{-1}$ and Cartan matrix $C$, except at the two
ends of finite type $A$.

In type $A_{n-1}^{(1)}$ these are Grassmannian seeds with cyclic interval minors as frozen variables \cite{KR,SW}. Index the colors by $\ZZ/n\ZZ$, with $0$ affine. Then $\sigma(i)=i-r$. For $r=1,n-1$ the \emph{polynomial seed} $P_r$ has just the $n$ frozen variables. Its sole chart serves as both source and sink. By \cite[Proposition~5.3]{KR} the normalized multipliers and string lengths on $x^a$ are
\[ M_i=x_{\sigma(i)},\qquad N_i=x_i,\qquad \eps_i(a)=a_i,\qquad \varphi_i(a)=a_{\sigma(i)} . \]
The zero exchange matrix does not determine these frozen multipliers, which we specify separately.

For the four transposed families the \emph{parent diagrams} are
$B_n^{(1)},C_n^{(1)},F_4^{(1)},G_2^{(1)}$, respectively
\cite[\S2.5]{KR}. The vertices correspond under transposition of the
Cartan matrix. By \cite[Proposition~4.26 and Theorem~5.8]{KR} these
seeds satisfy our hypotheses. Here $d_0=1$ and $d_r=\nu_r$,
so $t_r=1$. For the parent grading $D$ and diagonal scaling $S$,
the width $(D\circ S)/\nu_r$ is integral on the whole lattice and
positive on nonzero regular points. The width of $x_i$ is $d_i$
times the parent comark, hence $k_i$
\cite[proofs of Theorem~5.8 and Corollary~5.10]{KR}.

In $A_{2n}^{(2)}$ the central orbit of the cover $A_{2n}$ contains adjacent vertices. The virtual crystal of \cite[\S2.6 and Theorem~5.9]{KR} uses a different diagram. It transfers the square of the color-zero operator from a tensor product of type $A_{2n-1}^{(1)}$. The underlying seed has $n+2$ polynomial frozen vertices by \cite[Corollary~1.8 and \S1.7.1]{KR}. For exact pairs on $n+1$ frozen vertices we use $C_n^{(1)}$ for $n\ge2$ and a single exchange for $n=1$ (Theorem~\ref{thm:even}).

Every frozen vertex admits a source chart. For an integral compatible form as in Section~\ref{sec:action}, let $L_g$ be the integral bar-invariant lift of the residue of index $g$ in the common crystal lattice after inverting the frozen variables \cite[Theorem~1.1]{FL}. At each frozen vertex its order agrees with that of the classical theta function of index $g$ by \cite[Corollary~3.4]{FL}. The regular $L_g$ therefore form the global cluster basis with all frozen variables polynomial. For exact seeds they give in each width the upper global basis for the boundary action \cite[Theorem~9.1 and Corollary~9.2]{FL}. For $P_r$ the global cluster basis consists of based monomials, with the action given in Section~\ref{sec:action}.
We use the primitive symmetrizers $d_i$ throughout. If an integral compatible form gives boundary symmetrizers $c d_i$, we divide the form by $c$ and take $v$ to be the $c$-th power of the original torus parameter, as in the proof of \cite[Theorem~5.6]{KR}.

\subsection{The shear}
Fix reference charts for the two factors $L,R$ at a join. The left
boundary vertices become mutable vertices $\mathsf{s}_i$, and
$\mathsf{f}_i$ denotes the surviving right vertex of color $i$.
A \emph{paired chart} is one reached by mutations within the two factors.
In each chart of a factor define $H_i$ linearly by letting $H_i(e_u)$ be the greatest exponent of $x_{\sigma(i)}$ in the Laurent expansion of $x_u$ in a $\sigma(i)$-source chart.
Thus $H_i(e_u)=\varphi_i(x_u)$. In an $i$-sink chart $H_i(x)=x_i+\wt_i(x)$ on exponent vectors. By \cite[(2.3)]{CT} for exact seeds and the formulas above for $P_r$, we obtain
\[ H_k(\tau_i)=\begin{cases}\delta_{ki}&\text{for an exact seed},\\ \delta_{ki}-\delta_{\sigma(k),i}&\text{for }P_r.\end{cases} \]
The \emph{shear} $\Phi$ to the two factor lattices has inverse
\[ \Phi^{-1}(x,y)=j_Lx+j_Ry=\bigl(x_{\rm mut},(x_i-H_i^R(y))_{i\in I},y\bigr). \]
The middle coordinates belong to the vertices $\mathsf{s}_i$.

Thus $j_Lx=\Phi^{-1}(x,0)$ and $j_Ry=\Phi^{-1}(0,y)$.
The old mutable rows are the images of the factor rows under $j_L,j_R$.
Write $U_L$ for the left mutable vertices before the join and $V_R$ for all right vertices.
Following \cite[(2.1)]{CT}, we define the remaining rows in the reference chart by
\[
 \begin{aligned}
 B_{\mathsf{s}_i,U_L}&=B^L_{i,U_L},&
 B_{\mathsf{s}_i,V_R}&=e_{\sigma_R(i)}-g(N_i^R),\\
 b_{\mathsf{s}_i,\mathsf{s}_j}&=-g(M_i^L)_j+H_j^R(g(N_i^R)).
 \end{aligned}
\]
In paired $i$-sinks the row at $\mathsf{s}_i$ is $-j_L\tau_i^L+j_R\tau_i^R$.
For exact factors mutation there makes $\mathsf{f}_i$ a sink with boundary monomial $x_{\mathsf{s}_i}'$. Section~\ref{sec:end-join} computes the possible extra factor at the ends of type $A$.

The \emph{source inequality} at a frozen vertex requires its tropical coordinate to be nonnegative in a source chart for that vertex. The coordinate is independent of the choice of source chart \cite[\S2.2]{CT}. A \emph{maximal raise} applies the crystal raising operator of one color as many times as possible.

The \emph{pure factor} of $b_1\otimes\cdots\otimes b_m$ at $p$ has entry $b_p$ there and the unit elsewhere. A cluster monomial \emph{splits} if its pure factors are represented by monomials in a common cluster with product the given monomial.

\begin{proposition}\label{lem:tropical-iteration}
Consider exact seeds with reddening sequences and the same connected affine boundary diagram. Assume their symmetrizers agree and their frozen variables are polynomial and indexed by that diagram. Alternatively take any list of type $A_{n-1}^{(1)}$ KR seeds, allowing $P_1,P_{n-1}$.
Every full amalgamation of at least two factors is exact, with the same boundary matrix and partner permutation $\sigma_R\circ\sigma_L$ at a join. It admits a reddening sequence. Its principal theta series are Laurent polynomials and the source inequalities characterize the regular points. The iterated shear identifies their crystal with the tensor product.

The reference matrix and shear are independent of parenthesization. In the inverse shear on $(x_1,\ldots,x_m)$ we replace $(x_a)_i$ by $(x_a)_i-H_i^{a+1}(x_{a+1})$ for $a<m$, leaving all other coordinates unchanged. One word of maximal raises simultaneously splits all monomials in the surviving frozen variables, with all pure factors in a common cluster.
\end{proposition}

For exact factors this is \cite[Theorems~2.3, 5.3 and~6.2]{CT}. We prove the extension to the end nodes below, after recording the weight bounds used in the proof.

\smallskip\noindent\textbf{The KR crystals.}
Write $\ee_p$ for the $p$-th unit width. The factor widths are
exchange gradings under the shear. Indeed the old rows have width
zero and each joining row in paired sinks compares two shifts of
width zero. Likewise the coroot grading is the sum of the factor
gradings. At width $\s$, Proposition~\ref{lem:tropical-iteration}
gives the tensor crystal
\begin{equation}\label{eq:crystal}
 B_{\s}=B^{r_1,s_1}\otimes\cdots\otimes B^{r_m,s_m}.
\end{equation}
Every surviving frozen variable has positive width in each position, since it corresponds to a tuple of frozen variables.
The crystal~\eqref{eq:crystal} is simple and connected.
The weight $\lambda_{\s}=\sum_p s_p\omega_{r_p}$ has multiplicity one, and all weights lie in the convex hull of its finite Weyl orbit.
Thus this orbit consists of extremal weights, and simplicity excludes any others.
We call the unique vertex of weight $\lambda_{\s}$ and the corresponding theta vector the \emph{top}.

\begin{lemma}\label{lem:orbit}
In a finite simple level-zero crystal, every nonempty subset closed under maximal raises contains every extremal element.
\end{lemma}
\begin{proof}
Starting at any element of the subset, maximal raises reach an extremal element and then every element of its Weyl orbit \cite[Lemma~1.5]{AK}. Simplicity and multiplicity one identify this orbit with the set of all extremal elements.
\end{proof}

\subsection{Full gluing at the ends of type \texorpdfstring{$A$}{A}}\label{sec:end-join}

\begin{proof}[Proof of Proposition~\ref{lem:tropical-iteration}]
Consider a list of type $A_{n-1}^{(1)}$ containing an end node. We induct on the length of the list. For a single polynomial seed the assertion about the crystal follows from the exponent formulas in Section~\ref{sec:seeds}.

\emph{Adapted charts.}
Write $x_i=x_{\mathsf s_i}$ for the left boundary variables, $y_i$ for those of the right factor and $f_i=x_{\mathsf f_i}$ for the surviving variables. In factor coordinates $f_i=x_{\sigma_R^{-1}(i)}y_i$. Here a polynomial factor means a single end node. Subscripts on $g$-vectors denote frozen coordinates. Both sums
\[ g(M_i)_j+g(M_j)_i,\qquad H_j(g(N_i))+H_i(g(N_j)) \]
equal $-c_{ji}$ for $i\ne j$ and the individual diagonal terms vanish. For an exact factor this follows from the proof of \cite[Lemma~2.1]{CT}. For a polynomial factor each sum is
$\delta_{j,\sigma(i)}+\delta_{i,\sigma(j)}$, counting the neighbor twice when $n=2$. Thus the new rows are skew-symmetric on the joining vertices. The transport calculation of that lemma applies separately to each factor, since mutations in one leave the other contribution unchanged and a polynomial factor has no mutations.

In paired $i$-sinks write $a,b$ for the exponents of $M_i^L,M_i^R$, respectively, extended by zero to the joined chart. Index their boundary entries by $\mathsf s_j$ on the left and $\mathsf f_j$ on the right. Define
\[ C_i=\begin{cases}e_{\mathsf s_{\sigma_R^{-1}(i)}}&R\text{ polynomial},\\0& R\text{ exact},\end{cases}
 \qquad D_i=\min(a,C_i), \]
with coordinatewise minimum. Substitution in the joining rows gives
\begin{equation}\label{eq:end-sinks}
 B_{\mathsf s_i}=b+C_i-a-e_{\mathsf f_i},\qquad
 B_{\mathsf f_i,\mathrm{mut}}=e_{\mathsf s_i}-C_i-b_{\mathrm{mut}} .
\end{equation}
Indeed for exact $R$ use $g(N_i^R)=e_i+e_{\sigma_R(i)}-b$ and the mixed lengths in \cite[(2.3)]{CT}. For polynomial $R$ use $g(N_i^R)=e_i$ and $H_j^R(e_i)=\delta_{\sigma_R(j),i}$. Mutation at $\mathsf s_i$ adds $b_{\mathrm{mut}}+C_i-D_i$ to the frozen row away from $\mathsf s_i$ and reverses the unit entry. Thus $\mathsf f_i$ is a sink with monomial $x_i' X^{D_i}$, where $x_i'$ is the replacement and $X^d$ denotes a chart monomial.

For the sources take an $i$-source on the left and a $\sigma_R(i)$-source on the right. Let $a^*,b^*$ be the exponents of $N_{\sigma_L^{-1}(i)}^L,N_i^R$. Set $C_i^*=e_{\mathsf s_{\sigma_R(i)}}$ for polynomial $R$ and zero otherwise, and $D_i^*=\min(a^*,C_i^*)$. Then
\[ B_{\mathsf s_i}=a^*+e_{\mathsf f_{\sigma_R(i)}}-b^*-C_i^*,\qquad
 B_{\mathsf f_{\sigma_R(i)},\mathrm{mut}}=-e_{\mathsf s_i}+C_i^*+b^*_{\mathrm{mut}}. \]
Indeed on $\mathsf s_j$ for $j\ne i$ the left and right contributions are $c_{ji}+a^*_{\mathsf s_j}$ and $-c_{ji}-(C_i^*)_{\mathsf s_j}$, respectively, by the two sums above and the source coordinates, as in \cite[Lemma~2.2]{CT}. Mutation now subtracts $b^*_{\mathrm{mut}}+C_i^*-D_i^*$ away from $\mathsf s_i$. The resulting source monomial is $x_i'X^{D_i^*}$ in this mutated chart.

Both monomials are purely mutable. The common factors occur precisely for two polynomial factors with $\sigma_L=\sigma_R^{-1}$, including $n=2$. In that case the exchange and sink monomial are
\[ x_i x_i'=f_i+f_{\sigma_R(i)},\qquad M_i=x_i'x_{\sigma_L(i)}. \]
The entries at $\mathsf s_{\sigma_L(i)}$ cancel in the joining row. The frozen row still contributes $x_{\sigma_L(i)}$, which gives $M_i$ the widths of $f_i$.

\emph{Partners and strings.}
Set $j=\sigma_L(i)$, $k=\sigma_R(j)$. In the source calculation for $j$, transport the new source monomial for $\mathsf f_k$ back across the mutation. Its $g$-vector is
\[ [B_{\mathsf s_j}]_+-e_{\mathsf s_j}+D_j^*=a_j^*-e_{\mathsf s_j}+e_{\mathsf f_k}, \]
where $a_j^*$ denotes the left source exponent at $j$. Under the shear this degree becomes $(g(N_i^L),e_k)$. In paired $i$-sinks its degree is therefore $e_{\mathsf s_i}+e_{\mathsf f_k}-a$. Mutation at $\mathsf s_i$ gives $e_{\mathsf f_i}+e_{\mathsf f_k}-e_{\mathsf s_i'}-D_i$, proving exactness.

Denote the tropical coordinate in an $i$-source chart by $\op{src}_i$, and write $\Phi(g)=(u,v)$. In the paired source charts the coordinate at $\mathsf s_i$ is $\op{src}_i^L(u)-\op{src}_{\sigma_R(i)}^R(v)$. After mutation we obtain
\[ \op{src}_{\mathsf f_{\sigma_R(i)}}(g)=\min\{\op{src}_i^L(u),\op{src}_{\sigma_R(i)}^R(v)\}. \]
Thus the points satisfying the source inequalities correspond to pairs of regular factor points. In paired sinks the coordinate at $\mathsf s_i$ is $t=\eps_i(u)-\varphi_i(v)$. After mutation the sink coordinate is $\eps_i(v)+[t]_+$. Pulling back the raise $e_{\mathsf s_i'}+D_i-e_{\mathsf f_i}$ gives
\[ \begin{cases}
 a-e_{\mathsf s_i},&t>0,\\
 b+C_i-e_{\mathsf s_i}-e_{\mathsf f_i},&t\le0 .
 \end{cases} \]
Indeed the positive and negative parts of the row in \eqref{eq:end-sinks} are $b+C_i-D_i$ and $a+e_{\mathsf f_i}-D_i$. Since $H_j^R(\tau_i^R)=\delta_{ij}-(C_i)_{\mathsf s_j}$, these increments are $j_L\tau_i^L$ and $j_R\tau_i^R$. This proves the tensor rule on these points, with lowering given by partial inversion. We have not used reddening of the join.

The glued $M_j$ represents $x_{\sigma_R^{-1}(j)}\otimes M_j^R$. For $i\ne j$ its raising length is
\[ \eps_i(M_j^R)+[\delta_{\sigma_R(i),j}-\varphi_i(M_j^R)]_+=-c_{ij}. \]
For exact $R$ the bracket vanishes by \cite[(2.3)]{CT}. For polynomial $R$ the two terms count the two neighbors, with multiplicity. This proves the Cartan assertion. The row in \eqref{eq:end-sinks} has shear $(-\tau_i^L,\tau_i^R)$, so widths and the sums of coroot weights are exchange gradings.

\emph{Parenthesization.}
In any paired chart the joining row maps under the shear to
\[ \big(e_i-g(M_i^L),\,e_{\sigma_R(i)}-g(N_i^R)\big). \]
By the partner and string calculations, $g(M_i)-e_i$ maps to $(0,g(M_i^R)-e_i)$ and $g(N_i)-e_{\sigma_R\sigma_L(i)}$ to $(g(N_i^L)-e_{\sigma_L(i)},0)$. Thus each joining row in factor coordinates involves only the two adjacent positions. On a left chart variable the lower length form is $H_i^L$. A right variable $v$ represents $\prod_j x_j^{H_j^R(e_v)}\otimes v$, so its lower length is $H_{\sigma_L(i)}^R(e_v)$ by the tensor rule. Consequently $H_i\Phi^{-1}(u,v)=H_i^L(u)$ by linearity. This gives the stated iterated shear. Together with the row calculation it proves independence of the last cut, using the induction hypothesis on the two shorter intervals.

\emph{Splitting at the last cut.}
We may now associate to the left, so $R$ is a single seed. Each $f_k$ has width one in every position. Apply Lemma~\ref{lem:orbit} to $\prod_k f_k$ in the tensor crystal to reach its top. By \cite[Theorem~11.3]{Theta} each maximal raise acts multiplicatively on the monomials of a cluster and takes them into a common cluster, without assuming reddening of the join. Each $f_k$ reaches its own top since the total weight reaches the sum of the bounds. Hence all $f_k$ reach the same cluster monomial $H$. Denote the left top in these widths by $x$, viewed in a paired chart. It is a cluster monomial by maximal raises in $L$. The right top is $y_0$.

We show that $H/x$ is a cluster monomial representing $1\otimes y_0$. For two exact factors this follows from \cite[Theorem~6.2]{CT} applied at this cut. Indeed maximal raises continue the splitting word to the top, preserving the product, so both factors attain their highest weights. We treat the two cases involving a polynomial factor.

Use the full rank coefficient extension of \cite[Lemma~3.5]{CT}. Adjoin invertible unit columns at the old mutable vertices, choosing their entries at $\mathsf s_i$ to vanish in paired $i$-sinks, and independent unit columns $z_i$ at the joins. The construction by transport inside the factors applies since a polynomial factor has no mutations. Write $\up_L,\up_R$ for the extended factor algebras. The paired chart intersection is
\[ \big(\up_L[x_i^{-1}:i\in I]\otimes\up_R\big)[z_i^{\pm1}:i\in I] \]
by the shear and polynomial freezing \cite[Theorem~2.11]{CT}. Indeed the paired variable for a right variable $v$ is $v\prod_j x_j^{H_j^R(e_v)}$. By full rank and reddening of the factors, each width space has a regular theta basis over its Laurent coefficient ring, with one representative per original crystal point \cite[Lemma~3.6]{CT}. We use lifts of $H,x$ obtained by the same maximal divided derivatives, with $x$ independent of the $z_i$. Positivity preserves the lengths under specialization.

Let $v$ be the order along a prime divisor on a cluster torus of the
extension, with $v(x_i)>0$. In any paired chart the vector of orders
is the sum of a grading vanishing on the frozen vertices and a vector
with entries in $[0,1]$ supported on mutable vertices with mutually
proportional exchange rows \cite[Lemmas~2.12--2.13]{CT}.
By skew-symmetrizability, the mutable entries of the grading,
after rescaling, give a linear relation among the mutable rows.
Full row rank forces the grading to vanish and excludes proportional
rows. Hence $v(x_i)=1$ and all other variables of the paired chart
have order zero.

Suppose first that $L=P_r$, so $x=x_0$. In factor coordinates expand $H$ over the Laurent coefficient ring in $x^a\vartheta_y$, where $a\in\ZZ^I$ and $\vartheta_y$ is a right theta function of width one. Write $\wt$ for finite weight and $\mu=\wt(y_0)$. In the vector representation or its dual the difference $\wt(x_0)-\wt(x_j)$ has coefficient one at $\alpha_r$ for $j\ne0$. Since $\sum a_j=1$, comparison with $\wt(H)=\wt(x_0)+\mu$ gives
\[ a_0-1=[\mu-\wt(y)]_{\alpha_r}\ \ge\ \varphi_0(y). \]
Here brackets extract a simple-root coefficient. Each of the $\varphi_0(y)$ lowerings of color zero adds $\theta$ to the finite weight. The result is at most $\mu$ and $[\theta]_{\alpha_r}=1$, proving the inequality.
In a right $\sigma_R(0)$-source chart the greatest exponent of $y_{\sigma_R(0)}$ in $\vartheta_y$ is $\varphi_0(y)$ by \cite[\S2]{CT}. The inverse shear thus subtracts at most $\varphi_0(y)$ from $a_0$ in each term. Every term still contains $x_0$ to at least the first power. At every prime divisor of $x_0$ on a cluster torus all other variables of this paired chart are units, so $H/x_0$ has no pole.

Suppose next that $L$ is exact and $R$ is polynomial. We adapt the divisibility argument of \cite[Propositions~6.10--6.11]{CT}. Here $D_i=0$ and $x_i M_i^R=f_{\sigma_R(i)}$. Write $E_i^L,E_i^R$ for the classical raising derivations and $h_i^R$ for the right coroot derivation. In paired sinks the exchange and the glued raising derivation $\mathcal D_i$ satisfy
\begin{align*}
 x_i x_i'&=M_i^L f_i+z_i x_{\sigma_R^{-1}(i)}f_{\sigma_R(i)},\\
 \mathcal D_i&=E_i^L+z_i E_i^R-\beta_i h_i^R,\qquad \beta_i=M_i^L/x_i .
\end{align*}
The first identity follows from \eqref{eq:end-sinks}. The proposed derivation takes $x_i$ to $M_i^L$ and $f_i$ to $x_i'$. On $f_{\sigma_R(i)}=x_i y_{\sigma_R(i)}$ the left derivative cancels the coroot term. The other unchanged variables are killed individually, so differentiating the exchange gives $\mathcal D_i x_i'=0$.

The mixed Casimir identity of \cite[Proposition~3.4]{CT} requires exactness only on the left. Write $T_\gamma$ for the coefficients in the negative enveloping algebra of \cite[(3.10)--(3.11)]{CT}, acting by multiplication on the left and by lowering operators on the right. Their recurrence on this representation is
\[ E_i^L T_\gamma+[E_i^R,T_{\gamma+\alpha_i}]+\beta_i T_\gamma h_i^R=0. \]
Here $E_i^L$ differentiates the coefficients. On the right we use only the Chevalley commutators $[E_i^R,F_j^R]=\delta_{ij}h_i^R$. For $P=\sum z^bP_b$ polynomial in the join coefficients define
\[ \mathcal C_a(P)=\sum_{\gamma\ge0}T_\gamma P_{a+\gamma}\qquad(a\in\ZZ^I), \]
where $\gamma$ runs over the nonnegative root lattice in simple-root coordinates. We set absent coefficients equal to zero. If $\delta_i=0$, every word in $T_\delta$ omits $F_i^R$, so $[E_i^R,T_\delta]=0$. We may therefore shift the commutator index by $\alpha_i$ in the recurrence without a boundary term, obtaining
\[ \mathcal C_a(\mathcal D_iP)=E_i^L\mathcal C_a(P)+E_i^R\mathcal C_{a-e_i}(P). \]
For $f_k=x_j y_k$, $j=\sigma_R^{-1}(k)$, the only possible nonzero initial terms are $x_j T_\gamma y_k$ at $a=-\gamma$. They are regular on the left. Indeed the lower lengths of $y_k$ are $\delta_{ij}$ in color $i$, so $(F_i^R)^{1+\delta_{ij}}y_k=0$. The presentation of the integrable module of affine highest weight $\Lambda_j$ therefore gives a homomorphism for the negative nilpotent algebra sending its highest vector to $y_k$. It carries the iterated derivatives of $x_j$ in \cite[(3.10)]{CT} to the indicated terms.

Induction along the raising word now places each $\mathcal C_a(H)$ in the tensor product of the two regular width spaces. The two weight shifts in $T_\gamma$ cancel. Hence the total weight is the sum of the two highest weights, forcing the highest weight in each factor. The left top line is freely generated by $x$ over the coefficient ring. Hence $\mathcal C_a(H/x)=\mathcal C_a(H)/x$ has only auxiliary coefficients on the left. Since $T_0=1$, each coefficient of $H/x$ is recovered from $\mathcal C_a(H/x)$ and terms of higher total $z$-degree with multipliers in $\up_L[x_i^{-1}:i\in I]$. Descending induction gives $H/x$ in the paired intersection. The same recurrence gives
$\mathcal C_a(\mathcal D_i^l(H/x))=(E_i^R)^l\mathcal C_{a-le_i}(H/x)=0$
for $l\ge2$, since $(E_i^R)^2$ kills the linear polynomials. Triangularity gives $\mathcal D_i^2(H/x)=0$.

A remaining torus pole would have $v(x_i)>0$ for some $i$, by freezing. In paired $i$-sinks $v(\mathcal D_i x_i)=v(M_i^L)=0$ by the order calculation above. The derivation preserves the valuation ring, a localization of the upper algebra. With uniformizer $x_i$, differentiating $x_i^{-k}$ times a unit raises the pole order from $k>0$ to $k+1$. This contradicts $\mathcal D_i^2(H/x)=0$. The original frozen orders are already nonnegative in the paired intersection.

In a cluster containing $H$, both $x$ and $H/x$ are now regular and their product is a unit after frozen inversion. Thus each is a monomial up to scalar. Negative mutable exponents would introduce a nonunit binomial denominator in the adjacent chart. The Laurent expansions of $x$ and $H$ in the common chart have integral coefficients, and the same holds for monomials of that chart in a chart containing $x$. Hence the scalar of $x$ and its reciprocal are integers. Positivity fixes the sign. Specializing the auxiliary variables to one gives the splitting. Additivity of degrees in the common cluster gives the pure right point.

\emph{Reddening.}
If both factors are exact, apply \cite[Theorem~6.2]{CT}. Otherwise let $J\subsetneq I$ and keep the old mutable indices and the $\mathsf s_j$ for $j\in J$. For $J=\varnothing$ the two old mutable matrices are disjoint and admit reddening. For nonempty $J$ we project the mutable degree of a cluster monomial to these indices. The mutation formula for the mutable coordinates is unchanged on passing to principal coefficients. The enough $g$-pairs property \cite[Theorem~4.8]{CL} therefore places this projection in a cluster cone of the indicated submatrix.

If $R$ is polynomial, the mutable degree of $M_i$ is $e_{\mathsf s_{\sigma_R^{-1}(i)}}-e_{\mathsf s_i}$ by its tensor description. Choose $i\in J$ with $\sigma_R^{-1}(i)\notin J$. If only $L$ is polynomial, the partner calculation gives $\Phi(g(N_i))=(e_i,e_{\sigma_R\sigma_L(i)})$, so its mutable degree is $e_{\mathsf s_i}-e_{\mathsf s_{\sigma_L(i)}}$. Choose $i\notin J$ with $\sigma_L(i)\in J$. Both choices are possible because each end rotation is a single cycle. In either case the projection is a negative unit vector. The principal submatrix on its zero coordinates has one fewer join. By induction this smaller matrix admits reddening, so \cite[Lemma~2.5]{CT} gives reddening for $J$. For the full set of joins the pure right top has mutable degree $-e_{\mathsf s_{\sigma_R^{-1}(0)}}$, since $y_0$ is frozen. The same lemma finishes the induction. Reddening now gives theta finiteness and the source criterion as in \cite[Theorem~2.3]{CT}.

Finally the splitting of $x$ by induction embeds in a paired chart. Every mutable factor in a cluster expression for $x$ occurs in every other such expression, since its least Laurent exponent is positive whereas that of every distinct variable is nonpositive \cite[Theorem~6.3]{CL}. Thus the pure factors of $x$ also occur in the cluster of $H$. Multiplicativity gives simultaneous splitting of all surviving frozen monomials.
\end{proof}

\section{The affine action on the middle algebra}\label{sec:action}

We use the action of \cite[\S2]{QT} with auxiliary coefficients. These allow us to vary the translation character in Section~\ref{sec:spectral} and prove cyclicity over the Laurent ring in Section~\ref{sec:forms}.

\subsection{Raising operators}
Adjoin invertible frozen variables so that the exchange matrix $B$ has full row rank.
Let $V$ be the extended vertex set and $D$ the diagonal matrix of mutable symmetrizers.
Choose a rational alternating form $\Lambda$ satisfying $B\Lambda=-(D\mid0)$.
Indeed the prescribed pairing on the independent rows is alternating by skew-symmetrizability, so we can extend it to the whole exponent space.
The \emph{based monomials} in the quantum torus multiply by the rule $X^x X^y=v^{\Lambda(x,y)}X^{x+y}$.
In \cite{Tang} this amounts to using $w$ and the integral pair $N\Lambda,ND$. Write $\Theta_g$ for the quantum theta function with $g$-vector $g$. Its specialization at $w=1$ is $\vartheta_g$ \cite[Theorem~7.4]{Tang}.

We grade the algebra by
\[ G=\QQ^{V}/\operatorname{span}_{\QQ}\{B_u:u\text{ mutable}\}, \]
and often omit the brackets denoting a class.
In an $i$-sink chart set
\[ \gamma_i=[\tau_i],\qquad h_i([x])=d_i x_i-\Lambda(\tau_i,x),\qquad Z_i=X^{\tau_i}. \]
The element $Z_i$ is the based lift of the sink monomial divided by its boundary variable.
The tropical point of $M_i$, including the auxiliary coordinates, is independent of the sink chart \cite[Lemma~2.1]{Theta}. Thus $Z_i$ is the same quantum theta function in all these charts after inverting the boundary variables \cite[Corollary~6.7 and proof of Theorem~1.1]{Tang}.
In any chart the mutable coordinates of its $g$-vector are $-b_{iu}=d_i b_{ui}/d_u$.
Consequently $\Lambda(\tau_i,B_u)=d_i b_{ui}$ and $h_i$ vanishes on the exchange rows.
Under mutation at $u$ the linear branch acting on this $g$-vector preserves the $i$-coordinate of every vector, since $-b_{iu}$ has the sign of $b_{ui}$.
It also transports $\Lambda$, and the two branches induce the same map modulo the exchange rows.
Thus $\gamma_i$ and $h_i$ are independent of the adapted chart.

For a homogeneous element $x$ evaluate $h_i$ on its degree and define
\[ E_ix=\frac{v^{h_i(x)} Z_ix-v^{-h_i(x)}xZ_i}{q_i-q_i^{-1}}. \]
In the adapted chart $E_iX^a=[a_i]_{q_i}X^{a+\tau_i}$. In particular,
\begin{equation}\label{eq:leib}
 E_i(xy)=v^{h_i(y)}(E_ix)y+v^{-h_i(x)}x(E_iy),\qquad
 h_i(\gamma_j)+h_j(\gamma_i)=-d_ic_{ij}.
\end{equation}
For $P_r$ the alternating terms in the second identity cancel and $(\tau_i)_j+(\tau_j)_i=-c_{ij}$, including the doubled edge for $n=2$. Now suppose the seed is exact and take an $i$-sink chart.
If $j\ne i$, the $g$-vector of $Z_j$ has $i$-coordinate $-c_{ij}$, the greatest $i$-exponent, whereas $(\tau_i)_j=0$.
The alternating terms cancel. For $j=i$ use $h_i(\gamma_i)=-d_i$.

\begin{lemma}\label{lem:positive}
The $E_i$ satisfy the positive Serre relations. Their divided powers preserve the common $\A$-span of the regular quantum theta basis and the global cluster basis.
Write $b_g=\Theta_g$ or $b_g=L_g$, using the same basis throughout. If $k=g_i$ in an $i$-sink chart, then
\[ E_i^{(k)}b_g=b_{g+k\tau_i},\qquad E_i^{(l)}b_g=0\quad(l>k). \]
\end{lemma}

\begin{proof}
For $P_r$, $E_i$ moves one unit from $i$ to $\sigma(i)$
and $F_i X^a=[a_{\sigma(i)}]_v X^{a-\tau_i}$.
The monomial calculation in the proof of \cite[Theorem~5.6]{KR}
gives the Serre relations, the divided-power formulas and the
upper global basis, including $n=2$.

For exact seeds, including all joins by Proposition~\ref{lem:tropical-iteration}, the auxiliary coefficients preserve the mutable matrix and the source charts at the original frozen vertices. For the integral pair $N\Lambda,ND$ over $\A$, the regular quantum theta functions and the global cluster basis thus span the same Laurent form \cite[Corollary~3.4 and Proposition~4.7]{FL}. The positive action follows from \cite[Proposition~4.2 and Theorem~4.3]{FL}.

For the divided-power formulas use \cite[Lemma~8.4 and Theorem~4.6]{FL} for $\Theta_g$ and $L_g$, respectively.
\end{proof}

\subsection{The integral form}
Write $Z$ for the lattice of auxiliary exponents.
The \emph{normalized translations} $T_zX^a=X^{a+z}$ for $z\in Z$ commute with raising by the sink formula. They act on the two bases by
\[ T_z\Theta_g=\Theta_{g+z},\qquad T_zL_g=L_{g+z}. \]
For the second equality use normalized multiplication by a frozen monomial \cite[Proposition~2.7]{FL}. The source inequalities ignore the auxiliary coordinates. Thus the Laurent form in width $\s$ is free over the group ring $\A[Z]$. In either basis we may choose one representative over the $g$-vector of each vertex in~\eqref{eq:crystal}.

\begin{proposition}\label{prop:middle}
With the prescribed coroot weights, the raising operators extend uniquely to an integrable $U$-action over $K[Z]$.
All divided powers preserve the $\A[Z]$-form.
Lift an $i$-string of length $n$ by raising successively from a chosen lift of its bottom. In either basis of Lemma~\ref{lem:positive} write $b_j$ for the vector with raising length $j$.
Then
\[ E_i^{(j)}b_j=b_0,\qquad F_i^{(n-j)}b_j=b_n. \]
\end{proposition}

\begin{proof}
The lifted strings have the same lengths and coroot weights as their projections. Thus \cite[Theorem~8.1]{FL} gives the unique integrable action and stability under divided powers, as in \cite[\S2.1]{QT}. The action preserves width. Each $T_z$ preserves weights and commutes with raising, so conjugating by $T_z$ leaves the extension unchanged by uniqueness.

Lemma~\ref{lem:positive} gives the raising identity in both bases. For the lowering identity use the rank-one decomposition over $K$. The vector $b_j$ has weight $n-2j$ and is killed by $E_i^{(j+1)}$, so its components lie in strings of length at most $n$. Shorter strings cannot reach weight $-n$. On strings of length $n$ the divided-power formula gives $F_i^{(n-j)}b_j=F_i^{(n)}E_i^{(j)}b_j=F_i^{(n)}b_0$. Taking $j=n$ identifies this last vector with $b_n$.
\end{proof}

For a character $\chi:Z\to K^\times$, let $Q_{\s}[\chi]$ be the quotient in width $\s$ by the relations $T_z=\chi(z)$ for all $z\in Z$.
Write $Q_{\s}=Q_{\s}[1]$ and denote its $\A$-span of theta representatives by $Q_{\s,\A}$. For an individual seed of node $r$ this construction in width $s$ gives $C_{r,s}$.
We take a module quotient, since an auxiliary variable need not be central in the torus.

\begin{corollary}\label{cor:special}
The quotient at the trivial character is independent of the compatible extension. At $w=1$ it specializes to $M_{\s}$ with its boundary derivations. The same specialization holds for characters with values in $w^\ZZ$.
\end{corollary}
\begin{proof}
At the trivial character both bases descend to bases indexed by the original regular tropical points. For $P_r$ apply the monomial formulas directly. For exact seeds this is the quotient of \cite[Proposition~2.1]{QT}. Its classical fiber is identified in \cite[Proposition~2.3]{QT}, with the theta specialization of \cite[Theorem~7.4 and Corollary~7.6]{Tang}. Every character with values in $w^\ZZ$ becomes trivial at $w=1$.
\end{proof}

\section{The spectral parameters}\label{sec:spectral}
Both the affine product rule and translation of the auxiliary
exponents rotate the factors. An extremal word with one affine
step lets us compute both rotations and prove that they cancel
between distinct positions (Proposition~\ref{prop:cancel}).
\subsection{One coefficient at a join}
A single factor needs no auxiliary variables. On it we have $\sum_i a_i\gamma_i=0$.
Indeed $G$ has dimension $|I|$ by full row rank.
The finite $\gamma_i$ are independent by their finite coroot weights and span the kernel of the width.
The sum $\sum_i a_i\gamma_i$ has width zero and finite weight $\sum_i a_i\bar\alpha_i=0$, so it vanishes.

We now choose the compatible extension recursively. Throughout this section $G$ and the forms on it refer to this extension.
At a join keep both children's auxiliary columns, extending each by zero on the other child's old mutable rows. We extend the shear by the identity on auxiliary coordinates, so $H_i(e_u)=0$ for each auxiliary vertex $u$.
At $\mathsf{s}_i$ the left columns have entries equal to the negatives of the auxiliary coordinates of the full $g$-vector of the extended left $M_i$.
For the right columns we take the auxiliary coordinates of the \emph{codegree} $\op{co}(M_i)$ of the extended right $M_i$. This is the opposite $g$-vector, computed from the same monomial exponents in a chart containing $M_i$ by mutating with the negated exchange matrix.
This applies \cite[Lemma~3.5]{CT} and \cite[Lemma~1.4]{QT} to each column separately.
In paired $i$-sinks these entries vanish, since the two multipliers have no auxiliary exponents there.
Add one further invertible variable, with exponent vector $z$ and unit column at $\mathsf{s}_0$.
Inner mutations leave this column fixed.

\begin{lemma}\label{lem:row}
The extended matrix has full row rank. Each auxiliary exponent has zero class in $G$, and $\sum_i a_i\gamma_i=0$ at every join.
\end{lemma}
\begin{proof}
We induct on the number of factors. In paired $i$-sinks the joining row and the raising shift of the join $J$, transported back from the new sink, satisfy
\begin{equation}\label{eq:join}
 B_{\mathsf{s}_i}=-j_L\tau_i^L+j_R\tau_i^R+\delta_{i0}z,\qquad
 \tau_i^J=j_L\tau_i^L+B_{\mathsf{s}_i}=j_R\tau_i^R+\delta_{i0}z .
\end{equation}
For an exact right factor set $C_i=0$, and for a polynomial right factor use the vector of Section~\ref{sec:end-join}. In both cases write $a,b$ for the two sink exponents and $D_i=\min(a,C_i)$. Then $H_j^R(\tau_i^R)=\delta_{ij}-(C_i)_{\mathsf s_j}$. The positive and negative parts of the extended joining row are
\[ b+C_i-D_i+\delta_{i0}z,\qquad a+e_{\mathsf f_i}-D_i. \]
The positive branch sends the new sink shift $e_{\mathsf s_i'}+D_i-e_{\mathsf f_i}$ to
$[B_{\mathsf s_i}]_+-e_{\mathsf s_i}+D_i-e_{\mathsf f_i}$. The common factor cancels here, proving \eqref{eq:join}.

Modulo the inner rows, the new rows have classes
$(-\gamma_i^L,\gamma_i^R,\delta_{i0}z)$ in $G_L\oplus G_R\oplus\QQ z$.
We can compute these classes in different paired charts because inner mutation intertwines the shear and changes the transported rows only by inner rows.
Without the last coordinate their only relation is $\sum_i a_i(-\gamma_i^L,\gamma_i^R)=0$, by the inductive hypothesis and independence of the finite roots.
Since $a_0=1$, the rows are independent and their span contains $z$.
By induction the old auxiliary exponents already lie in the span of the inner rows.
Finally $\gamma_i^J$ is the image of $\gamma_i^L$, so the marks relation holds at the join.
\end{proof}

Set $\eta=\sum_i a_i h_i$.
By \eqref{eq:leib}, Lemma~\ref{lem:row} and $\sum_i a_i d_i c_{ij}=0$, this functional annihilates each $\gamma_j$.
For $u\in Z$, compatibility makes $\Lambda(u,-)$ descend to $G$. Since $[u]=0$, we have $\Lambda(Z,Z)=0$ and $\Lambda(u,\tau_i)=h_i([u])=0$. Thus $\Lambda(u,-)$ and $\eta$ are independent of auxiliary lifts and are constant on the exchange degrees of the vertices in~\eqref{eq:crystal} by connectedness.

\begin{lemma}\label{lem:phase}
For the compatible forms induced on the two children,
\[ \Lambda(z,j_Lx)=-\eta_L(x),\quad \Lambda(z,j_Ry)=\eta_R(y),\quad \eta_J j_L=\eta_L,\quad \eta_J j_R=0. \]
\end{lemma}
\begin{proof}
The restrictions along $j_L,j_R$ are compatible, and $C_{LR}(x,y)=\Lambda(j_Lx,j_Ry)$ descends to the two grading spaces, since each inner row pairs only with its own mutable coordinate.
The shear preserves the mutated coordinate and intertwines tropical mutation.
It therefore commutes with both linear branches of an inner mutation.
The same branches transport the compatible forms, so we may compute the pairings in any paired chart.

Pair \eqref{eq:join} with $j_Lx,j_Ry$. The $\mathsf{s}_i$-coordinates of these vectors are $x_i,-y_i-\wt_i^R(y)$. Compatibility gives
\begin{align*}
 C_{LR}(x,\gamma_i^R)&=h_i^L(x)+\delta_{i0}\Lambda(z,j_Lx),\\
 C_{LR}(\gamma_i^L,y)&=-h_i^R(y)-d_i\wt_i^R(y)+\delta_{i0}\Lambda(z,j_Ry).
\end{align*}
Sum with coefficients $a_i$.
Both left sides vanish by Lemma~\ref{lem:row}, and $\sum_i a_i d_i\wt_i^R=0$ by level zero.
This proves the first two identities.
The mutation branch used in Lemma~\ref{lem:row} preserves the $\mathsf{f}_i$-coordinate.
In the two expressions for $\tau_i^J$ from~\eqref{eq:join} this gives
\[ h_i^J(j_L x)=h_i^L(x),\qquad h_i^J(j_Ry)=h_i^R(y)-\delta_{i0}\Lambda(z,j_R y). \]
Summation proves the other two.
\end{proof}

\subsection{An extremal word with one affine step}\label{sec:extremal}
Fix a finite node $r$. Choose $i_0\in I_0$ with $\alpha_{i_0}$ of the same length as $\theta$. In the transposed families take $i_0=p_*$, the short vertex on the multiple bond. Along the path $i_0,i_1,\ldots,i_k=r$ set $\zeta=s_{i_k}\cdots s_{i_1}\alpha_{i_0}$. Then
\[ \langle\omega_r,\zeta^\vee\rangle=\prod_{j=1}^k(-c_{i_{j-1},i_j})=\nu_r. \]
Indeed each reflection adds the next simple coroot with coefficient equal to the previous coefficient times $-c_{i_{j-1},i_j}$, since the path has no chords. A multiple bond contributes its multiplicity precisely when crossed from short to long. This occurs exactly for a long $r$ in a transposed family.

Choose $u$ in the finite Weyl group with $u\zeta=\theta$. Express the finite factors of $u^{-1}s_\theta s_0 u$ as products of simple reflections. Reading from right to left, act by maximal divided powers between extremal lines. Just before $s_0$ the affine coroot coordinate is $-\langle u\omega_r,\theta^\vee\rangle=-\nu_r$, so the only affine step is $E_0^{(\nu_r)}$. Since $s_0=s_\theta$ on classical weights of level zero, the word returns to the top line.

In width $\ee_p$ take $r=r_p$ and choose a lift $g_p$ of the top $g$-vector. Write $z_J$ for the new auxiliary exponent at join $J$, and let $A_p$ be the sum of the $z_J$ for which the right child of $J$ contains $p$.

\begin{proposition}\label{prop:cancel}
The extremal word sends $\Theta_{g_p}$ to $T_{\nu_{r_p}A_p}\Theta_{g_p}$.
Let $w_p$ be the width of the frozen variable of color zero in factor $p$.
Then
\[ L_{pq}:=\Lambda(A_p,g_q)+\eta(g_q)=\delta_{pq}\,\frac{d_0}{w_p}. \]
In particular, for the translated and transposed seeds $L_{pq}=\delta_{pq}d_{r_p}/\nu_{r_p}$.
\end{proposition}
\begin{proof}
Consider a join $J$ above $p$ and set $k=\nu_{r_p}$. Just before
the affine step, the child containing $p$ lies at the bottom of a
string of length $k$. The other child is trivial. In paired affine
sinks the coordinate $t=\eps_0(x)-\varphi_0(y)$ at $\mathsf{s}_0$
is therefore $k$ for $p$ on the left and zero for $p$ on the
right. Mutating at $\mathsf{s}_0$, raising $k$ times and mutating
back adds $[k-t]_+-[-t]_+$ to the new auxiliary coordinate.
This is zero on the left and $k$ on the right. The finite steps
leave this coordinate unchanged.
The old auxiliary columns have zero entry at $\mathsf{s}_i$ in the paired $i$-sink, so the displacement in each child is its own displacement before gluing.
These displacements are unchanged on returning to the initial chart, since mutation commutes with frozen translations. Proposition~\ref{prop:middle} gives coefficient one at each step.

To compute $L_{pq}$, represent each pure top in its child via $j_L$ or $j_R$. This is valid up to auxiliary exponents, which do not affect the pairings. Each old auxiliary exponent pairs trivially with the other child since it is a combination of inner rows.
If $p$ lies on the left and $q$ on the right, both contributions to $L_{pq}$ vanish by Lemma~\ref{lem:phase}.
In the reverse order they are $-\eta_L(g_q)$ and $\eta_L(g_q)$.
For $p,q$ both on the left the sum is unchanged.
Within the right child the extra pairing with $z$ restores the term $\eta_R(g_q)$ lost at the join.
Induction gives the vanishing for $p\ne q$ and reduces $L_{pp}$ to the value of $\eta$ on the unit top of factor $p$.

On a single factor the finite shifts span the kernel of width, so $\eta$ is proportional to width.
Let $e_j$ be the coordinate vector of the frozen variable of color $j$.
Transport each $\tau_i$ to the reference chart by the branch used to define $h_i$.
Every such branch fixes $e_j$, and $\sum_i a_i\tau_i$ belongs to the exchange row span by Lemma~\ref{lem:row}.
Compatibility makes this span orthogonal to $e_j$. Thus
\[ \eta(e_j)=a_jd_j-\Lambda\Bigl(\sum_i a_i\tau_i,e_j\Bigr)=a_jd_j. \]
Taking $j=0$ gives $\eta(g_p)=d_0/w_p$ in the single factor. Section~\ref{sec:seeds} gives $w_p=t_{r_p}=d_0\nu_{r_p}/d_{r_p}$.
\end{proof}

\subsection{Multiplication and rotation}
On $G$ choose a rational bilinear form $b$ satisfying, for $i\in I_0$,
\[ b(\gamma_i,-)=h_i+d_i\wt_i,\qquad b(-,\gamma_i)=-h_i. \]
The prescriptions agree on pairs of finite shifts by~\eqref{eq:leib}, and the finite shifts are independent.
For homogeneous elements define $x\star y=v^{b(x,y)}xy$, evaluating $b$ on their degrees. We include its denominators in the choice of $N$ in Section~\ref{sec:data}.
Bilinearity gives associativity.
Substitution in~\eqref{eq:leib} gives
\begin{equation}\label{eq:twist}
 E_i(x\star y)=v^{\delta_{i0}\eta(y)}(E_ix)\star(K_i^{-1}y)
             +v^{-\delta_{i0}\eta(x)}x\star(E_iy).
\end{equation}
For $i=0$ we use $\gamma_0=-\sum_{i>0}a_i\gamma_i$ and level zero.
Since $[u]=0$ in $G$ for $u\in Z$, the twist does not change the translation factors
\[ (T_u x)\star y=v^{\Lambda(u,y)}T_u(x\star y),\qquad x\star(T_u y)=v^{-\Lambda(u,x)}T_u(x\star y). \]

\begin{lemma}\label{lem:mult}
Let $\s=\sum_{j=1}^l\bt_j$. Choose lifted top degrees $x_j$ in widths $\bt_j$ and set $D_j=\sum_{k>j}x_k-\sum_{k<j}x_k$.
For a character $\chi$ with values in $w^\ZZ$, ordered multiplication for $\star$ induces a $U$-map
\[ \bigotimes_{j=1}^l Q_{\bt_j}[\chi_j]\big(v^{\eta(D_j)}\big)\longrightarrow Q_{\s}[\chi],\qquad \chi_j(u)=\chi(u)v^{\Lambda(u,D_j)}. \]
It is integral over $\A$ and its scalar on the top line is a unit in $\OO$.
\end{lemma}
\begin{proof}
By the translation formulas, translating factor $j$ by $u$ translates the whole product by $u$ and contributes $v^{\Lambda(u,D_j)}$. The relation $T_u=\chi(u)$ on the product thus imposes precisely $T_u=\chi_j(u)$ on this factor.
In~\eqref{eq:twist} the term raising factor $j$ in color zero acquires $v^{\eta(D_j)}$.
Both exponents are constant on the prescribed widths.
Thus the map preserves weights and intertwines raising for the indicated rotations.
The map then commutes with lowering by rank-one functoriality \cite[\S2.1]{QT}.
Integrality follows from finite theta multiplication \cite[Propositions 6.3 and 9.3]{Tang}.
At $w=1$ the map specializes to ordinary multiplication by Corollary~\ref{cor:special}.
The top functions have nonzero product in the domain $M$, proving the unit assertion.
\end{proof}

\section{Recognition of the tensor product}\label{sec:recognition}

We first work over an algebraic closure of $K$.
Fix a lift of each finite node to the cover. At node $i$ the Drinfeld polynomial has the form $P_i(u)=\mathsf P_i(u^{\nu_i})$. The degree of $\mathsf P_i$ equals the $i$-th coordinate of the highest finite weight. For $s>0$ let $W^{r,s}(b)$ be the KR module with only one nonconstant polynomial
\[ P_r(u)=\prod_{j=0}^{s-1}(1-bq_r^{s-1-2j}u^{\nu_r}). \]
We call $b$ the \emph{center}. Rotation by $z$ substitutes $zu$ for $u$, hence takes $b$ to $z^{\nu_r}b$. In untwisted type the initial parameter of \cite[Definition~2.2]{Naoi} is $bq_r^{1-s}$. For twisted type see \cite[Theorem~3.1 and \S5]{CPT} and \cite[Theorem~3.2 and Definition~3.18]{Her}.
At $s=0$ we use the trivial module.

We use two consequences of the classification by Drinfeld polynomials. The unique simple constituent carrying the top weight of an ordered tensor of simple modules has Drinfeld polynomials equal to the products of the corresponding factor polynomials. In untwisted type this follows by iteration from \cite[Lemma~2.3(i)]{Naoi}. In twisted type it follows from multiplicativity of the twisted $q$-character \cite[Theorem~3.4]{Her}. The tensor top has multiplicity one and its monomial is the product of the highest monomials. No cyclicity of the tensor is needed.

In a simple module of highest finite weight $\lambda$, the sum of the weight spaces at $\lambda-k\alpha_i$, $k\ge0$, is a simple rank-one loop module with polynomial $\mathsf P_i$, by \cite[Lemma~2.4]{Naoi} in untwisted type and \cite[Lemma~5.1]{CPT} in twisted type. Indeed, monomials in the negative Drinfeld generators span from the highest $\ell$-weight vector. Those of weight $-k\alpha_i$ use only generators in the orbit of $i$. Thus the indicated sum is exactly the cyclic rank-one submodule. In the four twisted families the vertices in each orbit are mutually nonadjacent. The rank-one algebra is therefore of type $A_1^{(1)}$, with parameter $q_i$. At a fixed vertex of the cover one uses $u^e$ as the rank-one variable.

These statements apply to the coproduct~\eqref{eq:cop}.
On a tensor with top weights $\lambda_a$, conjugating its iteration by
\[ D_0\big|_{\mu_1,\ldots,\mu_l} =v^{\sum_{a<b}((\mu_a,\mu_b)-(\lambda_a,\lambda_b))} \]
gives the iterated coproduct of \cite{Naoi}, whose two-factor formulas are $E_i\otimes1+K_i\otimes E_i$ and $F_i\otimes K_i^{-1}+1\otimes F_i$.
Indeed raising in position $a$ changes the exponent by $d_i\sum_{b\ne a}\wt_i(\mu_b)$, including for $i=0$.
The operator fixes the top and specializes to the identity at $w=1$.

We record the following consequence of the rank-one classification, extending the single-factor criterion of \cite[Lemma~5.5]{KR}.

\begin{lemma}\label{prop:character}
If the finite character of a simple type-one quantum loop module $V$ is $\prod_p\ch_{\g} W^{r_p,s_p}$ with all $s_p>0$, then $V$ is isomorphic to a tensor product of KR modules with these nodes and widths.
\end{lemma}
\begin{proof}
Factor $\mathsf P_i$ into \emph{$q_i$-strings} $\{bq_i^{s-1-2j}:0\le j<s\}$ in pairwise general position, meaning that for each pair one contains the other or their union is not a string. By \cite[\S\S4.7--4.11]{CP91} their lengths $l$, counted with multiplicity, satisfy
\[ \prod_l(1+x+\cdots+x^l)=\sum_{k\ge0}\dim V_{\lambda_{\s}-k\alpha_i}x^k=\prod_{p:r_p=i}(1+x+\cdots+x^{s_p}). \]
The second equality holds because only the $i$-strings through the tops contribute. For $n\ge2$ the multiplicity of the cyclotomic polynomial $\Phi_n$ counts the lengths with $n\mid l+1$. Descending from the largest $n$ recovers the multiset of lengths. The tensor product of the resulting KR modules has top constituent $V$ by the product formula. Equality of dimensions forces this tensor product to be simple.
\end{proof}

\subsection{The normalization at one node}
The simple constituent carrying the top of $C_{r,1}$ has polynomial $1-b_ru^{\nu_r}$ at $r$ and trivial polynomials elsewhere. Its finite character exhausts that of $C_{r,1}$, so $C_{r,1}$ is fundamental. By Proposition~\ref{prop:cancel} the extremal word acts on its top by one. Rotation by $z$ multiplies both this scalar and $b_r$ by $z^{\nu_r}$. All fundamental modules at $r$ are related by rotation over the algebraic closure. Thus the scalar determines $b_r$ independently of the compatible form.

In untwisted type each weight in the finite Weyl orbit of $\omega_r$ has a unique theta vector.
These vectors satisfy the extremal divided-power identities by Proposition~\ref{prop:middle}.
These identities, simplicity and the fundamental character give conditions (1)--(4) before (1.5) in \cite{KKK2}.
Thus $C_{r,1}$ is the fundamental module $V(\varpi_r)$ in their normalization, with $\varpi_r$ the level-zero fundamental weight projecting to $\omega_r$.
For the bipartite sign $o:I_0\to\{1,-1\}$ in \cite[(2.1)]{Naoi}, formula \cite[(1.5)]{KKK2} gives
\[ b_r/b_j=o(r)/o(j),\qquad b_r(1)=o(r)(-1)^{1-h_{\g}}, \]
where $h_{\g}$ is the Coxeter number. Only the common power of the quantum parameter in that formula depends on the scale of the invariant form.

\begin{lemma}\label{lem:pure}
For every position $p$, every $s>0$ and every character as in Lemma~\ref{lem:mult},
\[ Q_{s\ee_p}[\chi]\simeq W^{r_p,s}\big(b_{r_p}\chi(A_p)^{\nu_{r_p}}\big),\qquad C_{r,s}\simeq W^{r,s}(b_r). \]
\end{lemma}
\begin{proof}
Write $r=r_p$.
In width one the preceding character argument proves simplicity. The affine step contributes $\chi(A_p)^{\nu_r}$ by Proposition~\ref{prop:cancel}, giving the stated center.
For general $s$, apply Lemma~\ref{lem:mult} to $s$ copies of $\ee_p$.
Its image contains the top weight space. Thus the unique simple constituent carrying this weight in the tensor product also occurs in $Q_{s\ee_p}[\chi]$.
The product formula gives the parameters
\[ b_r\chi(A_p)^{\nu_r}v^{(s-1-2j)\nu_r L_{pp}},\qquad 0\le j<s. \]
For the translated and transposed seeds $\nu_r L_{pp}=d_r$ by Proposition~\ref{prop:cancel}.
The seed hypotheses alone also force this equality. In width two the seed character gives multiplicity one at $2\omega_r-\alpha_r$, by the rank-one calculation for $W^{r,2}$ in Lemma~\ref{prop:character}.
Unless the ratio of the two parameters is $q_r^{\pm2}$, the rank-one classification gives multiplicity two already in the top constituent. Thus $\nu_r L_{pp}=d_r$ by positivity in Proposition~\ref{prop:cancel}.
The parameters therefore form a single $q_r$-string for every $s$. Its simple constituent exhausts the dimension of $Q_{s\ee_p}[\chi]$.
For one seed $A_p=0$, giving the assertion for $C_{r,s}$. In particular $Q_{s\ee_p}[\chi]\simeq C_{r,s}(\chi(A_p))$ over $K$. Indeed the intertwining equations with the prescribed image of the top are linear over $K$ and have a unique solution over its algebraic closure.
\end{proof}

Thus on a single factor at $r$ the seed hypotheses force $\eta=(d_r/\nu_r)\cdot\mathrm{width}$. The identity $\eta(e_i)=a_i d_i$ in the proof of Proposition~\ref{prop:cancel} recovers $\mathrm{width}(x_i)=a_i d_i\nu_r/d_r=k_i t_r$.

For a single factor normalize the bilinear form $b$ of Section~\ref{sec:spectral} by $b(g,g)=0$, where $g$ is the exchange degree of the width-one top. The finite shifts and $g$ form a basis of $G$. Each chart variable of width $s$ has weight in $s\omega_r+\sum_{i>0}\ZZ\alpha_i$ by the KR character. Thus its degree is an integral combination of these basis vectors. Hence $Nb$ is integral on the degree lattice as soon as $N\Lambda$ is integral.

We now allow successive parts of a width to come from the same position. The relative order of the parts at that position determines their rotations.

\begin{theorem}\label{thm:module}
Let $\s=\sum_{j=1}^l t_j\ee_{p_j}$ be an ordered decomposition with $t_j>0$. Set
\[ \Delta_j=\sum_{\substack{k>j\\p_k=p_j}}t_k-\sum_{\substack{k<j\\p_k=p_j}}t_k =s_{p_j}-t_j-2\sum_{\substack{k<j\\p_k=p_j}}t_k . \]
There is a unique homomorphism of quantum loop modules
\begin{equation}\label{eq:subdivide}
 \bigotimes_{j=1}^l C_{r_{p_j},t_j}\bigl(\widehat q_{r_{p_j}}^{\Delta_j}\bigr)\longrightarrow Q_{\s}
\end{equation}
sending the tensor of the tops to the top. The map is surjective over $K$ and compatible with successive subdivisions. For distinct positions all rotations are trivial and the map is an isomorphism of absolutely simple modules. In the original order we denote it by
\[ \Psi_{\s}:T_{\s}:=\bigotimes_{p=1}^m C_{r_p,s_p}\longrightarrow Q_{\s}. \]
For a single factor the normalized maps are the associative products $\star$ defined above.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:mult} with $\bt_j=t_j\ee_{p_j}$ and $\chi=1$. The product of $t$ lifted unit tops at $p$ is nonzero by specialization. Only translates of the top of width $t\ee_p$ occur, all of the same exchange degree. Its degree is therefore $t[g_p]$. Choose the isomorphisms in Lemma~\ref{lem:pure} to preserve the tops. The translation character and the rotation in Lemma~\ref{lem:mult} together multiply the center of factor $j$ by a power of $v$ with exponent
\[ \nu_{r_{p_j}}\left(\sum_{k>j}t_k L_{p_jp_k}-\sum_{k<j}t_k L_{p_jp_k}\right)=d_{r_{p_j}}\Delta_j . \]
The equality follows from Proposition~\ref{prop:cancel} and $\nu_{r_p}L_{pp}=d_{r_p}$. By Lemma~\ref{lem:mult} the scalar on the top line is nonzero. Dividing the ordered product by this scalar gives \eqref{eq:subdivide}.

By Proposition~\ref{lem:tropical-iteration}, $Q_{\s}$ has connected
crystal. It is absolutely simple by \cite[Corollary~10.6]{QT} applied
to the full seed as a single exact factor, or by finite irreducibility
for $P_r$. Hence every nonzero map in \eqref{eq:subdivide} is
surjective and is nonzero on the tensor top, which spans the weight
space of weight $\lambda_{\s}$. The difference of two normalized
maps vanishes on this line, proving uniqueness. The intertwining
equations over $K$ have a unique solution over its algebraic closure,
so the map descends to $K$. For distinct positions the dimensions
agree by \eqref{eq:crystal}.

When we subdivide $t_j$ into consecutive parts, the exponent of each new part is $\Delta_j$ plus its exponent within the subdivision. Rotate the map for the subdivision by $\widehat q_{r_{p_j}}^{\Delta_j}$ before composing with \eqref{eq:subdivide}. The composite has the prescribed rotations and preserves the top, so uniqueness gives compatibility.

For a single factor the top is a cluster variable in width one by Lemma~\ref{lem:common}, which uses only the crystal and splitting. Its based powers are the tops in all widths. Since $b(g,g)=0$ and $\Lambda$ is alternating, their $\star$-product is already normalized for~\eqref{eq:cop}.
\end{proof}

In particular the Drinfeld tuple of the full module has $i$-th polynomial
\[ \prod_{p:r_p=i}\prod_{j=0}^{s_p-1}(1-b_iq_i^{s_p-1-2j}u^{\nu_i}). \]
Repeated occurrences of a node thus have the same center even when their widths differ.

\section{The two integral structures}\label{sec:forms}

We first identify the extremal lines in one cluster for each finite Weyl translate of the top. This gives a common normalization for the Laurent form and the crystal lattice at infinity.

\subsection{The extremal lines}
Write $W_0$ for the finite Weyl group.
For each position $p$ let $h_p^+$ and $\ell_p$ be the classical theta functions of width $\ee_p$ on the top and finite lowest lines, respectively.

\begin{lemma}\label{lem:common}
Fix $w'\in W_0$. One cluster contains all the theta functions of widths $\ee_p$ and weights $w'\omega_{r_p}$.
For $m\ge2$ they are mutable variables.
Their monomial with exponents $\s$ is the theta function of weight $w'\lambda_{\s}$ in that width.
In particular, one cluster contains all $h_p^+$, and another contains all $\ell_p$.
\end{lemma}
\begin{proof}
Choose a surviving frozen variable of width $\bt=(t_1,\ldots,t_m)$. Each $t_p$ is positive. By Proposition~\ref{lem:tropical-iteration} a word of maximal raises takes it to a product $H_1\cdots H_m$ in one cluster with $H_p$ of width $t_p\ee_p$. For $m=1$ use the empty word. By Lemma~\ref{lem:orbit} we can continue by maximal raises from this product to the vertex of weight $w'\lambda_{\bt}$.

By the Leibniz rule in a domain maximal divided derivatives act multiplicatively. They realize maximal raises and take all monomials of one cluster to monomials in a common cluster \cite[Theorem~11.3]{Theta}. Hence at the end we have cluster monomials $P_p$ of widths $t_p\ee_p$ in a single cluster, with total weight $w'\lambda_{\bt}$. Pair the weights with $w'\rho^\vee$, where $\rho^\vee$ is the sum of the finite fundamental coweights. On each factor this functional attains its unique maximum on the weight $t_p w'\omega_{r_p}$. The sum attains the sum of the maxima, so each $P_p$ has that weight.

Let $\xi_p$ be the $g$-vector of the vertex of width $\ee_p$ and weight $w'\omega_{r_p}$. Tropical mutation is positively homogeneous. Hence $t_p \xi_p$ satisfies every source inequality and is regular by the source criterion. Its width and weight agree with those of $P_p$, whence $g(P_p)=t_p \xi_p$ by multiplicity one. Thus $\xi_p$ has nonnegative coordinates in our common cluster.

Every variable has nonnegative width and none has width zero, since $B_{\mathbf 0}$ is a singleton. Each monomial of unit width is therefore a single variable. For $m\ge2$ these variables are mutable since the frozen variables have positive width in every position. Their products have the required widths and weights, so multiplicity one identifies the corresponding theta functions.

We record also that no mutable exchange row vanishes. The original rows are nonzero by full row rank, and each new row is nonzero in its paired sink chart. A zero row would persist under mutation in either direction.
\end{proof}

Write $h_{\s}$ for the corresponding based top monomial in the quantum quotient. It is the unique top theta vector, since we can lift the cluster to the extension and all auxiliary translates agree in the quotient.

\subsection{Cyclicity over the Laurent ring}
Let $\tau$ be the anti-involution interchanging $E_i,F_i$ and fixing $K_i$. Write $V^\tau$ for the \emph{transpose dual}, with $(a\ell)(x)=\ell(\tau(a)x)$. Let $u_{\s}\in Q_{\s}^\tau$ be the functional supported on the top line with $u_{\s}(h_{\s})=1$.

Write $U_\A^-$ for the subalgebra generated by the divided powers of all $F_i$, including $F_0$.
We prove cyclicity of the transpose dual over the Laurent ring by working over every residue field.

\begin{theorem}\label{thm:dual}
Set $S=\A[Z]$. Let $\widetilde M_{\s,\A}$ denote the free $S$-module of regular theta functions in width $\s$, and $\widetilde u_{\s}$ the $S$-linear functional equal to one on a chosen lift of the top and zero off its weight. Then
\[ \op{Hom}_{S}(\widetilde M_{\s,\A},S)=S U_\A^- \widetilde u_{\s}=S U_\A \widetilde u_{\s}. \]
This equality commutes with arbitrary base change. In particular
\[ \op{Hom}_{\A}(Q_{\s,\A},\A)=U_\A^- u_{\s}=U_\A u_{\s}. \]
Every normalized map \eqref{eq:subdivide} takes the tensor product of the factor Laurent forms into $Q_{\s,\A}$.
\end{theorem}
\begin{proof}
Fix a homomorphism from $S$ to a field. We claim that in the resulting theta module \emph{every nonzero weight-graded subspace stable under the positive divided powers contains the top line}.

Following \cite[proof of Proposition~8.8]{Theta}, choose in this subspace a nonzero weight vector with as few nonzero theta coefficients as possible. Fix a color $i$, and let $k$ be the largest raising length among its terms. By Lemma~\ref{lem:positive}, $E_i^{(k)}$ kills all shorter terms and sends the others to distinct basis vectors up to translation units. Indeed, $\widetilde f_i^{\,k}$ recovers each surviving vertex, and the units remain nonzero in the field. Hence the image is nonzero. Minimality forces every term to survive, and the image again has minimal support.

By Lemma~\ref{lem:orbit}, a sequence of maximal raises takes any one chosen term to the top. Applying the corresponding divided powers to the vector, we obtain a nonzero vector in the one-dimensional top weight space. This proves the claim.

Reduce the $S$-dual at any maximal ideal of $S$. If the image of $S U_\A^-\widetilde u_{\s}$ were proper, its annihilator would be a nonzero weight-graded subspace stable under the positive divided powers. It cannot contain the top line, a contradiction. The cokernel is finite over $S$, so Nakayama's lemma gives the first equality. Since $\widetilde M_{\s,\A}$ is finite free, dualization commutes with base change, and the spanning property passes to every coefficient ring. Taking the trivial character gives the assertion for $Q_{\s,\A}$.

Let $P$ denote the map \eqref{eq:subdivide}. Then $u_{\s}\circ P$
is the tensor top functional. Since the rotations are Laurent units,
divided powers preserve the tensor Laurent form. For $x$ in this form
and $a\in U_\A^-$ we have
$(a u_{\s})(Px)=(u_{\s}\circ P)(\tau(a)x)\in\A$.
The generation statement and duality for finite free modules give $Px\in Q_{\s,\A}$.
\end{proof}

Finite divided powers interchange the top and lowest functionals. Hence either generates the dual over $U_\A$.

\subsection{The global cluster basis and the crystal lattice}
Let $\LL_{\s}=\sum_P\A_\infty P h_{\s}$, where $P$ ranges over words in the upper Kashiwara operators of all colors, including the empty word. The \emph{bar involution} on the torus inverts $w$, fixes based monomials and reverses products. It fixes theta functions, commutes with $E_i$ by the sink formula and with $F_i$ by rank-one uniqueness, and descends at character one.

A triple of lattices at infinity, at zero and over $\A$ is \emph{balanced} if their intersection maps isomorphically onto the reduction of the first lattice modulo $w^{-1}$. The inverse map gives the global lifts.

\begin{corollary}\label{thm:balanced}
The map $\Psi_{\s}$ identifies the upper tensor crystal lattice with $\LL_{\s}$. On crystal bases it sends a vertex of $B_{\s}$ with factor $g$-vectors $(x_1,\ldots,x_m)$ to the residue indexed by $\Phi^{-1}(x_1,\ldots,x_m)$. The triple $(\LL_{\s},\overline{\LL_{\s}},Q_{\s,\A})$ is balanced. The resulting upper global basis consists of the images of the global cluster basis at the trivial character.
\end{corollary}
\begin{proof}
On $Q_{\s}$ the crystal lattice spanned by the images of the global cluster basis, its bar conjugate and $Q_{\s,\A}$ form a balanced triple by \cite[Proposition~2.1]{QT} applied to the full seed itself, or by the monomial formulas for a single polynomial factor. By Lemma~\ref{lem:common} the top $h_{\s}$ is the based top monomial. In both the tensor and target lattices, upper Kashiwara paths from the top span the reduction by connectedness, and therefore generate the lattice by Nakayama's lemma. The isomorphism of Theorem~\ref{thm:module} takes top to top and commutes with these paths by the rank-one string decompositions. It identifies the two lattices and induces the inverse shear, since this crystal map agrees on the top and commutes with every arrow.
\end{proof}

\subsection{The quantum upper algebra}
On the compatible extension of Section~\ref{sec:spectral} let $\widetilde\up_\A$ be the intersection of the quantum chart rings over $\A$, with the original frozen variables polynomial. Write $\widetilde M_\A$ for the $\A$-span of the regular quantum theta functions there. Normalized translations make both algebras modules over $S=\A[Z]$. Indeed, on a homogeneous sum of exchange degree $[a]$,
\[ T_u x=v^{-\Lambda(u,a)} X^u x\qquad(u\in Z). \]
Compatibility makes the exponent independent of the representative. The formula agrees in every chart and extends by the finite exchange-homogeneous decomposition of each element.

\begin{corollary}\label{cor:quantumupper}
On this extension $\widetilde\up_\A=\widetilde M_\A$.
In each width the inclusion in any chart ring splits as a map of $S$-modules.
The same equality holds over $K$, where the module quotient in width $\s$ by a translation character $\chi:Z\to K^\times$ is $Q_{\s}[\chi]$.
\end{corollary}
\begin{proof}
By Proposition~\ref{lem:tropical-iteration} the mutable matrix admits a reddening sequence. On our compatible extension, \cite[Proposition~4.7]{FL} therefore gives the regular theta basis over $\ZZ[w^{\pm1}]$, using the integral pair $N\Lambda,ND$ and keeping precisely the original frozen variables polynomial. We explain the passage to $\A$ and $K$ and then prove the splitting over $S$.

In each chart the based monomials with zero auxiliary exponents form a basis over the group ring of translations. Under mutation at $k$, terms of exponent $r$ at $k$ have exponent $-r$ at the new variable. Terms with different exponents remain independent over the skew field of the other variables.

Fix the opposite exponents $r,-r$ and expand from the chart where the exponent is nonnegative. The expansion of a based monomial is supported on a segment parallel to the exchange row after forgetting auxiliary entries. The projected row is nonzero by the proof of Lemma~\ref{lem:common}. Order the exponents by a linear functional positive on that row, breaking ties lexicographically. For fixed $r$, the greatest exponent is obtained by adding a fixed vector to the other coordinates. These greatest exponents are distinct and have unit coefficients in $\ZZ[w^{\pm1}][Z]$, including the translations.

Consequently integrality of the coefficients in one chart implies integrality in the adjacent chart whenever both expansions are Laurent polynomials over $K$. To invert the expansion, recover the coefficient of the greatest term by division by a unit, subtract its contribution and continue on the finite support. Thus for an upper element over $\A$ or $K$, clearing scalar denominators in one chart clears them in every chart. The basis assertion follows over both rings. Taking the module quotient in width $\s$ over $K$ gives $Q_{\s}[\chi]$ by definition.

For each width $\s\ge0$ we choose one theta representative per vertex of $B_{\s}$, giving a finite $S$-basis of the upper component. We show that the representatives remain independent in any chart after reduction modulo a maximal ideal of $S$. The expansion with $r\ge0$ above stays injective after reduction because its greatest terms have distinct exponents and unit coefficients. Hence a combination of representatives vanishes after reduction in one chart if and only if it vanishes in the adjacent chart.

The common kernel is weight graded, since the auxiliary variables have weight zero.
It is stable under every positive divided power by the monomial formula in the appropriate sink chart.
By the argument over residue fields in Theorem~\ref{thm:dual}, a nonzero kernel would contain the top line.
The top is a based monomial in some chart by Lemma~\ref{lem:common}, so its reduction there is nonzero.

In each chart the representatives involve only finitely many
monomials up to translation. The maximal minors of their coefficient
matrix generate the unit ideal of $S$. Combining the corresponding
adjugates gives an $S$-linear left inverse, which we extend by zero
on the remaining chart monomials.
\end{proof}

\begin{lemma}\label{lem:marked-interval}
Let $J$ be an interval of positions, and let the widths outside $J$ be zero. Work over a Laurent polynomial ring $\mathcal B=\A[t_1^{\pm1},\ldots,t_b^{\pm1}]$. Evaluate the auxiliary translations by a character $\chi:Z\to w^\ZZ t_1^\ZZ\cdots t_b^\ZZ$. Call the resulting quotient the \emph{marked component}. Suppose $\chi(A_p)=a$ for all $p\in J$. Then the marked component is isomorphic over $\mathcal B$ to the Laurent form for the sublist $J$ rotated by $a$, with the tops identified.
\end{lemma}

\begin{proof}
First set each $t_i=w^{k_i}$ for integers $k_i$ and work over $K$. Apply Lemma~\ref{lem:mult} to the pure widths in $J$. As in Theorem~\ref{thm:module}, Lemma~\ref{lem:pure} and Proposition~\ref{prop:cancel} give one rotation $\chi(A_p)=a$ per active position. The product is nonzero on the top line. The source is the common rotation of an absolutely simple tensor product, and dimensions agree. This gives the required isomorphism over $K$.

Over $\mathcal B$ both transpose duals are generated by their top functionals under the divided powers by Theorem~\ref{thm:dual}. Rotation only multiplies divided powers by units. The relations among words on the two generators agree after every specialization just considered. They therefore agree over $\mathcal B$, since both modules are free and the grid of powers of $w$ is Zariski dense over $K$. Matching generators and dualizing proves the assertion.
\end{proof}

\section{Classical collision points and fusion}\label{sec:fusion}
The glued dual is the fiber of a cyclic lattice. At a collision
the image of this fiber in the specialized tensor product can be
smaller. We use this distinction to determine the local fusion
products and compute the denominator of the exchange determinant.
We treat $A_{2n}^{(2)}$ last because its construction uses fusion
for two untwisted factors.
\subsection{Marked multiplication and cyclic modules}

In this subsection and the next we work at $v=1$ over $\CC$ for any connected affine diagram. In a full gluing as in \cite[\S\S10--11]{QT} each factor admits reddening and has exact pairs with matching Cartan data and symmetrizers. We take nonzero finite-dimensional components for exchange gradings preserved by the operators and assume their crystals are connected. We address the polynomial KR factors below.

For a pinned automorphism $\varsigma$ of order $e$ on a simple Lie algebra $\mathfrak a$, choose a primitive $e$th root $\omega$. Write $\mathfrak a_j=\ker(\varsigma-\omega^j)$, $s=t^e$ and
\[ \mathfrak l=\bigoplus_{m\in\ZZ}t^m\mathfrak a_m,\qquad \mathfrak g=\mathfrak a_0 . \]
The affine generator $E_0$ has loop degree one \cite[\S6.2]{CT}, and rotation by $z$ substitutes $zt$ for $t$. The \emph{support} of a loop module consists of the nonzero points in the $s$-line with nontrivial jet action \cite[Lemma~8.7]{Theta}. For the \emph{loop dual} $V^\dagger$ we transpose the action through $t^mX\mapsto t^m\rho(X)$, where $\rho$ interchanges the pinned Chevalley generators of $\mathfrak a$ and fixes the Cartan. Unlike $\tau$ in Section~\ref{sec:forms}, this anti-involution preserves loop degree. It commutes with $\varsigma$, so duality preserves weights and commutes with rotations and tensor products. By \cite[Proposition~8.8]{Theta} and \cite[Corollary~10.6 and Theorem~11.2]{QT}, the greatest finite weight has multiplicity one and the normalized functional $\xi_V$ on it generates $V^\dagger$.

For two factors $V,W$, let $Z$ denote the relative spectral parameter.
In weight $\mu$ take the reduced denominator of the quantum exchange determinant,
normalized to have constant term one. Denote its specialization at $w=1$
by $D_\mu^{\rm cl}(Z)$. By \cite[Theorem~4.4]{QR} this polynomial has
degree $S_\mu$, the sum of the normalized local coenergies in weight
$\mu$. It is the determinant of \emph{marked multiplication} in the
reverse order $W,V$, with the auxiliary variable corresponding to the unit
column at the affine joining vertex set equal to $Z^{-1}$.

For $z\ne0$ work over $\mathcal O_z=\CC[Z^{\pm1}]_{(Z-z)}$.
Let $T_z=W^\dagger\otimes V^\dagger(Z^{-1})$ and let $C_z$ be
the cyclic submodule generated by $\xi_W\otimes\xi_V$.
By \cite[Theorem~11.2 and Corollary~11.3]{QT} the transpose of marked
multiplication identifies the glued dual with $C_z$. Thus
\[ \operatorname{ord}_{Z=z}D_\mu^{\rm cl}=\operatorname{length}_{\mathcal O_z}(T_z/C_z)_\mu . \]

\emph{Polynomial factors.}
For a left-associated KR list realize rotations $a_p$ by a common rotation $a_1$ and marks $a_p/a_1$ at the successive joins. For two groups make their cut the last join, marking it by the right rotation divided by the left and all inner joins by one. Lemma~\ref{lem:marked-interval} gives the indicated pure components, also after specialization to units. The classical transpose takes the top functional to the tensor of the top functionals by Lemma~\ref{lem:common}. Equivariance and Theorem~\ref{thm:dual} identify its image with the cyclic span. Indeed, both anti-involutions act bijectively on the enveloping algebra, so they give the same span of transposed operators. For generically disjoint supports, interpolation gives the whole tensor over the fraction field, hence injectivity over the domain by freeness and equality of ranks.

To compute the quantum denominator replace $P_r$ of width $s$ by two glued copies in width $(s,0)$. This seed has exact pairs and reddening by Proposition~\ref{lem:tropical-iteration}. Lemma~\ref{lem:marked-interval} and Corollary~\ref{thm:balanced} identify the module, top and crystal. Uniqueness of normalized exchange and invariance of its denominator under constant changes of basis give the same determinant formula by \cite[Theorem~4.4]{QR}. The cyclic span depends only on the rotated modules and generators, so the local lengths agree.

\subsection{The cyclic fiber and the fusion product}\label{sec:general-fusion}

Let $U_1,\ldots,U_m$ be finite-dimensional cyclic graded $\mathfrak a[y]$-modules with weight vectors $\xi_j$ as generators in degree zero, where $Xy^k$ has degree $k$. Write $T=\bigotimes_j U_j$ and $\xi=\bigotimes_j\xi_j$. For distinct $c_j\in\CC$, including possibly zero, translate the $j$th factor by substituting $y+c_j$ for $y$. The tensor is cyclic by the Chinese remainder theorem since each factor is killed by sufficiently high currents. Let $F_dT$ be the span of words of total current degree at most $d$ on $\xi$, with $F_{-1}T=0$. The Feigin--Loktev \emph{fusion product} is $\op{gr}_F T$ \cite[Definition~1.7]{FeLo}.

\begin{lemma}\label{lem:rees}
Over $H=\CC[[h]]$ translate the factors by $hc_j$. Write $T_H=T[[h]]$ and let $C_H$ be the cyclic lattice generated by $\xi$ in $T_H$. Then $C_H/hC_H$ is the fusion product as a cyclic current module.

Let $I_\ell T=\bigoplus_{j\le\ell}T[j]$ for the internal grading of $T$, with $I_{-1}T=0$. We have $F_dT\subseteq I_dT$. In weight $\mu$ the Smith exponents of $C_H\subseteq T_H$ are $d-\ell$, each pair $(d,\ell)$ contributing with multiplicity
\begin{equation}\label{eq:relative}
 \dim\left(\frac{F_dT\cap I_\ell T}
 {(F_{d-1}T\cap I_\ell T)+(F_dT\cap I_{\ell-1}T)}\right)_\mu .
\end{equation}
In particular
\[ \op{length}_H(T_H/C_H)_\mu =\sum_{d\ge0}d\dim(\op{gr}_F^dT)_\mu-\sum_{\ell\ge0}\ell\dim T[\ell]_\mu . \]
\end{lemma}
\begin{proof}
Let $A_h,A_1$ denote the actions at shifts $hc_j,c_j$. All internal degrees are nonnegative by cyclicity. The operator $D_h$ multiplying degree $\ell$ by $h^\ell$ is injective, and the binomial expansion gives
\[ D_h A_h(Xy^k)=h^k A_1(Xy^k)D_h. \]
Thus $D_h$ identifies $C_H$ with $\mathcal R_F=\sum_{d\ge0}h^dH F_dT$, since a word of degree $d$ produces $h^d$ times its value at the fixed shifts. The map $v+F_{d-1}T\mapsto h^dv+h\mathcal R_F$ identifies $\op{gr}_F T$ with $\mathcal R_F/h\mathcal R_F$. The identity above gives equivariance for the action of $h^k A_1(Xy^k)$ on $\mathcal R_F$. Thus $C_H/hC_H$ identifies with the fusion product even if $C_H/hC_H\to T_H/hT_H$ has a kernel.

Likewise $D_h T_H=\mathcal R_I$, and the binomial expansion at the fixed shifts gives $F_dT\subseteq I_dT$. In each weight take complements representing \eqref{eq:relative}. Since the two denominator spaces intersect in $F_{d-1}T\cap I_{\ell-1}T$, induction on $d+\ell$ expresses $F_dT\cap I_\ell T$ as the direct sum of the complements with indices $(d',\ell')\le(d,\ell)$ coordinatewise. A basis vector at $(d,\ell)$ contributes $h^d$ in $\mathcal R_F$ and $h^\ell$ in $\mathcal R_I$. This gives the stated exponents and their sum.
\end{proof}

Now take a list of boundary factors $V_j$ as above. Write $M$ for the classical component of the full gluing and $U_j=V_j^\dagger$ with generator $\xi_j=\xi_{V_j}$. For paths $z_j\in1+hH$ with pairwise disjoint rotated supports over $\CC((h))$, let $C_H$ be the cyclic span of $\xi$ in the tensor of $U_j(z_j)$ over $H$. By \cite[Theorem~11.2]{QT} and the preceding verification for type $A$ there is a unique isomorphism $M^\dagger\simeq C_H/hC_H$ matching the generators.

\begin{theorem}\label{th:fusion}
Suppose the $U_j$ are supported at a single common point $s=a^e\ne0$. Use the same branch $a$ to identify their local actions with ambient current actions in $y=t-a$. Assume that each $U_j$ admits a grading with $\xi_j$ of degree zero and $Xy^k$ of degree $k$ for $X\in\mathfrak a$. For arbitrary distinct $c_1,\ldots,c_m\in\CC$ the Feigin--Loktev fusion product of the $U_j$ at these shifts is isomorphic to $M^\dagger$ as a cyclic $\mathfrak a[y]$-module. The grading on $M^\dagger$ is independent of the shifts.
\end{theorem}

\begin{proof}
Choose $z_j=1+hc_j/a$, so the points $(a+hc_j)^e$ have distinct linear terms. Suppose $\mathfrak a\otimes y^{n_j}\CC[y]$ kills $U_j$, and set $N=\sum_j n_j$. The rotated action factors through the jets defined by $\prod_j(s-(a+hc_j)^e)^{n_j}$, hence so does its restriction to $C_H$. On the fiber this gives a fixed ambient action through
\[ \mathfrak l/(s-a^e)^N\mathfrak l \simeq \mathfrak a\otimes\CC[y]/(y^N),\qquad t^kX\longmapsto (a+y)^k X . \]

In $R=H[y]/\bigl(\prod_j(y-hc_j)^{n_j}\bigr)$, $t=a+y$ is a unit. Modulo $h$, $R$ becomes $\CC[y]/(y^N)$ and $s-a^e$ has linear coefficient $ea^{e-1}\ne0$. Thus $1,s-a^e,\ldots,(s-a^e)^{N-1}$ form an $H$-basis. Multiplication by $t^k$ is invertible, so the image of $H\otimes\mathfrak l$ contains $\mathfrak a_k$ with all coefficients in $R$. The loop and polynomial current actions therefore give the same cyclic lattice.

On factor $j$ rotation substitutes $z_jy+hc_j$ for $y$. Conjugation by $z_j^{-\ell}$ on degree $\ell$ removes the dilation and fixes the generator. Lemma~\ref{lem:rees} gives the fusion product. The grading is unique since homogeneous words on the fixed generator have prescribed degrees.
\end{proof}

Fusion can also be iterated under these hypotheses. Each intermediate gluing has connected crystal by \cite[Corollary~10.6]{QT}. The jet description above gives it the same single support when nontrivial, and its dual carries the grading just constructed. Apply Theorem~\ref{th:fusion} at each cut and use associativity of full gluing \cite[Theorem~5.3]{CT}. This proves both assertions of \cite[Conjecture~1.8]{FeLo} for this class of cyclic modules. In twisted type the statement concerns the ambient jets at a nonzero point.

\begin{corollary}\label{cor:moment}
For two factors as in Theorem~\ref{th:fusion}, let $T[\ell]$ be the internal grading on $W^\dagger\otimes V^\dagger$. For $0\le k<e$ let $\mathcal F_k[d]$ be degree $d$ of the fusion product of $W^\dagger$ and $(\varsigma^{-k})^*V^\dagger$ at shifts $0,a$, where the pullback acts on $\mathfrak a$ and fixes $y$. Use weights on the invariant finite Cartan. At $Z=\omega^k$ the Smith exponents of the classical marked multiplication are given by \eqref{eq:relative} for this pair of shifted modules. In particular
\[ \op{ord}_{Z=\omega^k}D_\mu^{\rm cl} =\sum_{d\ge0} d\dim\mathcal F_k[d]_\mu -\sum_{\ell\ge0}\ell\dim T[\ell]_\mu . \]
The sum of these differences over $k$ is $S_\mu$. In untwisted type there is only the term at one.
\end{corollary}
\begin{proof}
Set $Z=\omega^k/(1+h)$. The reversed tensor uses the twist $Z^{-1}=\omega^{-k}(1+h)$ on $V^\dagger$. Since $X(\omega^{-k}t)=\varsigma^{-k}X(t)$ for a twisted loop, the constant rotation gives the stated pullback, preserving the internal degrees and finite weights. The remaining rotation is $1+h$ as in the Rees calculation for shifts $0,a$. The change of parameter preserves elementary divisors since $Z-\omega^k$ is a unit times $h$. The formula follows from Lemma~\ref{lem:rees}. By \cite[Corollary~11.3]{QT} the only possible zeros are the roots of $Z^e=1$, giving the sum.
\end{proof}

\begin{example}
Take three standard $\mathfrak{sl}_2$ evaluation modules at $z_j\in1+hH$, distinct over $\CC((h))$. One simple root below the top, negative modes give the image of
\[ H[T]\big/\bigl(\textstyle\prod_j(T-z_j)\bigr)\longrightarrow H^3,\qquad P\longmapsto (P(z_j))_j. \]
The Vandermonde determinant is nonzero, so the cyclic fiber here is $\CC[T]/(T-1)^3$, although its image in the specialized tensor is only the diagonal line. The cokernel has length $\sum_{i<j}\op{ord}_h(z_i-z_j)$, which depends on the paths.
\end{example}

\subsection{Support of the KR factors}\label{sec:kr-support}

We return to the KR seeds of Section~\ref{sec:seeds}. From here on $s$ denotes width and $t^e$ the support coordinate. Let $\iota$ be the pinned opposition of $\mathfrak a$, induced by the negative of its longest Weyl element. It commutes with $\varsigma$ and restricts to opposition on $\g$. Indeed the longest element on the cover takes the invariant dominant chamber to its negative. Extend $\iota$ coefficientwise to loops and define
\[ V^\vee=\op{Hom}_{\CC}(V,\CC),\qquad (X\ell)(v)=-\ell(\iota(X)v). \]
Thus the highest functional in $M_{\s}^\vee$ evaluates on the lowest line of $M_{\s}$. With $\ell_p$ as in Lemma~\ref{lem:common}, write $\ell_{\s}=\prod_p \ell_p^{s_p}$ and let $u_{\s}^-$ be the functional equal to one on $\ell_{\s}$ and zero off that weight.

The two duals $V^\dagger,V^\vee$ are isomorphic on finite jets. On the cover $-\iota\rho$ is inner, since it acts on the Cartan as the longest element and a torus element corrects the scalars on the simple root vectors. Choose a branch at each support point. Let $g$ be the product of constant group elements implementing this automorphism on the respective jets. Then $V^\dagger\to V^\vee,\ \ell\mapsto\ell\circ g^{-1}$, intertwines the actions and exchanges the supporting extremal lines. We normalize it to match the generators, transporting the branches under rotation.

Let $K_{j,s}$ denote the graded KR module at zero for $\mathfrak a[y]$ at the covering vertex $j$, as in \cite[Definition~2.7]{Naoi}. We write $\omega_j$ also for a fundamental weight of the cover when the index is a covering vertex. For a choice $\mathsf a_c^e=c\ne0$, write $\operatorname{sh}_c$ for restriction of a module supported at zero along expansion at $t=\mathsf a_c+y$. Thus a loop $X(t)$ acts by $X(\mathsf a_c+y)$ modulo a sufficiently high power of $y$.

Let $\lambda$ be the highest weight of a factor $V$. At a finite node $i$ choose a lift $\beta$, with negative simple generator $f_\beta$ and fundamental coweight $\varpi_\beta^\vee$. For $n\in\ZZ$ set
\[ \mathsf f_n=t^{\nu_i n}\sum_{j=0}^{o_i-1}\omega^{-\nu_i nj}\varsigma^j f_\beta,\qquad \mathsf h_n=t^{\nu_i n}\sum_{j=0}^{o_i-1}\omega^{-\nu_i nj}\varsigma^j\varpi_\beta^\vee . \]
The $\mathsf f_n$ span the loop weight space of weight $-\alpha_i$, since restriction of roots preserves height. By cyclicity and the Poincar\'e--Birkhoff--Witt theorem, $T^n\mapsto\mathsf f_n\xi_V$ maps $\CC[T^{\pm1}]$ onto $(V^\dagger)_{\lambda-\alpha_i}$. Its kernel is an ideal since $[\mathsf h_n,\mathsf f_m]=-\mathsf f_{n+m}$ and the top is a line. Let $P_{V,i}$ be its monic generator with nonzero constant term. Thus $\deg P_{V,i}=\dim V_{\lambda-\alpha_i}$.

The support consists exactly of the $A^{o_i}$ for roots $A$ of the $P_{V,i}$. Indeed $t^e$ shifts the mode index by $o_i$. If $p(t^e)$ kills the loop action then $P_{V,i}(T)$ divides $p(T^{o_i})$. Taking $p$ with zeros precisely at the support gives one inclusion. Conversely, at a point absent from the list, interpolation makes all simple negative jets kill the generator. The positive currents and then their Cartan brackets also kill it, so cyclicity excludes the point.

\begin{lemma}\label{lem:single}
For the classical component $V$ of a single factor at $r$ in width $s>0$, there is one support point $c_r$. For each choice of $\mathsf a_{c_r}$ there is a unique vertex $\widehat r$ over $r$ such that $V^\vee\simeq\operatorname{sh}_{c_r} K_{\widehat r,s}$. Both $c_r$ and $\widehat r$ are independent of $s$.
\end{lemma}
\begin{proof}
Work first with the cyclic generator $\xi$ of $V^\dagger$. The simple-root calculation of Lemma~\ref{prop:character} gives $P_{V,i}=1$ for $i\ne r$ and $P_{V,r}=T-A$ for some $A\ne0$. Thus the only support point is $c=A^{o_r}$. Choose $a^e=c$. At this branch the modes for a lift $\beta$ of $r$ expand as
\[ \mathsf f_n=\sum_{j=0}^{o_r-1}T_j(y)^n f_{\varsigma^j\beta},\qquad T_j(y)=\omega^{-\nu_r j}(a+y)^{\nu_r}. \]
Since the $T_j(0)$ are the distinct $o_r$-th roots of $c$, exactly one equals $A$. Also $T'_j(0)\ne0$. For any jet order $N$, the Chinese remainder theorem identifies polynomials modulo $\prod_j(T-T_j(0))^N$ with tuples of polynomials $P(T_j(y))$ modulo $y^N$. On the generator we have $\sum_n p_n\mathsf f_n\xi=P(A)\mathsf f_0\xi$ for $P(T)=\sum_n p_nT^n$. Taking $N$ large enough for the action, we find that $(f_{\varsigma^j\beta}\otimes y^l)\xi$ is nonzero precisely for $l=0$ and the lift
\[ \widehat r=\varsigma^j\beta,\qquad \omega^{-\nu_r j}a^{\nu_r}=A . \]
The same interpolation for $i\ne r$ gives zero for all their modes.

All positive root currents kill $\xi$, since positive roots of the cover restrict to positive sums of simple roots. Taking brackets of $e_i$ with $f_i\otimes y^l$ for $l>0$ shows that the positive-degree Cartan currents also kill $\xi$. The constant highest weight is $s\omega_{\widehat r}$ on the cover by restriction to $\g$ and finite integrability. These are the defining relations of $K_{\widehat r,s}$, so this module surjects onto the cyclic jet module. Dimensions agree by \cite[Proposition~2.8]{Naoi} and, when $e>1$, the folding formula \cite[Theorem~8.1]{Her} evaluated at all variables equal to one.

By Lemma~\ref{lem:common}, transposed multiplication from $s$ copies of width one sends $\xi$ to the tensor of their normalized top functionals. The image of $\mathsf f_0\xi$ is nonzero by the finite $r$-string. Applying $\mathsf f_1-A\mathsf f_0$ to this tensor therefore forces $A$ to equal its width-one value. The comparison of duals proves the assertion.
\end{proof}

In width one the degree-zero quotient of $V^\dagger$ dualizes through $\rho$ to a simple evaluation submodule of $V$, of covering highest weight $\omega_{\widehat r}$ at $\mathsf a_{c_r}$. The point is unchanged since $\rho$ fixes $t$. By multiplicity one the submodule contains every finite extremal line. On these lines maximal divided powers have coefficient one in the theta basis by Proposition~\ref{prop:middle}.

\emph{Untwisted type.} Choose a primitive Chevalley vector $f_\theta$ and the coordinate $t$ such that $E_0=tf_\theta$. In the convention of \cite{Naoi} write $t=\kappa t_N$. Then $b_r$ is a unit at $v=1$ by Section~\ref{sec:recognition}. The classical limit of $W^{r,1}(b_r)$ has a simple evaluation quotient at $\kappa b_r(1)$ by \cite[Definition~2.7 and Proposition~2.8]{Naoi}. The extremal word acts by one on its top, as it does on the evaluation submodule above. At a point $a$ this scalar is $a$ times the scalar at one. The latter is a sign because finite Weyl representatives preserve the Chevalley lattice and conjugate a long simple root vector to $f_\theta$ up to sign. Hence $c_r=\kappa b_r(1)=\pm1$, and the formula for $b_r/b_j$ gives the bipartition. In type $A_{n-1}$ with $E_0=tE_{n1}$, the matrix unit $E_{n1}$ replaces the first letter of the initial $r$-wedge by $n$. Moving that letter past the other $r-1$ letters gives $c_r=(-1)^{r-1}$, including both ends.

More generally, in the translated chart at $a\ne0$, the geometric currents are $E_i(a)=\lambda_i M_i\partial_{x_i}$, $F_i(a)=\lambda_i^{-1}N_i\partial_{x_{\sigma(i)}}$ by \cite[Proposition~5.3]{KR}. Conjugating by the finite torus absorbs the finite scalars and leaves $\prod_i\lambda_i^{a_i}$ on $E_0$ since $\theta=\sum_{i>0}a_i\alpha_i$. This rotation gives $a=c_r\prod_i\lambda_i^{a_i}$ by Lemma~\ref{lem:single}.

\emph{Transposed types.} Let $p_*$ be the short vertex on the multiple bond of the finite diagram. Choose a lift $\beta_*$ of $p_*$. For a short node $r$ choose the lift $\beta_r$ on the path starting at $\beta_*$ above the path from $p_*$ to $r$. A long node has a unique lift $\beta_r$. Use the Weyl group representatives $n_i=\exp(f_i)\exp(-e_i)\exp(f_i)$ in the fixed group, with $n_u$ their product along any reduced word for $u$. Here $e_i,f_i$ are the sums of the pinned generators over the orbit. Each $n_i$ is the product of the commuting representatives on that orbit.

Choose a Weyl element $u_*$ with $u_*\alpha_{p_*}=\theta$, let $\gamma=u_*\beta_*$ and take $f_\gamma=\op{Ad}(n_{u_*})f_{\beta_*}$. Its $e$ translates have mutually orthogonal roots, since the translates of $\beta_*$ do. Normalize the loop coordinate by
\[ E_0=t\sum_{j=0}^{e-1}\omega^{-j}\varsigma^j f_\gamma . \]
The sum spans the $\omega$-eigenspace of finite weight $-\theta$. Indeed conjugating back by $n_{u_*}$ reduces this assertion to weight $-\alpha_{p_*}$, where preservation of height leaves exactly the $e$ negative simple root spaces above $p_*$. Pairing the sum with the opposite generators with inverse phases gives the negative coroot of $\theta$.

\begin{proposition}\label{lem:support}
In a transposed family let $V$ be a single classical factor at node $r$ in positive width and $k=\operatorname{dist}(p_*,r)$. For the lift $\beta_r$ we have
\[ P_{V,r}(T)=T-(-1)^{k+\nu_r-1},\qquad c_r=(-1)^{o_r(k+\nu_r-1)}. \]
Thus for a common branch $\mathsf a_c$ at each sign, the lift at $c=c_r$ is $\widehat r=\varsigma^j\beta_r$ with $\omega^{-\nu_r j}\mathsf a_c^{\nu_r}=(-1)^{k+\nu_r-1}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:single} it suffices to take width one. Choose the branch $a$ so that $\widehat r=\beta_r$, or equivalently $a^{\nu_r}=A$. We compute the coefficient of the affine divided power on the evaluation submodule of $V$.

To apply Section~\ref{sec:extremal}, take the path $p_*=i_0,i_1,\ldots,i_k=r$ and set
\[ q=s_{i_k}\cdots s_{i_1},\qquad \zeta=q\alpha_{p_*}=\alpha_{p_*}+\sum_{l=1}^k\alpha_{i_l},\qquad u=u_*q^{-1}. \]
For $k=0$ take $q=1$. The vertices after $p_*$ all have the same length, and for $k>0$ the first edge out of $p_*$ has Cartan entry $-1$ in the row of $i_1$. This gives the formula for $\zeta$ by successive reflections. The positive roots sent negative by $q^{-1}$ are the suffix sums $\alpha_{i_l}+\cdots+\alpha_{i_k}$. Each pairs positively with $\zeta$, so its image under $u$ pairs positively with the dominant root $\theta$ and is positive. Hence the lengths add in $uq=u_*$, giving $n_u n_q=n_{u_*}$. Also $s_\zeta$ preserves positivity on every positive root sent negative by $u$, since such a root pairs nonpositively with $\zeta$.

Set $d=\nu_r$. We compute the action of $(\op{Ad}(n_{u_*})f_{p_*})^{(d)}$ on the extremal vector of weight $u\omega_r$. On an extremal vector of nonnegative simple coroot coordinate $m$, $n_i$ acts by maximal lowering and $n_i^{-1}$ by $(-1)^m$ times that lowering, by the rank-one formula. Along a reduced word for $u$, the successive coroot coordinates on either $\omega_r$ or $s_\zeta\omega_r$ are the pairings with the positive coroots sent negative by $u$. These are nonnegative by the preceding paragraph. Thus $n_u$ contributes no sign on either line. Starting at $\omega_r$, the steps of $n_q^{-1}$ have successive coordinates one. At $q^{-1}\omega_r$ the $p_*$-coordinate is $d$, since $\langle\omega_r,\zeta^\vee\rangle=d$. After maximal lowering at $p_*$, the return steps of $n_q$ have coordinates $d-1$. For $k>0$ the first return coordinate changes from $-1$ to $d-1$, and the others from zero to $d-1$ along the equal-length path. Only $n_q^{-1}$ contributes signs, giving $(-1)^k$.

On the cover $q\beta_*$ is the sum along the lifted path by the same reflections. The string lengths on the extremal line are
\[ \langle u\omega_{\beta_r},(\varsigma^j\gamma)^\vee\rangle =\langle\omega_{\beta_r},(\varsigma^j q\beta_*)^\vee\rangle . \]
For short $r$ only the path with $j=0$ contains $\beta_r$. For long $r$ each path contains it once. By orthogonality the operators commute. In the divided power only the first operator occurs if $d=1$, and each occurs once if $d=e$. In the latter case the $e!$ orders cancel the factorial. The product of the phases is then $\omega^{-e(e-1)/2}=(-1)^{e-1}$. Including evaluation at $a$, the affine coefficient is therefore $(-1)^{k+d-1}a^d$. It equals one by Proposition~\ref{prop:middle}, so $A=a^d=(-1)^{k+d-1}$ and $c_r=A^{o_r}$.
\end{proof}

In $A_{2n-1}^{(2)}$ Proposition~\ref{lem:support} gives every node support $+1$. At the branch $\mathsf a_+=1$ the short nodes use alternate lifts along the path. In $D_4^{(3)}$ the short and long nodes have supports $+1$ and $-1$, respectively.

\subsection{Fusion and multiplication}
Choose a common branch $\mathsf a_c$ at each $c=\pm1$ and use the corresponding lifts $\widehat r_p$ of the nodes $r_p$. In untwisted type we have $\mathsf a_c=c$ and $\widehat r_p=r_p$. Define
\[ \mathcal F_c=\mathop{*}_{p:\,c_{r_p}=c}K_{\widehat r_p,s_p},\qquad \mathcal F_{\s}=\bigotimes_{c=\pm1}\operatorname{sh}_c\mathcal F_c . \]
The fusion products are for the ordinary currents of $\mathfrak a$. We omit zero widths and interpret an empty product as the trivial module. Denote the generator of $\mathcal F_{\s}$ by $v_{\s}$.

\begin{theorem}\label{thm:fusion}
There is a unique isomorphism of loop modules $M_{\s}^\vee\simeq\mathcal F_{\s}$ sending $u_{\s}^-$ to $v_{\s}$. Under these isomorphisms the transpose of multiplication is the cyclic map
\begin{equation}\label{eq:cartan}
 \mathcal F_{\s+\bt}\longrightarrow\mathcal F_{\s}\otimes\mathcal F_{\bt},\qquad v_{\s+\bt}\longmapsto v_{\s}\otimes v_{\bt}.
\end{equation}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:single} the individual duals are graded at their supports. Choose rotations $z_p=1+h\zeta_p/\mathsf a_{c_{r_p}}$ with distinct slopes $\zeta_p$ within each group. The rotated points $(\mathsf a_{c_{r_p}}+h\zeta_p)^e$ are pairwise distinct over $\CC((h))$. The cyclic span argument of Section~\ref{sec:fusion} identifies the glued dual with the fiber of the cyclic lattice. The two groups separate by interpolation in $t^e$ over $\CC[[h]]$, since the difference of their points is a unit. Within each group the calculation of Theorem~\ref{th:fusion} gives the ordinary fusion product at the chosen branch. The comparison of duals in Section~\ref{sec:kr-support} matches the generators after normalization. Cyclicity gives uniqueness.

Classical multiplication is equivariant by the derivation rule. Its transpose sends $u_{\s+\bt}^-$ to $u_{\s}^-\otimes u_{\bt}^-$, since $\ell_{\s}\ell_{\bt}=\ell_{\s+\bt}$ and only the two lowest weight spaces can contribute. This determines the map by cyclicity. To compare with the Cartan map obtained by fusion, observe that the relations of $K_{\widehat r,s+t}$ hold on the tensor of the two generators of widths $s,t$ by \cite[(2.10)]{Naoi}. Use the same distinct auxiliary shifts for each position in the three fusion products at a given support. The maps are filtered by total current degree since the classical coproduct is primitive. The associated graded map sends generator to generator, giving \eqref{eq:cartan}.
\end{proof}

All associativity and permutation diagrams commute since the two composites agree on the generator.

\subsection{Defining relations and the rank of multiplication}\label{sec:pres}
We use Naoi's presentation \cite[Theorem~3.3]{Naoi} on the cover at a fixed support $c$. Write $u=t-\mathsf a_c$, $S_i=\{p:\widehat r_p=i,\ c_{r_p}=c\}$ for a vertex $i$ of the cover and $f_{i,j}=f_i\otimes u^j$ for its negative simple currents. We include all such positions, even those of width zero. Each original node determines one point and one lift there, so each nonempty $S_i$ consists of all occurrences of a single original node. Let $\mathfrak n_+,\mathfrak h$ be the positive nilpotent and Cartan subalgebras of $\mathfrak a$. The local generator $v$ is killed by $\mathfrak n_+[u]$ and $\mathfrak h\otimes u\CC[u]$, and has covering weight $\lambda_c=\sum_{p:c_{r_p}=c}s_p\omega_{\widehat r_p}$. The remaining relations are
\begin{equation}\label{eq:naoi}
 R_{i;r,k}v=0\quad\text{if}\quad r+k>\sum_{p\in S_i}\min(r,s_p),\qquad
 R_{i;r,k}=\sum_{j_1+\cdots+j_r=k} f_{i,j_1}\cdots f_{i,j_r},
\end{equation}
where $r>0,\ k\geq0$ and $j_a\geq0$. In particular $f_{i,j}v=0$ for $j\geq |S_i|$. The presentation is invariant under permutations of equal-node positions and independent of the auxiliary distinct shifts.

For the rest of this subsection $V(\lambda)$ denotes the simple module of $\mathfrak a$, and $a_i,k_i,\theta$ refer to the marks, comarks and highest root of its untwisted affine diagram.

\begin{proposition}\label{cor:rank}
Multiplication of the pure components
\[ \mu_{\s}:\bigotimes_p M_{s_p\ee_p}\longrightarrow M_{\s} \]
is an isomorphism if and only if the points $c_{r_p}$ for $s_p>0$ are pairwise distinct. In every width we have
\[ \operatorname{rank}\mu_{\s}\ \geq\ \prod_{c=\pm1}\dim V(\lambda_c), \]
with equality if and only if every position $p$ of positive width satisfies
\[ a_{\widehat r_p}=1\quad\text{or}\quad k_{\widehat r_p}=s_p=1, \]
where the mark and comark are taken on the cover. In particular equality holds whenever the cover has type $A$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:fusion}, the image of the transpose is the cyclic submodule generated by the tensor of the highest vectors in $\bigotimes_p\operatorname{sh}_{c_{r_p}}K_{\widehat r_p,s_p}$.
Distinct points give the whole tensor by interpolation.

\emph{Reduction to evaluation modules.} Project each factor onto its degree-zero quotient $V(s_p\omega_{\widehat r_p})$ at $c_{r_p}$. The loop algebra acts independently at distinct points and diagonally at each common point. The projected image is exactly $\bigotimes_c V(\lambda_c)$, giving the bound. At a repeated point this highest weight summand is proper for two or more nontrivial factors by the Weyl dimension formula. This proves the invertibility criterion.

Equality in the bound holds precisely when each $K_{\widehat r_p,s_p}$ is concentrated in degree zero. Indeed, if a factor has positive degree, some $X\otimes u$ acts nontrivially on its generator, since degree one generates the ideal of positive currents as a Lie algebra. By interpolation choose a loop element with jet $X\otimes u$ at that center and zero jet at the other. On the tensor of generators the nonzero contributions have distinct degrees in the individual factors. Their sum is therefore a nonzero vector in the kernel of the projection.

\emph{The degree-one space.} For the classical types compare \cite[Theorem~2.2 and \S2.5]{CM}. Let $v_\lambda$ be a highest vector of $V(\lambda)$, where $\lambda=s\omega_r$. Set $\mathfrak b_+=\mathfrak h+\mathfrak n_+$ and $E=\mathfrak b_++\sum_i\CC f_i$. We claim that
\[ K_{r,s}[1]\simeq Q:=\frac{\mathfrak a\otimes V(\lambda)}{U(\mathfrak a)(E\otimes v_\lambda)} . \]
The action of $X\otimes u$ on degree zero gives a surjection from $Q$ by \eqref{eq:naoi} and the Poincar\'e--Birkhoff--Witt theorem. Conversely, on $V(\lambda)\oplus Q$ let $X\otimes u$ send $v$ to the class of $X\otimes v$ and kill $Q$. Let the higher modes act by zero. The quotient map is $\mathfrak a$-equivariant, so this defines a current module. The relations of positive total mode in \eqref{eq:naoi} hold because the currents of a fixed simple color commute and every positive mode of that color kills $v_\lambda$. The degree-zero relations hold in $V(\lambda)$. Thus the presentation for one factor gives the inverse on degree one.

To test whether $Q=0$ take coinvariants under the negative nilpotent algebra $\mathfrak n_-$. Each simple summand contributes its highest line. We have
\[ Q/\mathfrak n_-Q\simeq \mathfrak a\Big/\Big(E+\sum_i(\op{ad}f_i)^{\lambda(\alpha_i^\vee)+1}\mathfrak a\Big) . \]
The class of $X\otimes a v_\lambda$, for $a\in U(\mathfrak n_-)$, is represented by $S(a)\cdot X$ under the adjoint action, where $S$ is the antipode. The relations $f_i^{\lambda(\alpha_i^\vee)+1}v_\lambda=0$ generate all relations over $U(\mathfrak n_-)$, giving the indicated images. The inverse sends $X$ to the class of $X\otimes v_\lambda$. Since $E\otimes v_\lambda$ is $\mathfrak b_+$-stable, its $\mathfrak a$-span contributes just the image of $E$ in the coinvariants.

\emph{Root strings.} For a positive root $\beta$, the root string
property shows that the space of weight $-\beta$ survives precisely
when $\beta$ is nonsimple, $\beta-(s+1)\alpha_r$ is not a root
and neither is $\beta-\alpha_j$ for any $j\ne r$.

Such a $\beta$ must have coefficient at least two at $r$. A nonsimple root supported away from $r$ admits a simple subtraction there. If $f_r$ occurs just once in a bracket for a negative root vector $f_\beta$, the Jacobi identity writes the bracket as a sum of iterated adjoints of the other simple generators on $f_r$. The outermost bracket in any nonzero term again gives a simple subtraction away from $r$.

Conversely, suppose $a_r\ge2$. Choose a root of least height with coefficient two at $r$. Such roots exist since a chain of simple additions ending at $\theta$ passes through coefficient two. Minimality excludes any simple subtraction away from $r$. The root therefore survives for $s\ge2$. It also survives for $s=1$ if $\alpha_r$ is long, since a string parallel to a long root off its own line has at most two terms.

It remains to treat $s=1$ with $\alpha_r$ short. Any surviving $\beta$ must be short. Indeed $\beta-\alpha_r$ is a root since no other simple subtraction is possible. If $\beta$ were long, then $\|\beta-\alpha_r\|^2\le\|\beta\|^2$ gives $\langle\beta,\alpha_r^\vee\rangle>0$. This pairing is divisible by the lacing number, hence at least two, so $\beta-2\alpha_r$ would also be a root.

If $a_r=2$, the longest element of the parabolic Weyl group omitting $r$ sends any candidate $\beta$ to a positive root of coefficient two admitting no simple addition away from $r$. Addition at $r$ is impossible by maximality. The image is therefore $\theta$, so $\beta$ is long. In type $G_2$, with the short root first, the only short root with coefficient at least two at the short node is $(2,1)$, and subtracting twice gives $(0,1)$. Thus neither case gives a surviving root.

In the remaining case the system is doubly laced and $a_r=2k_r\ge4$. Choose a root $\beta$ of least height with coefficient three at $r$. Again no subtraction away from $r$ is possible. Every long root has even coefficient at a short node, by integrality of its coroot in the simple coroot basis. Thus $\beta$ is short. Since $\beta\ne\alpha_r$, we have $\langle\beta,\alpha_r^\vee\rangle\le1$, whence $\|\beta-2\alpha_r\|^2\ge3\|\alpha_r\|^2$. This exceeds the squared length of a long root. Hence $\beta$ survives. Since $k_r=a_r\|\alpha_r\|^2/\|\theta\|^2$, these cases give the stated criterion.
\end{proof}

\subsection{Local gradings and the filtration by current degree}\label{sec:global}
Let $T=M_{\s}^{\vee}$. Theorem~\ref{thm:fusion} gives $T$ an
\emph{internal grading} by adding the local degrees in
$t-\mathsf a_c$ on $\mathcal F_+\otimes\mathcal F_-$.
To fuse the whole list, we use the polynomial currents
$\mathfrak c=\bigoplus_{j\ge0}t^j\mathfrak a_j$, fixed by
$\varsigma$ on $\mathfrak a$ together with $t\mapsto\omega^{-1}t$.
The fusion product $V_{\s}$ of \cite[\S1.2]{XM} is the associated
graded of the cyclic tensor of covering modules placed at nonzero
points with distinct $e$-th powers. On $T$ we compare the filtrations
\[ I_dT=\bigoplus_{\ell\le d}T[\ell],\qquad F_dT=U(\mathfrak c)_{\le d}u_{\s}^-,\qquad \deg(t^j X)=j . \]
Use the KR crystals of \cite[\S1]{XM}. Let $B$ be the tensor crystal of the original list and $\widehat B_c$ the tensor crystal of the covering list $(\widehat r_p,s_p)$ at $c$. For either crystal $C$, restrict weights to the Cartan of $\g$ and write
\[ \chi_C(x)=\sum_{b\in C}x^{-D_C(b)}e^{\wt(b)}, \]
where the energy $D_C$ vanishes on the tensor of the finite tops. Thus $-D_C$ is normalized coenergy.

\begin{theorem}\label{thm:global}
For the classical dual we have $F_dT\subseteq I_dT$ for every $d$, and
\[ \op{gr}_F T\simeq V_{\s},\qquad \op{ch}_x\op{gr}_F T=\chi_B(x),\qquad \op{ch}_x\op{gr}_I T=\chi_{\widehat B_+}(x)\chi_{\widehat B_-}(x). \]
The isomorphism is the unique graded current isomorphism preserving the generator.
For $T'=M_{\bt}^{\vee}$ the transpose of multiplication is filtered
for $F$ with $F_d(T\otimes T')=\sum_{i+j\le d}F_iT\otimes F_jT'$.
The induced graded map sends the cyclic generator to the tensor of the two generators.

In untwisted type $F=I$ if and only if there is at most one support point.
In the four transposed families $F=I$ if and only if all widths vanish
or just one position has positive width, at node $1$ in
$A_{2n-1}^{(2)}$ or the spin node $n$ in $D_{n+1}^{(2)}$
in the numbering of $C_n$ and $B_n$, respectively.
\end{theorem}

\begin{proof}
At $t=\mathsf a_c$, the function $t^e-c$ is a local coordinate and
$t^j$ is a unit. Thus currents $t^j p(t^e)X$, with
$X\in\mathfrak a_j$ and $0\le j<e$, realize arbitrary jets by
interpolation. Hence $T$ is cyclic for $\mathfrak c$. Expanding
$t^j$ in powers of $t-\mathsf a_c$ gives $F_dT\subseteq I_dT$.

By Theorem~\ref{thm:fusion}, the positive-width factors at each
support $c$ contribute an ordinary fusion product on the cover,
translated to $\mathsf a_c$. Distinct groups have distinct values
of $\mathsf a_c^e$. Thus \cite[Proposition~9.2]{XM} gives the
graded isomorphism $\op{gr}_F T\simeq V_{\s}$ preserving the
cyclic generator. For the empty list both modules are trivial.

The character identities follow from \cite[Theorem~A]{XM} for the original diagram and for the untwisted cover at each point. The coproduct of a current of degree $j$ has terms of bidegrees $(j,0)$ and $(0,j)$. Since the maps in \eqref{eq:cartan} send generator to generator, they respect the stated filtrations. Their values on the generators determine the induced graded maps.

\emph{Equality of the filtrations.} In degree zero we have
\[ F_0T=V_{\g}(\lambda_{\s}),\qquad I_0T=V_{\mathfrak a}(\lambda_+)\otimes V_{\mathfrak a}(\lambda_-), \]
where the subscripts specify the finite Lie algebra. If both groups
are nonempty, $F_0T$ lies in the proper diagonal $\mathfrak a$-summand
of highest weight $\lambda_++\lambda_-$. Indeed, for each positive
coroot the Weyl dimension formula gives the comparison $1+x+y\le(1+x)(1+y)$, where $x,y$ are the pairings with $\lambda_\pm$
divided by the pairing with the half-sum of positive roots.
The inequality is strict for the highest coroot. In untwisted type
a single translation preserves the degree filtration.

Suppose $e>1$ and there is one nonempty group. If the restriction of a fundamental module $V_{\mathfrak a}(\omega_i)$ at any occurring vertex is reducible, then $F_0T\ne I_0T$. Indeed a second $\g$-highest vector remains nonzero after Cartan multiplication by the highest vector of the complementary weight. This multiplication has no zero divisors, as is seen by realizing the Cartan algebra in the coordinate ring of the simply connected group by matrix coefficients on highest lines.

For $A_{2n-1}$ restricted to $C_n$, symplectic contraction and
duality give reducibility of the interior exterior powers.
For $D_{n+1}$ restricted to $B_n$, the nonspin exterior powers
split because the vector representation acquires a trivial line.
For $E_6$ and triality of $D_4$, the Weyl dimension formula gives
the dimensions of each fundamental module and its highest summand
on restriction, one pair per orbit.
\[ E_6:\ (27,26),\ (78,52),\ (351,273),\ (2925,1274),\qquad D_4:\ (8,7),\ (28,14). \]
Only the indicated end node of $C_n$ and the spin node of $B_n$ remain. In either case all factors have the same lift $i$, and $K_{i,s}$ is concentrated in degree zero by the proof of Proposition~\ref{cor:rank}. The restriction of $V_{\mathfrak a}(s\omega_i)$ is irreducible. In type $A$ this is the symmetric power of the vector representation or its dual, and in type $D$ it follows from the Weyl dimension formula. Indeed the dimensions for either half-spin weight multiplied by $s$ and for its restriction agree by the identity
\[ \prod_{1\le i<j\le n+1}\left(1+\frac{s}{2n+2-i-j}\right)=\prod_{1\le i\le j\le n}\left(1+\frac{s}{2n+1-i-j}\right). \]
Hence a single such factor gives equality.

Finally suppose there are at least two factors at this lift, with total width $S$ and finite highest weight $\lambda=\lambda_{\s}$. The degree-one part of the covering fusion contains the simple module of highest weight $S\omega_i-\alpha_i$ on the cover. Indeed the first current $f_i\otimes y$ on the tensor generator at distinct auxiliary points gives a nonconstant linear combination of the individual lowerings, independent of the constant lowering. Its graded class is highest by the current commutators. On restriction this module contains a summand of highest weight $\lambda-\beta$ for the long root
\[ \beta=2\epsilon_1\quad(C_n),\qquad \beta=\epsilon_{n-1}+\epsilon_n\quad(B_n) \]
in orthonormal coordinates. To see this, write $S\omega_i-\alpha_i=(S-2)\omega_i+\omega_j$, where $j$ is the neighbor of the covering end node. In type $A$ the second exterior power or its dual contains a symplectic invariant. In type $D$ the $(n-1)$-st exterior power contains the $(n-2)$-nd exterior power of the fixed vector representation. Cartan multiplication by the top of weight $(S-2)\omega_i$ gives the claimed summand in both cases.

Commuting constant currents past the single degree-one current shows that the image of $F_1T$ in $I_1T/I_0T$ is the image of the $\g$-map
\[ \mathfrak a_1\otimes V_{\g}(\lambda)\longrightarrow I_1T/I_0T,\qquad X\otimes v\longmapsto (tX)v\bmod I_0T. \]
Any highest weight in this tensor differs from $\lambda$ by a weight of $\mathfrak a_1$. Indeed a highest vector has nonzero projection onto the highest line of the second factor. Otherwise choose a maximal second weight occurring in it. After a simple raise, projection to that weight plus the simple root in the second factor kills the contribution from the first factor. Hence all simple raises on the second factor kill that component, a contradiction. The module $\mathfrak a_1$, the primitive second exterior power in type $C_n$ or the vector representation in type $B_n$, has no long-root weights. Thus $F_1T\ne I_1T$.
\end{proof}

\begin{corollary}\label{cor:strict}
Let $L$ be the left Hopf dual of $Q_{\s,\A}\otimes_\A\OO$ for the coproduct~\eqref{eq:cop}. Choose the functional supported on the lowest weight line and normalized to reduce to $u_{\s}^-$. Let $G_dL$ be the $\OO$-span of words on this functional in the finite Chevalley generators, the torus elements and at most $d$ copies of $E_0$. Then $G_dL$ is saturated in $L$ for every $d$. Reduction at $w=1$ followed by pullback by $\iota$ identifies $G$ with $F$ and commutes with passage to the associated graded.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:module} the generic fiber is the reversed tensor of the Hopf duals of the individual KR modules. Each dual is simple and has the KR character at the opposite node. Indeed dualizing the finite character applies opposition, which extends to the affine diagram fixing zero in untwisted type and is the identity on the finite diagram in these twisted types. Lemma~\ref{prop:character} therefore identifies the dual as a KR module up to rotation. The tensor is simple and hence cyclic. By \cite[Theorem~C]{XM} the rank of $G_dL$ equals the dimension of $V_{\s}$ through degree $d$. Neither opposition nor permutation changes these dimensions.

In the classical fiber the image of $G_dL$ is $F_dT$. Indeed after opposition the specialized finite generators and $E_0$ generate $\mathfrak c$, with loop degree equal to the number of occurrences of $E_0$. This follows from the affine triangular decomposition, since every root of positive loop degree is positive and opposition preserves degree. By Theorem~\ref{thm:global} this image has dimension equal to the rank of $G_dL$. Since $G_dL$ is free over the discrete valuation ring $\OO$, the surjection $G_dL/(w-1)G_dL\to F_dT$ is an isomorphism. Equivalently $G_dL\cap(w-1)L=(w-1)G_dL$, which proves saturation. Reducing the successive quotients now gives the assertion.
\end{proof}

\subsection{The exchange denominator at a cut}\label{sec:cut-det}

Cut the list into a nonempty prefix $L$ and suffix $R$, with classical components $V,W$, respectively. To compute $D_\mu^{\rm cl}$ we must track the covering vertices under rotation. A rotation fixing both support points can still permute these vertices.

Omit positions of width zero. Write $J_c$ for the sublist of $J$ at $c$, with the covering vertices determined by $\mathsf a_c$. For any list $H$ of covering vertices and widths, let $\mathcal F(H)$ be its ordinary fusion product at zero and $\chi_H(x)$ its coenergy character restricted to the invariant Cartan. For the empty list these are the trivial module and the character $1$.

For $\eta^{2e}=1$ and $c=\pm1$, set $c'=\eta^ec$ and choose
$j$ modulo $e$ by $\eta^{-1}\mathsf a_{c'}=\omega^j\mathsf a_c$.
Let $L_{\eta,c}$ be the list obtained by applying $\varsigma^{-j}$
to every vertex of $L_{c'}$.
Write $\sqcup$ for concatenation and set
\[ P(x)=\prod_{c=\pm1}\chi_{R_c}(x)\chi_{L_c}(x),\qquad P_\eta(x)=\prod_{c=\pm1}\chi_{R_c\sqcup L_{\eta,c}}(x). \]

\begin{theorem}\label{thm:cut-det}
In every finite weight $\mu$ the classical denominator is
\[ D_\mu^{\rm cl}(Z)=\prod_{\eta^{2e}=1}(1-Z/\eta)^{m_{\eta,\mu}},\qquad m_{\eta,\mu}=[e^\mu]\bigl(P_\eta'(1)-P'(1)\bigr). \]
The quotient $(P(x)-P_\eta(x))/(1-x)$ is a polynomial whose coefficients are characters of finite-dimensional $\g$-modules.

For each sign $c$, take the Smith exponents in Lemma~\ref{lem:rees}
for $\mathcal F(R_c),\mathcal F(L_{\eta,c})$ at shifts $0,\mathsf a_c$.
For every decomposition $\mu=\mu_++\mu_-$, form all pairwise sums
of exponents in weight $\mu_+$ for $c=1$ and in weight $\mu_-$
for $c=-1$. Their multiset union gives the Smith exponents of
classical marked multiplication at $Z=\eta$ in weight $\mu$,
including zeros.
\end{theorem}

\begin{proof}
By Proposition~\ref{lem:tropical-iteration} both sublists have simple connected tensor crystals. Identify the duals as in Section~\ref{sec:kr-support}. By Theorem~\ref{thm:fusion} the support of $W^\dagger$ consists of the signs with $R_c\ne\varnothing$, and likewise for $V^\dagger$ and $L$. Away from $Z^{2e}=1$ the rotated supports are disjoint, so interpolation gives the whole tensor.

Complete at $Z=\eta$ using $Z=\eta/(1+h)$. In $W^\dagger\otimes V^\dagger(Z^{-1})$ the right branch $\mathsf a_c$ is fixed. On the left group from $c'$, in its coordinate $y=t-\mathsf a_{c'}$, a loop $X(t)$ acts by
\[ X\bigl(\eta^{-1}(1+h)(\mathsf a_{c'}+y)\bigr)=\varsigma^j X\bigl(\mathsf a_c+h \mathsf a_c+(1+h)(\mathsf a_c/\mathsf a_{c'})y\bigr). \]
Pullback by $\varsigma^j$ sends the highest weight at a covering node $i$ to that at $\varsigma^{-j}i$. Multiplying internal degree $\ell$ by $((1+h)\mathsf a_c/\mathsf a_{c'})^{-\ell}$ removes the dilation and fixes the generator. This leaves the shifts $0,h \mathsf a_c$.

Replacing $\mathsf a_c$ by $\omega^{m_c}\mathsf a_c$ at each sign
changes the lift at $c$ by $\varsigma^{m_c}$ (Section~\ref{sec:kr-support}).
The new exponent $j'=j+m_{c'}-m_c$ satisfies
$\varsigma^{-j'}\varsigma^{m_{c'}}=\varsigma^{m_c}\varsigma^{-j}$.
Thus both lists at $c$ undergo the same diagram automorphism,
which fixes the restricted weights. Rescaling the local coordinate
by a unit preserves both filtrations. Hence the Smith exponents
are independent of the branches.

Interpolation in $t^e$ separates the two signs over $\CC[[h]]$,
since their support points remain distinct modulo $h$.
At each sign the jet calculation in Theorem~\ref{th:fusion}
identifies the local inclusion with that of Lemma~\ref{lem:rees}.
Tensoring the two Smith bases adds their exponents and their weights.

For each sign we fuse the two groups at $0,\mathsf a_c$,
omitting empty groups. We apply \cite[Proposition~9.2]{XM} to
the ordinary currents of the cover, so the shift zero is allowed.
This gives the fusion product of $R_c\sqcup L_{\eta,c}$,
even if a node occurs in both groups. Its character is
$\chi_{R_c\sqcup L_{\eta,c}}(x)$ by \cite[Theorem~A]{XM}.

Let $F^\eta,I^\eta$ be the tensor product filtrations over the two
signs induced by the current and internal filtrations in
Lemma~\ref{lem:rees}, respectively. Both are stable under the
diagonal action of $\g$. Their graded characters are
$P_\eta$ and $P$, since $\varsigma$ fixes the restricted weights.
Write $\mathcal G^\eta_{d,\ell}$ for the quotient in
\eqref{eq:relative} for these filtrations, taken over all weights.
It vanishes for $d<\ell$ because $F_d^\eta\subseteq I_d^\eta$.
Filtering $I_m^\eta/F_m^\eta$ first by $F^\eta$ and then by
$I^\eta$ gives the successive quotients $\mathcal G^\eta_{d,\ell}$
with $\ell\le m<d$. Summing the characters gives
\[
 \begin{aligned}
 \frac{P(x)-P_\eta(x)}{1-x}
 &=\sum_{m\ge0}x^m\ch_{\g}(I_m^\eta/F_m^\eta)\\
 &=\sum_{d>\ell}(x^\ell+\cdots+x^{d-1})\ch_{\g}\mathcal G^\eta_{d,\ell}.
 \end{aligned}
\]
At $x=1$ the left side is $P_\eta'(1)-P'(1)$.
On the right each weight basis vector contributes its Smith exponent
$d-\ell$ by Lemma~\ref{lem:rees}. Thus the coefficient of
$e^\mu$ is the order of vanishing in weight $\mu$.
The normalization $D_\mu^{\rm cl}(0)=1$ fixes the constant.
\end{proof}

In particular $\sum_{\eta^{2e}=1}m_{\eta,\mu}=S_\mu$.
In untwisted type, if the cut separates the two signs, then $P_1=P$
and $P_{-1}=\chi_B$. All zeros lie at $-1$. An affine change of
variable takes the two distinct shifts to the original support points
and preserves both filtrations, so \eqref{eq:relative} for
Theorem~\ref{thm:global} gives the exponents there.

\begin{example}[Triality]
Take two factors of width one at the short node of $D_4^{(3)}$
and choose $\mathsf a_+=1$. Both have support $+1$, so a collision
requires $Z^3=1$. At $Z=\omega^k$ the left lift changes from
the outer vertex $i$ of $D_4$ to $\varsigma^k i$.
Both factors are eight-dimensional evaluation modules by
Proposition~\ref{cor:rank}, so their Smith exponents are the fusion degrees.

At shifts $0,1$ the constants act diagonally and every positive
mode $X\otimes y^j$ acts as $1\otimes X$. Commuting constants
past the linear currents gives $F_{d+1}=F_d+(1\otimes\mathfrak{so}_8)F_d$.
If $F_{d+1}=F_d$, then $F_d$ is stable under both copies of
$\mathfrak{so}_8$ and hence is the whole tensor product.

For equal lifts, triality lets us take both factors to be the vector
module $U$. Then $F_0$ consists of the traceless symmetric tensors.
Contraction vanishes on $(1\otimes\mathfrak{so}_8)F_0$ since the product
of a symmetric and a skew-symmetric matrix has trace zero.
Thus $F_1/F_0\simeq\bigwedge^2 U$ is the adjoint module, and the
trivial line occurs in degree two. For different lifts the highest
summand has dimension $56$ by the Weyl dimension formula.
By Schur's lemma the eight-dimensional quotient has no invariants.
Since eight is the least dimension of a nontrivial simple module,
the quotient is simple and occurs in degree one.

\begin{samepage}
Let $\chi_7,\chi_{14}$ be the simple $G_2$-characters of dimensions
$7,14$. Each eight-dimensional module restricts to $1+\chi_7$.
The triality eigenspaces of $\mathfrak{so}_8$ have characters
$\chi_{14},\chi_7,\chi_7$. Since the internal grading is concentrated
in degree zero, a summand of fusion degree $d>0$ contributes its
character times $1+\cdots+x^{d-1}$ to the quotient. Thus
\[
 \frac{P(x)-P_\eta(x)}{1-x}=
 \begin{cases}
  \chi_{14}+2\chi_7+1+x,&\eta=1,\\
  \chi_7+1,&\eta=\omega,\omega^2,\\
  0,&\eta^3=-1.
 \end{cases}
\]
Taking dimensions at $x=1$ gives orders $30,8,8$ at the three cube roots of unity. Hence
\[ \prod_\mu D_\mu^{\rm cl}(Z)=(1-Z)^{30}(1+Z+Z^2)^8. \]
\end{samepage}
\end{example}

\subsection{Exact seeds in type \texorpdfstring{$A_{2n}^{(2)}$}{A2n(2)}}\label{sec:even}

The pinned involution of $\mathfrak{sl}_{2n+1}$ has fixed algebra of type $B_n$, with $B_1=A_1$. Use the fixed-point numbering throughout the construction. The symmetrizers in order $0,\ldots,n$ are $(4,2,\ldots,2,1)$, and the finite part of $\alpha_0$ is $-2\epsilon_1$. In orthonormal coordinates write $\eta_r=\epsilon_1+\cdots+\epsilon_r$, so $\eta_r=\omega_r$ for $r<n$ and $\eta_n=2\omega_n$.

\begin{theorem}\label{thm:even}
For every $1\le r\le n$ there is a seed of full row rank with exact self-pairs of type $A_{2n}^{(2)}$, a reddening sequence and width-$s$ crystal $B^{r,s}$ for every $s\ge0$. The frozen widths are $(2,\ldots,2,1)$. At $r=n$ the seed has $n^2$ mutable vertices.

For lists of these seeds Theorems~\ref{main:quantum} and~\ref{thm:module} hold with unit top weights $\eta_r$ and $\widehat q_r=v^2$. With $E_0=tE_{2n+1,1}$ in matrix units, every positive width has support $t^2=1$. At $t=1$ the lift is $r$ for odd $r$ and $2n+1-r$ for even $r$. With these lifts Theorem~\ref{thm:fusion} holds.
\end{theorem}

Suppose $n\ge2$. In the parent $C_n^{(1)}$ crystal, one new step of color $i$ consists of $m_i$ parent steps, where $m_i=2$ for $i<n$ and $m_n=1$. For $r<n$ the parent has self-pairs. At $r=n$ the partner permutation exchanges $0,n$, whose scales differ. Gluing two copies of the parent makes the partner permutation trivial. We return to a single width by the following consequence of fusion.

\begin{lemma}\label{lem:transfer}
For any list satisfying Theorem~\ref{thm:fusion}, let $p,q$ be distinct positions in $S_i$ of Section~\ref{sec:pres}. For $s_p>s_q$ the natural quotient
$\mathcal F_{\s-\ee_p+\ee_q}\to\mathcal F_{\s}$
induces the injection $M_{\s}\to M_{\s-\ee_p+\ee_q}$ given by multiplication by $\ell_q/\ell_p$. This ratio is also $h_q^+/h_p^+$ up to a nonzero scalar.

In a chart containing both pure tops $h_p^+,h_q^+$, every other variable has equal widths at $p,q$. The same holds for the two pure lowest variables.
\end{lemma}
\begin{proof}
Passing to $\s'$ weakly increases each sum of minima in \eqref{eq:naoi},
so there is a surjection $\pi:\mathcal F_{\s'}\to\mathcal F_{\s}$
preserving the generator \cite[Remark~3.4(a)]{Naoi}.
Identify $\mathcal F_{\ee_p}$ and $\mathcal F_{\ee_q}$ by their generators.
The map $\mathcal F_{\s+\ee_q}\to\mathcal F_{\ee_q}\otimes\mathcal F_{\s}$
in \eqref{eq:cartan} agrees on the generator, hence everywhere, with
the map through $\mathcal F_{\ee_p}\otimes\mathcal F_{\s'}$
followed by $1\otimes\pi$. Thus corresponding unit-width functionals
$H_p,H_q$ satisfy $H_q z=H_p\pi^*z$ for $z\in M_{\s}$.
The two lowest variables correspond by normalization, and the tops
span corresponding extremal lines.

In a chart containing the pair $H_p,H_q$, let $z$ be a third variable of width $\s$. If $s_p>s_q$, $zH_q/H_p$ belongs to $M$. After mutation at $H_p$ this fraction is a monomial divided by the nonunit exchange binomial at $H_p$, contradicting Laurentness. Here we use mutability and the nonvanishing of exchange rows from Lemma~\ref{lem:common} and its proof. Interchanging $p,q$ proves equality.
\end{proof}

\subsection{The spin seed}\label{sec:spin}
We apply Lemma~\ref{lem:transfer} to two copies of the evaluation seed at $n$ in type $C_n^{(1)}$, $n\ge2$. We seek a chart in which their pure tops have identical exchange rows, including the frozen columns.

\emph{The word chart.}
For this seed $X$ take the chart $t$ of the word
$(n,\ldots,1)(n,\ldots,2)\cdots(n)$
for the Lagrangian Grassmannian \cite[Proposition~9.5]{Theta}. Write $b_c$ for the terminal occurrence of $c>0$ and $b_0$ for the framing variable, the top. The partner permutation is $\sigma(i)=n-i$. The symmetrizers are two at $b_0$ and the letters $n$, and one elsewhere. Every variable in $t$ has width one. Indeed the extremal minors in the fundamental exterior powers on the big cell reduce, on expansion along the identity part of the Lagrangian graph, to minors of its symmetric matrix. Each nonconstant minor is a Pl\"ucker coordinate divided by the top coordinate, so its minimal homogeneous lift has degree one.

Index the occurrence of $c$ in $(n,\ldots,p)$ by $(n-p,n-c)$. The mutable positions are the pairs $(i,j)$ with $0\le j<i<n$ and the $b_c$ for $c>0$ lie on the diagonal. Write $u\to v$ for $b_{uv}>0$. Consecutive occurrences in \cite[(1.3)]{KR} give arrows increasing $i$ by one. Interlacing adjacent letters give arrows increasing $j$ by one or decreasing both indices by one. Omit edges between frozen vertices. The magnitude at $u$ on each edge $uv$ is $d_u/\gcd(d_u,d_v)$. The $b_0$-entry in a mutable row is minus the sum of the other entries by homogeneity. It is $-1$ at $a=(n-1,0)$ and zero elsewhere. Write $b=(1,0)$, allowing $a=b$ if $n=2$. Thus $b_0,b_n$ are sources with $N_n=X_a,\ N_0=X_b$, where $X_u$ denotes the variable at $u$.

Write $\op{co}_t(P)$ for the codegree of a cluster monomial $P$ in the chart $t$ (Section~\ref{sec:spectral}). A bar denotes restriction to mutable coordinates. The boundary identities in any chart are
\[
 B_{b_i,\mathrm{mut}}=-\bar g_t(M_i),\qquad
 B_{b_{\sigma(i)},\mathrm{mut}}=\overline{\op{co}}_t(N_i),\qquad
 \op{co}_t(M_i)+g_t(N_i)=e_{b_i}+e_{b_{\sigma(i)}}.
\]
They follow by transport from adapted charts \cite[\S\S1--2]{CT}. In particular $\bar g_t(M_0)=-e_a$ and $\bar g_t(M_n)=-e_b$.

\emph{The full gluing.}
A \emph{normalized Donaldson--Thomas successor} $t^+$ is obtained by reddening and relabeling so that the terminal principal coefficient matrix is $-I$. The mutable matrix and symmetrizers are unchanged, and
\begin{equation}\label{eq:spin-dt}
 \overline{\op{co}}_{t^+}(P)=-\bar g_t(P)
\end{equation}
for each cluster monomial $P$. Such a monomial belongs to a chart if its mutable degree or codegree there is nonnegative, by the chamber criterion applied to the pattern or its opposite \cite[\S2, before Lemma~2.4]{CT}.

Let $\mathcal G$ be the full gluing of two copies of $X$. In the paired chart $p=(t,t^+)$, write $L,R$ for the two sets of old mutable vertices and $\mathsf{s}_i,\mathsf{f}_i$ for the joining and surviving frozen vertices. Set $x=\mathsf{s}_0,\ y=\mathsf{s}_n$, and let $S$ be the mutable set with $x$ removed. We use the same letters for vertices and their chart variables.

By \cite[Lemma~2.4]{CT} the mutable matrix in $p$ is the sum of two copies of the matrix in $t$, identifying the boundary vertices after completing their rows by
$K_{ij}=-g_t(M_i)_{b_j}-c_{ji}/2$ for $i\ne j$.
Regularity makes the frozen entries of $g_t(M_i)$ nonnegative. For nonadjacent $i,j$ both $K_{ij},K_{ji}$ are nonpositive, hence zero by skew-symmetrizability. Also $g_t(M_i)_{b_i}=0$ by tropical mutation from a sink using $B_{b_i,\mathrm{mut}}=-\bar g_t(M_i)$. All variables of $t$ and all $M_i$ have width one. Since the columns of the parent Cartan matrix sum to zero, each completed row sums to zero. The mutable sums in the rows of $b_0,b_1,\ldots,b_{n-1}$ are $1,-1,0,\ldots,0$ by the triangle above. Successively along the path this gives
\[ 2K_{01}=-2,\qquad 2K_{i,i+1}=1\quad(1\le i<n). \]

Temporarily freeze $x$ and take a normalized successor on $S$, obtaining a chart $q$. This is possible since $\mathcal G$ admits reddening and reddening passes to principal submatrices \cite[\S2 and Theorem~6.2]{CT}. On $S$ the matrix in both $p,q$ is the square $0\le i,j<n$, with $L$ below the diagonal, $R$ its transpose and $\mathsf{s}_c=(n-c,n-c)$ for $c>0$. The arrows are the horizontal, vertical and northwest arrows of the word chart, now including the diagonal edges between consecutive joining vertices. Denote the two copies of $a,b$ by $La,Lb$ and $Ra,Rb$, respectively.

\begin{lemma}\label{lem:spin-rows}
In $q$ the variables at $x,y$ are the pure tops. Their exchange rows coincide on all columns, and their columns coincide. The frozen rows at the two ends are
\[ B_{\mathsf f_0,\mathrm{mut}}=e_x+e_y-e_{Lb},\qquad B_{\mathsf f_n,\mathrm{mut}}=e_{Ra}-2e_{\mathsf s_1}. \]
\end{lemma}
\begin{proof}
In $p$ the shear gives $h_L^+=x$ and $g_p(h_R^+)=e_{\mathsf f_0}-e_y$. By Lemma~\ref{lem:common} the two tops belong to a common cluster. Clusters containing $x$ are connected by mutations away from $x$ \cite[Theorem~6.2]{CL}. Thus $h_R^+$ belongs to the pattern with $x$ frozen, and \eqref{eq:spin-dt} gives $\op{co}_q(h_R^+)|_S=e_y$. The chamber criterion makes $h_R^+$ a monomial in $q$. It is the variable at $y$ since, in a chart containing both tops, its orders at $x$ and the original frozen vertices are zero.

By Lemma~\ref{lem:transfer} the difference of the width gradings in $q$ is $e_x-e_y$. It annihilates the mutable exchange rows, so the two columns agree there. Every surviving frozen variable has widths $(1,1)$, and so does its sink monomial since raising preserves both widths. Hence its $g$-vector has equal $x,y$ entries. The frozen row identity gives equality of the columns on frozen rows as well. Since $d_x=d_y=2$, skew-symmetrizability gives equality of the entire rows.

Use a superscript $\mathcal G$ for the glued boundary monomials. In $p$ we have
\[ \bar g_p(N_0^{\mathcal G})=e_{Lb}-e_y,\qquad \bar g_p(M_n^{\mathcal G})=e_{Rb}-e_y. \]
Indeed the tensor rule gives $(N_0,b_0)$ and $(b_0,M_n)$, respectively. In the first pair the right lower lengths are $\delta_{jn}$. In the second, $M_n$ is the variable at $b$ in $t^+$ by \eqref{eq:spin-dt} and its zero frozen orders. Its lower lengths are $\delta_{j0}+\delta_{jn}$ by \cite[(2.3)]{CT}. Subtracting these lengths from the left frozen coordinates gives $-e_y$ in either case.

Maximal lowering at zero and maximal raising at $n$ both fix $x$. They send $\mathsf f_0$ to $N_0^{\mathcal G}$ and $\mathsf f_n$ to $M_n^{\mathcal G}$, respectively. By \cite[Theorem~11.3]{Theta} each of these monomials separately lies in a cluster with $x$. As above, we may therefore use \eqref{eq:spin-dt} with $x$ frozen and obtain
\[ \op{co}_q(N_0^{\mathcal G})|_S=e_y-e_{Lb},\qquad \op{co}_q(M_n^{\mathcal G})|_S=e_y-e_{Rb}. \]
The first identity gives the row of $\mathsf f_0$, since the glued pairs are self-pairs and the $x,y$ columns coincide.

For $\mathsf f_n$ we need the ordinary degree. We compare only mutable projections, since frozen entries may differ. In the single factor
\[ \op{co}_t(M_0)=e_{b_0}+e_{b_n}-e_b,\qquad g_t(M_0)=2e_{b_1}-e_a \]
by exactness and $K_{01}=-1$. Omitting $b_0$, the first vector agrees with the codegree of $M_n^{\mathcal G}$ on $R,\mathsf s_1,\ldots,\mathsf s_n$. The $x,y$ entries of $\op{co}_q(M_n^{\mathcal G})$ are equal by the width grading. Mutate $R$ along a path taking $t$ to a $0$-sink. The rows used in the two calculations agree on the indicated columns throughout, by matrix mutation. No edge joins $R$ to $L$, and the $x$-coordinate continues to copy $y$. Thus opposite tropical mutation transports these restrictions in parallel, with the $L$-coordinates zero.

At the end $M_0$ is a mutable monomial, so the mutable codegree of $M_n^{\mathcal G}$ is nonnegative and supported on $R$. Thus $M_n^{\mathcal G}$ belongs to this chart and its degree equals its codegree. Reversing the path by ordinary tropical mutation gives $\bar g_q(M_n^{\mathcal G})=2e_{\mathsf s_1}-e_{Ra}$, as required.
\end{proof}

\emph{Merging the two tops.}
In $q$ identify $x,y$ with $o=(0,0)$. Form $\widetilde B$ by keeping one of their identical columns and adding their rows. Set $\widetilde d_o=4$ and leave the other symmetrizers unchanged. Let $J$ be the lattice map repeating the coordinate at $o$ at both $x,y$.

Let $P$ be diagonal with entry one along the top edge $i=0$ of the square and at $\mathsf f_n$, and two elsewhere. Write $P_u=P_{uu}$ and set
\[ B'=P\widetilde B P^{-1},\qquad d'_u=\widetilde d_u P_u^2/2,\qquad T=JP . \]

\begin{lemma}\label{lem:spin-merge}
The matrix $B'$ is integral and has full row rank. Every mutation path from $B'$ lifts to a path from $q$, with mutation at $o$ lifting to the two commuting mutations at $x,y$. The map $T$ intertwines both tropical rules along these paths.
\end{lemma}
\begin{proof}
One additional column gives full row rank by Lemma~\ref{lem:row}. The equality of the two rows therefore accounts for the only relation. Adding them and deleting the repeated column gives full row rank.

We have $b_{xy}=0$. In a mutation at $k\ne x,y$, the entries $b_{xk},b_{ky}$ have opposite signs or both vanish. Thus $b_{xy}$ stays zero, and the symmetry interchanging $x,y$ preserves the equality of the two rows and columns. Doubling the common row commutes with that mutation by positive homogeneity. At $o$ the two identical corrections to entries away from $x,y$ add, as do the corrections to tropical coordinates, and both copies of the repeated coordinate change sign. This proves the assertion for $J$, also with all arrows reversed. Positive diagonal conjugation commutes with mutation and gives the assertion for $T$.

Only an entry from scale one to scale two can have a denominator. The row of $o$ has been doubled. Every other vertex of scale one had symmetrizer two, so its entries to vertices of symmetrizer one are even. There are no edges between a vertex $(0,j)$, $j>0$, and a vertex $(i,0)$, $i>0$. For the remaining entries involving $\mathsf f_0,\mathsf f_n$, the required divisibilities follow from Lemma~\ref{lem:spin-rows}. We set frozen-to-frozen entries to zero.
\end{proof}

\begin{lemma}\label{lem:spin-red}
The square with exchange matrix $B'$ admits a reddening sequence of length $(4n^3-n)/3$.
\end{lemma}
\begin{proof}
For the mutable matrix the right symmetrizer at $(i,j)$ is $2\cdot2^{[j=0]-[i=0]}$, where brackets denote indicators. Set $H=\op{diag}(d'_u)$ on mutable indices. In the skew-symmetric matrix $H^{-1/2}B'_{\rm mut}H^{1/2}$ the arrows increase $i$ or $j$ by one or decrease both by one. By the word rows and the formula for $2K$, the vertical and horizontal sides of the square with northwest corner $(i,j)$ have weights $v_i=2^{[i=0]/2}$ and $h_j=2^{[j=0]/2}$. Its northwest diagonal has weight $v_i h_j$, including weight two at the corner $o$. Hence either path along two sides contributes exactly the weight of the diagonal.

Write $N=n-1$. For $t=1,\ldots,N$ take the level function $l=j-i$ for odd $t$ and $l=i-j$ for even $t$. In decreasing order $N,N-1,\ldots,t$, mutate all vertices of each level.

To verify one such sweep, transpose the picture for even $t$, so that $l=j-i$. When level $l$ is reached, its sides toward $l+1$ have reversed and those toward $l-1$ still have their original orientations. The diagonals within level $l$ have disappeared. Thus its vertices commute, with horizontal arrows entering and vertical arrows leaving. For the descending induction, consider a square whose northwest and southeast corners have level $k$. The northeast corner at level $k+1$ cancels the northwest diagonal. When reached, the two corners at level $k$ create opposite contributions across the other diagonal, which cancel. The southwest corner at level $k-1$ restores the northwest diagonal. Each operation occurs only if the sweep reaches its level. These are all the two-step paths through active vertices. At the outermost level there is no diagonal to remove before mutation.

Stopping at level $t$ therefore erases the diagonals at levels $t-1,t$ and reverses only the sides between these levels. Earlier sweeps have affected no side incident to an active vertex and no diagonal needed in this calculation. After all sweeps only the sides remain. Vertices with $i+j$ even emit vertical arrows and receive horizontal arrows.

Return to the integral matrix and start with principal coefficients at this chart. Mutate alternating parity classes, even first, for $2n$ rounds. Each round reverses all arrows, since the two paths across every square cancel. In the mutable rows the principal columns start at $-I$ by our sign convention. Denote the negative of their row at $u$ by $c_u$. A green mutation at $k$ negates $c_k$ and sends $c_u$ to $c_u+[-b_{uk}]_+c_k$ for $u\ne k$, using the current matrix. In each round the active vertices emit vertical arrows, so the recurrence separates along the vertical paths. It acts on each moving simple-root basis by reflections with off-diagonal Cartan entries $a_{ku}=-|b_{uk}|$ along that path.

Each path has type $B_n$, with the short root first. Two rounds give a bipartite Coxeter word. Its $n$-th power acts by $-I$, since a Coxeter element is a signed $n$-cycle with one sign change. The word has $n^2$ letters, the number of positive roots, so it is reduced for the longest element. Its successive roots are positive. This proves greenness by induction. The final vectors are $c_u=-e_u$, so the principal columns in our row convention form $+I$.

Let $W$ be the sequence of sweeps and $G$ the $2n$ parity rounds. For the original square a reddening sequence consists of $W$, then $G$, then $W$ in reverse order. Indeed $G$ gives a normalized successor at the chart reached by $W$. Mutating a chart and its normalized successor in parallel preserves that relation \cite[\S2, proof of the degree--codegree identity before Lemma~2.4]{CT}. Apply this to the reverse of $W$. For each $d>0$, the sweeps with $t\le d$ each visit one of the levels $j-i=\pm d$, with $n-d$ vertices. The length is therefore $n^3+2\sum_{d=1}^{n-1}d(n-d)=(4n^3-n)/3$.
\end{proof}

For example, when $n=2$ the parent exchange is $UU'=b_1^2+b_0b_2$. The sequence $\mathsf s_1,y,L,\mathsf s_1,R,y$, writing $L,R$ for the two old vertices, gives the normalized successor on $S$. In the order $o,(0,1),(1,0),(1,1),\mathsf f_0,\mathsf f_1,\mathsf f_2$ the spin seed has matrix and width
\[ B'=\left(\begin{array}{rrrr|rrr}
 0&2&1&-2&-1&0&0\\
 -1&0&0&1&0&0&-1\\
 -2&0&0&2&1&-2&0\\
 2&-2&-1&0&0&1&2
 \end{array}\right),\qquad D'=(1,1,4,2,2,2,1). \]

\subsection{The crystals and spectral parameters}\label{sec:even-proof}

\begin{proof}[Proof of Theorem~\ref{thm:even}]
\emph{The two parent patterns.}
For $r=n\ge2$ take $B'$ and $T=JP$ as above. Let $D_L,D_R$
be the two width gradings of $\mathcal G$. In the chart $q$ we
have $D_L-D_R=e_x-e_y$ by Lemma~\ref{lem:transfer}, so
$(D_L-D_R)J=0$. Thus $D'=D_LT=D_RT$ is integral.
It vanishes on the new exchange rows since
$T(B')^{\mathsf T}=J\widetilde B^{\mathsf T}P$ and $J$ takes
each merged row to its original row, or to twice the common row at $o$.

For every finite $i$, maximal raising of color $i$ fixes both pure tops, as does maximal lowering at zero. Apply \cite[Theorem~11.3]{Theta} to $q$ separately for each operator. The resulting monomials belong to a common chart reached from an adapted one without mutating any neighbor of the relevant frozen vertex. Hence the chart is still adapted. It contains $x,y$ since each is a variable and a monomial there. By \cite[Theorem~6.2]{CL} there is a path from $q$ fixing both. It descends to a path for $B'$, giving a sink for each finite color and a source for zero. By Lemma~\ref{lem:spin-red} and \cite[Lemma~1.5]{Theta} the opposite signs are also reachable. The mutation paths lift by Lemma~\ref{lem:spin-merge} with the same sign at the frozen vertex, omitting any terminal relabeling.

For $r<n$ use a single translated $C_n^{(1)}$ seed at $r$ in the word chart of \cite[\S2.1]{KR}. In standard coordinates for $C_n$, the $r$th fundamental coweight $\eta_r$ lies in the coroot lattice, so $\pi=1$, all pairs are self-pairs and the framing vertex $\tau$ is mutable. Take $T$ diagonal with entry one at each occurrence of $n$, including the frozen occurrence, and two elsewhere, including at $\tau$. For the parent matrix $B$ and width $D$ set
\[ B'=TBT^{-1},\qquad d'_u=d_u T_{uu}^2/2,\qquad D'=D\circ T/2. \]
Only rows of letter $n$ could have nonintegral entries.
In the notation of \cite[Corollary~4.18 and \S2.5]{KR} the left
symmetrizer at $\tau$ is $\delta_\tau=2$, so our right
symmetrizer is $d_\tau=d_0/\delta_\tau=1$.
Skew-symmetrizability therefore makes the entries of these rows
at short vertices and at $\tau$ even. The letters $0,n$
are nonadjacent, so their mutual entries vanish by \cite[(1.3)]{KR}.
Positive diagonal conjugation preserves rank, sinks, sources and
reddening, using the same scales on principal copies.

In both cases the boundary symmetrizers are $(4,2,\ldots,2,1)$. Full row rank gives a rational compatible form as in Section~\ref{sec:action}. The frozen widths are $m_i$ since they were $(1,1)$ in $\mathcal G$ and two in the single parent.

\emph{Exact pairs and string lengths.}
In either parent write $f_i$ for the frozen vertex of color $i$. Both parents have self-pairs. Let $M_i,N_i$ and $M'_i,N'_i$ be the parent and new boundary monomials. Reading their exponents in the respective sink and source charts gives
\begin{equation}\label{eq:spin-scale}
 T\op{co}(M'_i)=m_i\op{co}(M_i),\qquad Tg(N'_i)=m_i g(N_i).
\end{equation}
In the spin construction the frozen row keeps one of its two equal entries at the merge, and $J$ restores both. The column scales cancel in $T$. Tropical mutation transports both identities, also with $g$ and $\op{co}$ interchanged. By parent exactness their sum is $T(\op{co}(M'_i)+g(N'_i))=2m_i e_{f_i}=T(2e_{f_i})$. Injectivity of $T$ gives exactness. In an $i$-sink, for $i\ne j$ the frozen coordinate gives
\[ -m_i c'_{ij}=m_i g(M'_j)_{f_i}=m_j g(M_j)_{f_i}=-m_j c_{ij}. \]
Thus the boundary Cartan matrix is the required one.

In each lifted source chart the corresponding frozen coordinate is
multiplied by $m_i$. The source inequalities thus identify the
regular points with the regular parent points in the image of $T$.
The sink coordinate gives $\eps_i(Tg)=m_i\eps'_i(g)$.
The gradings $\wt'_i$ and $\wt_i\circ T/m_i$ vanish on the new rows.
Both take value $c'_{ij}$ on $g(M'_j)-e_{f_j}$ by \eqref{eq:spin-scale}
and vanish on the frozen variables by the self-pair property.
Modulo the rows the degree space has dimension $n+1$. The finite
shifts are independent by the finite Cartan matrix and have width
zero, whereas $e_{f_0}$ has positive width. On this rational basis
the gradings agree. Hence $\varphi_i(Tg)=m_i\varphi'_i(g)$.
The sink formula and its partial inverse identify one step with
$m_i$ parent steps.

\emph{The top component.}
Maximal raises preserve the image lattice on regular points and reach the parent top by Lemma~\ref{lem:orbit}. For $r<n$ this top has $g$-vector $D(Tg)e_\tau$, so $T_{\tau\tau}=2$ implies $2\mid D(Tg)$. Applying this to chart variables proves integrality of $D'$ on the whole lattice. For $r=n$ the tensor of tops in widths $(s,s)$ has degree $s(e_x+e_y)=T(se_o)$ by Lemma~\ref{lem:common}. Thus the regular points of width $s$ form precisely the component of the top for steps of sizes $m_i$ in
\[ B_{C_n^{(1)}}^{r,2s}\quad(r<n),\qquad B_{C_n^{(1)}}^{n,s}\otimes B_{C_n^{(1)}}^{n,s}\quad(r=n). \]
Indeed every available step of that size in either direction stays in the image, and every point in the image reaches the top.

Let $B_A^{r,s}$ be a rectangle of type $A_{2n-1}^{(1)}$.
By \cite[\S2.4, Proposition~2.3 and (2.5a)]{OSS} the corresponding
parent crystal embeds in $B_A^{r,2s}\otimes B_A^{2n-r,2s}$
with multiplicities $(2,1,\ldots,1,2)$ on $0,\ldots,n$.
In particular each spin factor contributes one rectangle of width $2s$.
Interior colors act at the commuting vertices $i,2n-i$, and $0,n$
are fixed. The embeddings are \emph{aligned}, meaning that the two
string lengths at every vertex above $i$ scale by the same multiplicity
as the operators. This also holds for tensor products.

Our numbering is the $A_{2n}^{(2)\dagger}$ convention of \cite{OSS}. By \cite[\S2.6 and Theorem~5.9]{KR} the desired crystal embeds in $B_A^{r,s}\otimes B_A^{2n-r,s}$ with multiplicities $(2,1,\ldots,1,1)$, including two identical rectangles for $r=n$. Double the widths by \cite[Theorem~4.2]{Oka}, using the combinatorial $R$-matrix if needed to match the order. The multiplicities become $(4,2,\ldots,2,2)$, just those of the parent after taking the steps $m_i$. Alignment gives closure under these steps and their inverses. Both connected images contain the tensor of the two tops, so they coincide. This proves the crystal assertion and the top weight $s\eta_r$, with the KR character by \cite[Theorem~5.9]{KR}.

\emph{Rank one.} Take one mutable variable $u$ with exchange $uu'=a^2+b$. The frozen variables $a,b$ have colors $1,0$, respectively. This is the symmetric two-by-two determinant relation, cf.~\cite[Corollary~5.3]{Ye}. In the order $u,a,b$ use the row $(0,2,-1)$, symmetrizers $(2,1,4)$ and widths $(1,1,2)$. A single mutation reddens the seed. The sink and source charts give the exact self-pairs
\[ (M_1,N_1)=(u,u'),\qquad (M_0,N_0)=((u')^2,u^2). \]
The source inequalities give precisely the monomials $u^p(u')^q a^l b^c$ with nonnegative exponents and $pq=0$. Indeed in a chart with nonnegative mutable coordinate both frozen coordinates equal their source coordinates by tropical mutation. In colors $1,0$ the coroot weights of this monomial are $2(p-q),q-p$, respectively.

In width $s=p+q+l+2c$ send this monomial to $X^A Y^B Z^c$, where $A=2p+l$, $B=2q+l$. This is a bijection with the monomials satisfying $A+B+4c=2s$ in \cite[\S2.6.1]{KR}. The two charts give $(\eps_1,\varphi_1)=(B,A)$ and $(\eps_0,\varphi_0)=(p+c,q+c)$. Finite lowering replaces $(A,B)$ by $(A-1,B+1)$ when $A>0$. In the $u'$-chart the coordinates in order $u',a,b$ are $(q-p,l,p+c)$. Affine lowering adds $(-2,0,1)$ when $q+c>0$. Thus the changes in $(A,B,c)$ are
\[ (0,-4,1)\quad(q\ge2),\qquad (2,-2,0)\quad(q=1),\qquad (4,0,-1)\quad(q=0,\ c>0). \]
These are exactly the three cases of the affine rule in \cite[\S2.6.1]{KR}, proving the assertion by \cite[Theorem~5.9]{KR}.

\emph{Spectral parameters.}
In all cases the unit top has affine coroot coordinate $-1$. One raise in color zero changes the sign of $\epsilon_1$ in its weight. Maximal raises of colors $1,\ldots,n,n-1,\ldots,1$ restore the top. Thus the extremal word uses a single affine step. The proof of Proposition~\ref{prop:cancel} gives displacement $A_p$ and $L_{pq}=2\delta_{pq}$, since $d_0=4$ and the frozen width at zero is two. In particular $L_{pp}=2$ even at the spin node, where $d_n=1$.

Our node $r$ is $n-r$ in \cite[\S2.4, Proposition~3.7 and Definition~3.18]{Her}, with quantum parameter $v^2$ there. A linear factor of a Drinfeld polynomial contributes $\eta_r$ to the finite top, including $2\omega_n$ at $n$, and rotation by $z$ multiplies its center by $z$. The width-one top constituent is therefore fundamental and exhausts the dimension by the crystal calculation. Its extremal scalar fixes its center $b_r$ as in Lemma~\ref{lem:pure}. Multiplying $s$ unit tops at $p$ gives the parameters
\[ b_r\chi(A_p)v^{2(s-1-2j)},\qquad 0\le j<s . \]
In increasing order of the exponents their ratio is $v^4$, as required for a single KR string by \cite[Definition~3.18]{Her}. Its simple constituent again exhausts the dimension. The proof of Theorem~\ref{thm:module} applies with exponent $2\Delta_j$ at every node. For the single-factor normalization, $\eta_r$ replaces $\omega_r$ in the degree lattice. Section~\ref{sec:forms} uses only the extremal weights, the simple crystal and the seed hypotheses, with $\eta_r$ in place of $\omega_r$.

\emph{Support.} In width one the finite $B_n$-module is $\bigwedge^r\CC^{2n+1}$ by \cite[Theorem~5.9 and the discussion following its proof]{KR}. Hence it is simple as a loop module. By \cite[Lemma~8.7]{Theta} it is a tensor product of evaluation modules. An ambient fundamental weight at $j$ restricts to $\eta_{\min(j,2n+1-j)}$. Since these $\eta_i$ are independent and the highest weight is $\eta_r$, exactly one fundamental factor occurs. Choose the branch $a$ for which the lift is $r$.

For $1\le i<n$ use the sum of the two pinned simple generators, and at $n$ use $\sqrt2$ times the sum. On the highest wedge the affine raise moves the first basis vector to the last position, with coefficient $(-1)^{r-1}a$. Each finite maximal divided power on the return path has coefficient one. The moves at $1\le i<n$ use disjoint adjacent pairs, and at $n$ the two factors of $\sqrt2$ cancel the factorial in $E_n^{(2)}$. The extremal scalar is one by Proposition~\ref{prop:middle}, so $a=(-1)^{r-1}$. Changing branch interchanges the lifts.

The transpose through $\rho$ preserves this evaluation module, and the comparison in Section~\ref{sec:kr-support} identifies it with the opposition-twisted dual. From $s$ copies of width one, transposed multiplication takes the generator of the width-$s$ dual to the tensor of the generators by Lemma~\ref{lem:common}. The image contains the simple Cartan summand on the cover. This summand already has the full KR dimension by \cite[Theorem~8.1]{Her}, since the covering type is $A$. Thus the single-factor dual is an evaluation module in every width. Theorem~\ref{th:fusion} at the common branch and the generator calculation in Theorem~\ref{thm:fusion} prove the local fusion formula.
\end{proof}

Proposition~\ref{cor:rank} and Theorem~\ref{thm:cut-det} apply here. All local modules have covering type $A$ at one support. Changing the branch exchanges $r$ with $2n+1-r$, and the denominator calculation uses only ordinary fusion on the cover. A collision requires $Z^2=1$, so the only possible zeros are $1,-1$.

In this numbering the affine node has comark two. The global fusion identification in Theorem~\ref{thm:global} uses the current algebra of \cite[\S1]{XM}, which chooses the other end in this type. We compare the two filtrations directly.

\begin{corollary}\label{cor:even-equality}
For the seeds of Theorem~\ref{thm:even} we have $F=I$ if and only if $\sum_p s_p\le1$.
\end{corollary}
\begin{proof}
Both filtrations are trivial at width zero. Count position $p$ as $s_p$ columns of height $\widehat r_p$. A single column is an irreducible $B_n$-module in degree zero. For at least two columns, $I_0T$ is the simple covering module of highest weight $\sum_p s_p\omega_{\widehat r_p}$. We show that it restricts reducibly, whereas $F_0T$ is its highest $B_n$-summand.

Choose two columns of heights $i,j$. By dualizing both wedges, replacing the heights by $2n+1-i,2n+1-j$ if necessary, we may suppose $i+j\le 2n+1$. On the Cartan summand of $\bigwedge^i U\otimes\bigwedge^j U$, where $U=\CC^{2n+1}$, contract one entry from each wedge using the invariant symmetric form. In a basis with antidiagonal form this kills the tensor of the two initial wedges. On the corresponding wedges of an orthonormal basis it gives a nonzero sum of distinct basis tensors. Both tensors are in the Cartan summand since a change of basis carries one to the other. The kernel is therefore nonzero and proper. Duality preserves reducibility, and reducibility persists on adjoining the remaining columns by Cartan multiplication as in the proof of Theorem~\ref{thm:global}.
\end{proof}

\section{The upper cluster algebra}\label{sec:upper}

We prove Theorem~\ref{main:cut} by translating the fusion relations
into degree bounds on matrix coefficients. The bounds lost at a cut
give exactly the common prime divisors of the joining variables.

We include the seeds of Theorem~\ref{thm:even}. In that case take $k_h$ from the primitive comarks $(2,\ldots,2,1)$ and $t_r=1$, so the frozen widths are again $k_h t_r$. We use only the local presentation on the cover.

\begin{corollary}\label{thm:upper}
Under the seed hypotheses, some chart of the full amalgamation admits a linear functional strictly positive on every mutable exchange row. In particular $\up(\Sigma)=\midalg(\Sigma)$ over $\CC$, with the original frozen variables kept polynomial.
\end{corollary}
\begin{proof}
The extension in Lemma~\ref{lem:row} has full row rank and adds one column per join. Thus the space of exchange gradings on the original seed has dimension at most $|I|+m-1$. The $m$ widths and $|I|-1$ finite coroot gradings form a basis. Indeed, evaluating a relation on the finite raising shifts gives a relation among the rows of the finite Cartan matrix. Its coefficients vanish. Evaluating on the pure unit tops then gives zero for each width coefficient.

For a single factor the mutable rows are independent. For a gluing let $B$ be the full matrix in the common cluster of pure tops from Lemma~\ref{lem:common}, and $D$ its right symmetrizer. Suppose $u^{\mathsf T}B=0$ with $u\ge0$ and zero frozen entries. Since $BD$ is skew-symmetric, $BDu=0$. Thus $Du$ is a grading annihilated also by the frozen rows. This property persists under mutation, since the grading transforms by the inverse column operation and its frozen entries remain zero.

In each sink chart the corresponding frozen row now implies that the raising shift has degree zero. Hence $Du$ is a combination of widths alone. Its coefficients are nonnegative by evaluation on the pure tops. Each surviving frozen variable has positive width in every position and degree zero for $Du$. Thus all coefficients vanish, so $u=0$. The convex hull of the mutable rows therefore excludes zero. Strict separation gives the desired functional. The basis assertion follows from reddening and \cite[Proposition~1.3]{Theta}.
\end{proof}

\subsection{Regular functions on a jet group}
Let $M$ be the classical middle algebra, now identified with the upper cluster algebra. Fix a seed. Its variables lie in finite-dimensional width components, so by Theorem~\ref{thm:fusion} some $D>m$ makes the ideal $(t^e-1)^D(t^e+1)^D\mathfrak l$ act trivially on them. The quotient rule then gives trivial action on the entire seed field. Choose $D$ large enough for every sublist as well.

Let $G_{\rm sc}$ be the simply connected group with Lie algebra $\mathfrak a$. With $u=t-\mathsf a_c$ at each sign, form the \emph{jet group}
\[ J=\prod_{c=\pm1} G_{\rm sc}(\CC[u]/(u^D)). \]
Interpolation in $t^e$ and expansion at the chosen branches identify its Lie algebra with the quotient by this ideal. Each $\mathcal F_{\s}$ integrates to $J$. The action of the constants integrates by simple connectivity, and the positive modes raise local degree, so they exponentiate on the unipotent kernel.

Introduce indeterminates $T_1,\ldots,T_m$ to record widths. By \eqref{eq:cartan} we have a multiplicative injection
\begin{equation}\label{eq:coeff}
 M\longrightarrow\CC[J][T_1,\ldots,T_m],\qquad
 x\in M_{\s}\longmapsto F_x(g)T^{\s},\quad F_x(g)=x(gv_{\s}),
\end{equation}
where $v_{\s}$ is the cyclic generator and $M_{\s}=\mathcal F_{\s}^*$
as vector spaces. Cyclicity implies that the orbit of $v_{\s}$
spans $\mathcal F_{\s}$, proving injectivity.
A \emph{homogeneous fraction} $x$ is a quotient of two nonzero
homogeneous elements of $M$. Its width $\s$ is the difference of
their widths and may have negative entries. Its image is $F_xT^{\s}$
with $F_x\in\CC(J)$. We set $F_0=0$.

\begin{lemma}\label{lem:regular}
For every homogeneous fraction $x$ of width $\s$, the function $F_x$ satisfies the right highest weight and Cartan equations of Section~\ref{sec:pres} at each support, and $f_{i,j}F_x=0$ on the right for $j\geq |S_i|$. If a power of each affine simple raising derivation kills $x$, then $F_x$ is regular on $J$.
\end{lemma}
\begin{proof}
The right derivative by $X$ is the derivative of $F(g\exp(aX))$ at $a=0$. The equations hold for the matrix coefficients in \eqref{eq:coeff} by the defining relations on $v_{\s}$. They pass to fractions by the quotient rule, with subtraction of weights.

For an affine Chevalley generator $X$ the duality of Section~\ref{sec:kr-support} gives
\[ F_{Xx}(g)=\left.\frac{d}{da}\right|_{a=0} F_x\bigl(\exp(-a\iota(X))g\bigr), \]
first on $M$ and then on fractions. If $X$ is a simple raising operator and $X^N x=0$, the function $F_x(\exp(-a\iota(X))g)$ equals $\sum_{j<N}a^j F_{X^j x}(g)/j!$. This Taylor identity holds formally at $a=0$, hence as an identity of rational functions. All the derivatives are regular wherever $F_x$ is regular. Applying the same argument with $-a$ shows that the polar set is invariant under this one-parameter subgroup.

The positive Chevalley generators generate a Lie algebra containing $\bigoplus_{j>0} t^j\mathfrak a_j$ by the affine triangular decomposition. The same holds after applying $\iota$. For each residue class modulo $e$, choose a positive representative $j$. The modes $t^j\CC[t^e]\mathfrak a_j$ give arbitrary jets in that eigenspace at the two branches, since $t^j$ is a unit there and $t^e-c$ is a local parameter. Hence the images generate the entire jet Lie algebra. The corresponding one-parameter subgroups generate a Zariski dense subgroup of the connected group $J$. A nonempty invariant polar support would contain a dense orbit. Thus $F_x$ has no polar divisor and is regular by smoothness.
\end{proof}

\subsection{Repeated nodes}
Fix a covering vertex $i$ and a support $c$ with $a=|S_i|\ge2$. Write $\bar i$ for its image in $I_0$. Recall the lowest weight variables $\ell_p$ of Lemma~\ref{lem:common}.

For $p,q\in S_i$, the two lowest variables give the same functional on the common unit-width cyclic module. Both take value one on the generator and vanish on all other weights. Hence
\begin{equation}\label{eq:low-ratio}
 F_{\ell_p}=F_{\ell_q},\qquad \ell_q/\ell_p\longmapsto T_q/T_p
\end{equation}
under \eqref{eq:coeff}. Write $f_j=f_{i,j}$.

\begin{lemma}\label{lem:current-kernel}
Let $x_h$ be a frozen variable with width $\s$ and write $n=k_h t_{\bar i}$ for its common width at the positions of $S_i$. Then $x_h$ is nonzero on the cyclic submodule generated by $f_{a-1}^{\,n}v_{\s}$.
\end{lemma}
\begin{proof}
The common width follows from Section~\ref{sec:recognition} and Theorem~\ref{thm:even}, since the partner permutations preserve the comarks \cite[Lemma~6.1]{CT}. For distinct $p,q\in S_i$ set $\s'=\s+\ee_p-\ee_q$. Lemma~\ref{lem:transfer} applied to $\s'$ gives a quotient $\mathcal F_{\s}\to\mathcal F_{\s'}$. In \eqref{eq:naoi} the sum of minima drops from $an$ to $an-1$ for $r=n$ and stays unchanged for all other $r$. The kernel is therefore generated by
\[ R_{i;n,(a-1)n}v_{\s}=f_{a-1}^{\,n}v_{\s}. \]
Indeed, every other summand contains a mode of index at least $a$, which commutes with the others and kills $v_{\s}$.

If $x_h$ vanished on the kernel, Lemma~\ref{lem:transfer} would
give $(\ell_p/\ell_q)x_h\in M_{\s'}$. After mutation at $\ell_q$
in the cluster of Lemma~\ref{lem:common}, this quotient is a Laurent
monomial divided by the exchange binomial. Since the exchange row
is nonzero, the binomial is a nonunit and the quotient is not Laurent.
\end{proof}

For $0\le d\le a$ and $0\ne F\in\CC[J]$ define
\[ D_d(F)=\deg_z F\left(g\exp\left(y\sum_{j=0}^{a-1}z^{j+1-d} f_j\right)\right), \]
where $y,z$ are independent indeterminates and the degree is the largest Laurent exponent of $z$ over $\CC(J)[y]$. The commuting nilpotent directions give a polynomial in $y$. Its constant term $F(g)$ shows that $D_d(F)\ge0$. Also $D_d$ is additive under multiplication. Arrange the widths at $S_i$ in order $b_1\geq\cdots\geq b_a$.

\begin{lemma}\label{lem:sharp}
For $0\ne x\in M_{\s}$ we have $D_d(F_x)\leq\sum_{j>d} b_j$ for all $0\le d\le a$. Every frozen variable attains equality for every $d$.
\end{lemma}
\begin{proof}
For $r>0$, the coefficient of $y^r z^{r+k-dr}$ in the defining expansion is $R_{i;r,k}F_x/r!$ with right differentiation. Modes of index at least $a$ commute with the others and kill the generator, so we can omit them. Relation \eqref{eq:naoi} bounds the degree by
\[ \max_{r\geq0}\left(\sum_j\min(r,b_j)-dr\right)=\sum_{j>d}b_j. \]
The maximum is attained at $r=b_{d+1}$ for $d<a$, and at $r=0$ for $d=a$.

For $x_h$ as in Lemma~\ref{lem:current-kernel}, the function $x_h(g f_{a-1}^{\,n}v_{\s})$ is not identically zero, since the $J$-span of $f_{a-1}^{\,n}v_{\s}$ is the indicated cyclic submodule. Thus the coefficient of $y^n z^{(a-d)n}$ gives equality for each $d$.
\end{proof}

\begin{lemma}\label{lem:current-membership}
A homogeneous fraction $x$ belongs to $M$ if and only if $F_x$ is regular on $J$ and for every $i,c$ with $a=|S_i|\ge2$ one has
\[ D_d(F_x)\leq \sum_{j>d} b_j\qquad(0\le d\le a), \]
where $b_1\ge\cdots\ge b_a$ are the widths of $x$ at $S_i$, initially allowed to have either sign.
\end{lemma}
\begin{proof}
Necessity follows from \eqref{eq:coeff} and Lemma~\ref{lem:sharp}. Conversely, for $a\ge2$ take $d=a-1$ to obtain $b_a\ge0$. By Lemma~\ref{lem:regular} the modes of index at least $a$ vanish. Whenever $R_{i;r,k}F_x\ne0$, the coefficient of $y^r z^{r+k-dr}$ is nonzero for every $d$, so
\[ r+k\leq\min_{0\leq d\leq a}\left(dr+\sum_{j>d}b_j\right)=\sum_j\min(r,b_j). \]
The minimum is attained when $d$ is the number of $b_j>r$. This proves all the right equations \eqref{eq:naoi}.

For $a=1$ all positive modes of this color already kill $F_x$ by Lemma~\ref{lem:regular}. Regularity places it in a finite-dimensional module under right translations for the constant $\mathfrak{sl}_2$. Its highest weight $b_1$ is nonnegative and $f_0^{b_1+1}F_x=0$, as required. For $a=0$ all the modes kill $F_x$.

We now have $\s\geq0$ and the entire defining presentation at every support. The assignment $v_{\s}\mapsto F_x$ therefore extends to a surjection from $\mathcal F_{\s}$ to the submodule generated by $F_x$ under right translations. It intertwines the $J$-actions by connectedness. Composing with evaluation at the identity gives a functional $\ell$ with $F_x(g)=\ell(gv_{\s})$. The injection \eqref{eq:coeff} on fractions yields $x\in M_{\s}$.
\end{proof}

\subsection{Common prime divisors at a cut}\label{sec:cut}

Cut the list into a nonempty prefix $L$ and a nonempty suffix $R$. Let $A=\up(\Sigma)=M$ and $K_0=\op{Frac}A$. From now on $x_h$ denotes the frozen variable of color $h\in I$ in the \emph{prefix}. It is mutable in the full seed. We call a height-one prime of $A$ containing all the $x_h$ a \emph{missing divisor}. It disappears in each localization defining $\mathcal N=\bigcap_{h\in I}A[x_h^{-1}]$.

Group positions by $(c_{r_p},\widehat r_p)$, equivalently by the original node $r_p$. For a group $P=S_i$ of size $a\ge2$, let $P_L=P\cap L$, $P_R=P\cap R$. Each $S\subseteq P$ gives a valuation $v_{P,S}$ on $K_0$ with valuation ring $V_{P,S}$. On homogeneous fractions it is given by
\begin{equation}\label{eq:cut-order}
 v_{P,S}(x)=\sum_{p\in S}s_p-D_{a-|S|}(F_x),
\end{equation}
where the degree of a rational function is the numerator degree minus the denominator degree.

\begin{theorem}\label{thm:kr-divisors}
The normalized orders at the missing divisors are exactly the $v_{P,S}$ with
\begin{equation}\label{eq:cut-subsets}
 S\cap P_L\ne\varnothing,\qquad P_R\setminus S\ne\varnothing .
\end{equation}
For every group $P$ of size at least two at a covering vertex
$i$, every $S\subseteq P$ and every affine color $h$, we have,
with $k_h$ the comark of the original diagram,
\[ v_{P,S}(x_h)=k_h t_{\bar i}\min\{|S\cap P_L|,\ |P_R\setminus S|\}. \]
In particular there are $\sum_P(2^{|P_L|}-1)(2^{|P_R|}-1)$ missing divisors. We have
\[ A=\mathcal N\cap\bigcap_{(P,S)\,\text{as in \eqref{eq:cut-subsets}}} V_{P,S}, \]
and every listed valuation is necessary. Thus $A=\mathcal N$ exactly when no finite node occurs on both sides of the cut.
\end{theorem}

\begin{proof}
\emph{The current inequalities.}
To define $v_{P,S}$ on the whole field, translate $g$ in \eqref{eq:coeff} on the right as in the definition of $D_{a-|S|}$ and replace $T_p$ by $z^{-1}T_p$ for $p\in S$. Both changes are invertible over $\CC(y,z)$. The order at $z=\infty$ after these changes gives \eqref{eq:cut-order}. Distinct widths have distinct $T$-monomials, so the value on a finite sum of distinct widths is the minimum of their values.

For $|S|=a-d$, the least possible sum in \eqref{eq:cut-order} is the sum of the $a-d$ smallest widths. By Lemma~\ref{lem:current-membership}, a homogeneous fraction with regular coefficient on $J$ belongs to $A$ precisely when $v_{P,S}$ is nonnegative for every group and every subset. The same criterion holds for finite sums of such fractions of distinct widths.

Each localization defining $\mathcal N$ is graded, and the grading in \eqref{eq:coeff} identifies their homogeneous components in the common field. For each simple raise choose $h$ different from its color. The raise is locally nilpotent on $A$ and kills $x_h$, hence is locally nilpotent on $A[x_h^{-1}]$. Lemma~\ref{lem:regular} therefore gives regular coefficients for the homogeneous components of every element of $\mathcal N$.

\emph{Frozen variables of sublists.}
For any sublist, extending widths by zero identifies its algebra with the corresponding width spaces in $A$. Indeed, this operation leaves the cyclic presentation of Section~\ref{sec:pres} unchanged and respects multiplication by Theorem~\ref{thm:fusion}. We use the same jet group in \eqref{eq:coeff} for both lists.

For the prefix we compare this embedding with the inclusion by
polynomial freezing \cite[Theorem~2.11]{CT}. The latter preserves
widths by the shear and intertwines each raising derivation
$\mathcal D_i$. Indeed, in paired sink charts the exchange
relation of Section~\ref{sec:end-join} reads
\[ x_i x_i' X^{D_i}=X^{b+C_i}+f_i M_i^L. \]
Applying $\mathcal D_i=x_i'X^{D_i}\partial_{f_i}$ gives
$\mathcal D_i x_i=M_i^L$, even when $D_i\ne0$.
The other left variables are fixed. These raises generate the jet
Lie algebra by the proof of Lemma~\ref{lem:regular}. In each width
the inclusion is an isomorphism onto the corresponding component by
equality of dimensions. Its transpose carries one cyclic vector to
a nonzero multiple of the other, since both are supported on the
one-dimensional lowest weight space. Hence the two embeddings agree
up to a scalar in each width.

Let $X$ be the image of the frozen variable of color $h$ in any
nonempty sublist under the embedding by extension of widths by zero.
Suppose the sublist contains $l$ positions of $P$. The width of
$X$ at each of these positions is $b=k_h t_{\bar i}$, since the
partner permutations preserve comarks \cite[Lemma~6.1]{CT}.
We claim that
\[ D_d(F_X)=b\max(l-d,0). \]
For $d\ge l$ this follows from the degree bound and the constant
term. For $0<d<l$ apply the equality in Lemma~\ref{lem:sharp} to
the frozen variable in the sublist. In the full list the additional
modes of index at least $l$ commute with the others and kill the
generator. Finally, for $d=0$ and $l>0$, the coefficient of
$y^{bl}z^{bl}$ is a nonzero scalar times $X(g f_{i,0}^{bl}v_{\s})$,
where $\s$ is the width of $X$. The vector $f_{i,0}^{bl}v_{\s}$
is a nonzero multiple of a Weyl translate of the generator under the
constant group at $c$. Its $J$-orbit spans the module, so this
coefficient is nonzero.

For the prefix take $l=|P_L|$ and $d=a-|S|$. Since $l-d=|S\cap P_L|-|P_R\setminus S|$, subtraction in \eqref{eq:cut-order} gives the stated minimum. When it is zero, $v_{P,S}$ is nonnegative on every $A[x_h^{-1}]$. This proves the intersection formula.

\emph{A simple pole at one divisor.}
Fix $P,S$ satisfying \eqref{eq:cut-subsets}. For every position $p$ and every nonempty proper subset $B$ of $P$, we have $v_{P,B}(\ell_p)=\mathbf 1_{p\in B}$.
Indeed, if $p\in P$, the positive modes of color $i$ kill the generator and the remaining exponent $1-(a-|B|)$ is nonpositive. If $p\notin P$, all the modes of this color at this support kill the generator by \eqref{eq:naoi}. Thus the values on the $\ell_p$ recover $B$, hence also its group, and the value group is $\ZZ$.

Fix a color $h_0$ and write $b=k_{h_0}t_{\bar i}$. For each $p\in P$, take the frozen variable of this color in the sublist $P\setminus\{p\}$. Let $X_p\in A$ be its image under the coefficient embedding with zero widths elsewhere. We use only this embedding, so no compatibility of the sublist chart with the full seed is needed. For $\varnothing\ne B\subsetneq P$ the degree computation with $l=a-1$ gives
\[ v_{P,B}(X_p)=b\bigl(|B\setminus\{p\}|-(|B|-1)\bigr)=b\,\mathbf 1_{p\notin B}. \]
Choose $r\in S\cap P_L$ and $q\in P_R\setminus S$. Set
\[ w_S=\frac{\ell_q}{\ell_r}\prod_{p\in P\setminus S}\ell_p\prod_{p\in S}X_p . \]
The ratio is $T_q/T_r$ by \eqref{eq:low-ratio}, so $w_S$ has regular coefficient on $J$. For every nonempty proper $B\subset P$ we obtain
\[ v_{P,B}(w_S)=\mathbf 1_{q\in B}-\mathbf 1_{r\in B}+|B\setminus S|+b|S\setminus B|. \]
At $B=S$ this value is $-1$. At every other such $B$, the last two terms contribute at least one, cancelling any pole of the ratio. For $B=\varnothing,P$ and for all other groups the ratio has value zero, and both products lie in $A$.

Thus $w_S$ fails exactly one current inequality, by one unit. Since $v_{P,S}(x_h)\ge1$ for every $h$, each $x_hw_S$ satisfies all the inequalities and has regular coefficient on $J$. Lemma~\ref{lem:current-membership} gives $x_hw_S\in A$ for all $h$. Hence $w_S\in\mathcal N$, proving that the inequality at $(P,S)$ is necessary.

\emph{Height one and completeness.}
Let $v=v_{P,S}$ and $\mathfrak p_v=\{x\in A:v(x)>0\}$, with $v(0)=+\infty$. By definition $A_{\mathfrak p_v}\subseteq V_{P,S}$. For the reverse inclusion take $a_0/b_0\in V_{P,S}$ with $a_0,b_0\in A$ and set $n=v(b_0)$. By the minimum rule every homogeneous summand of either element has value at least $n$. Multiplication by $w_S^n$ lowers that value by $n$, preserves regularity of the coefficient and decreases no other current valuation. Hence $a_0w_S^n,b_0w_S^n\in A$, and the new denominator has value zero. This proves equality. Since $V_{P,S}$ is a discrete valuation ring with value group $\ZZ$, the center has height one and normalized order $v$.

Conversely let $\mathfrak p$ be any height-one prime containing all $x_h$. Localization at $\mathfrak p$ commutes with finite intersections of $A$-submodules of $K_0$. Apply it to the intersection formula, expanding $\mathcal N$ as well. Each $A_{\mathfrak p}[x_h^{-1}]$ is $K_0$ since $A_{\mathfrak p}$ is a one-dimensional local domain. Each valuation ring with center different from $\mathfrak p$ also becomes $K_0$, since we invert an element of positive value from its center outside $\mathfrak p$. As $A_{\mathfrak p}\ne K_0$, one center must be $\mathfrak p$. Distinct normalized orders give distinct centers by the local ring equality. Counting the choices in \eqref{eq:cut-subsets} finishes the proof.
\end{proof}

\subsection{Generators and width spaces at a cut}\label{sec:ratios}

Although the number of missing divisors can grow exponentially in the size of a group, the number of generators needed to pass from $A$ to $\mathcal N$ grows at most quadratically. For $p\in P_L$ and $q\in P_R$ let $z_{pq}=\ell_q/\ell_p$. We include singleton groups $P$ and call $\sum_p s_p$ the \emph{total width} of $\s$.

\begin{theorem}\label{thm:ratios}
At every cut we have
\[ \mathcal N=A[z_{pq}:p\in L,\ q\in R,\ r_p=r_q]. \]
The minimum number of generators over $A$ is $\sum_P|P_L||P_R|$. The subalgebra of total width zero is the algebra of loop invariants in $\mathcal N$. It is generated over $\CC$ by the $z_{pq}$, with defining relations the $2\times2$ minors of each matrix $(z_{pq})_{p\in P_L,\,q\in P_R}$.

For $\s\in\ZZ^m$ the component $\mathcal N_{\s}$ is nonzero if and only if in every group $P$
\begin{equation}\label{eq:width-support}
 s_q\ge0\quad(q\in P_R),\qquad \sum_{q\in P_R}s_q\ \ge\ \sum_{p\in P_L}\max\{-s_p,0\}.
\end{equation}
For such a width make the following transfers within each group meeting both sides of the cut. Choose a right position $q$ of largest width and a left position $p$ of smallest width, choosing the smallest index in each tie. If $s_q>s_p$, transfer one unit from $q$ to $p$ and repeat. Stop when $s_q\le s_p$. Write $\s'$ for the final width and $z(\s)$ for the product of the $z_{pq}$ over the transfers. Then $\s'\ge0$ and
\[ \mathcal N_{\s}=z(\s) A_{\s'},\qquad (\mathcal N_{\s})^\vee\simeq\mathcal F_{\s'}. \]
\end{theorem}

\begin{proof}
By \eqref{eq:low-ratio} the image of $z_{pq}$ in \eqref{eq:coeff} is $T_q/T_p$. Its only negative values in \eqref{eq:cut-order} occur for subsets containing $p$ and omitting $q$, and are all $-1$. Theorem~\ref{thm:kr-divisors} gives $v_{P,S}(x_h)\ge1$ for each such subset and every $h$. Thus $x_hz_{pq}\in A$ by Lemma~\ref{lem:current-membership}, so $z_{pq}\in\mathcal N$. Since $F_{z_{pq}}=1$, the loop algebra kills $z_{pq}$.

\emph{Necessary inequalities.} Within each group list the right widths in nondecreasing order, followed by the left widths in nondecreasing order. Write $C_k$ for the sum of the first $k$ entries, with $C_0=0$. Condition \eqref{eq:width-support} says exactly that every $C_k$ is nonnegative. The smallest right entry, if present, tests the first condition. Among the sums that include all the right entries, the smallest also includes exactly the negative left entries, up to zeros.

Take $0\ne x\in\mathcal N_{\s}$. Its coefficient $F_x$ is regular by the proof of Theorem~\ref{thm:kr-divisors}. A singleton has nonnegative width by the constant $\mathfrak{sl}_2$ argument in Lemma~\ref{lem:current-membership}. In a group of size $a\ge2$, each initial subset of the ordered list either avoids $P_L$ or contains $P_R$. Every $x_h$ has value zero there by Theorem~\ref{thm:kr-divisors}. Since $x\in A[x_h^{-1}]$, we obtain
\begin{equation}\label{eq:prefix-bound}
 C_k\ge g(k):=D_{a-k}(F_x)\ge0\qquad(0\le k\le a).
\end{equation}
In particular \eqref{eq:width-support} holds. The lower bound $g$ is convex. Indeed, in the expansion defining $D_a$, replacing $y$ by $z^ky$ changes a term $y^r z^j$ to $y^r z^{j+kr}$. Distinct terms remain distinct, so $g$ is the maximum of the affine functions $j+kr$ over the nonzero coefficients.

\emph{Preservation under transfers.} Suppose the largest right entry $u$ exceeds the smallest left entry $v$. Let $i$ be the first index of $u$ on the right and $j$ the last index of $v$ on the left in the concatenated list. After one transfer and sorting each side again, precisely $C_i,\ldots,C_{j-1}$ decrease by one.

On $[i-1,j]$ the polygonal line through the partial sums has slope $u$ followed by slope $v$. It lies strictly above its chord at every interior index. By convexity and \eqref{eq:prefix-bound} the chord lies on or above the graph of $g$. Thus $C_k-1\ge g(k)$ for $i\le k<j$ by integrality. Dividing $x$ by $z_{pq}$ changes its width by $\ee_p-\ee_q$ and leaves $F_x$ unchanged. Hence \eqref{eq:prefix-bound} persists in every group.

Taking $g=0$ in this argument shows that the partial sums stay nonnegative for every initial width satisfying \eqref{eq:width-support}. The procedure terminates because the sum of all right widths decreases and stays nonnegative. The final list in each group is nondecreasing, so its smallest entry is nonnegative and $\s'\ge0$. In particular $z(\s)\ell_{\s'}$ is a nonzero element of $\mathcal N_{\s}$, proving sufficiency.

For the given $x$, the first $k$ entries now minimize the sum over all $k$-subsets. Hence \eqref{eq:prefix-bound} gives every current inequality for $x/z(\s)$. Lemma~\ref{lem:current-membership} yields $x/z(\s)\in A_{\s'}$. The reverse inclusion follows from $z(\s)\in\mathcal N$. Multiplication by $z(\s)$ intertwines the loop actions, so Theorem~\ref{thm:fusion} gives the dual assertion. Summing over widths proves generation.

\emph{Invariants and minimality.} Total width is therefore nonnegative on $\mathcal N$, and the part of degree zero is $\CC[z_{pq}]$ since $A_{\mathbf0}=\CC$. Conversely, a loop invariant has constant coefficient on $J$ in each width, by left translation and connectedness. The right Cartan equations then give $\sum_{p\in P}s_p=0$ for each group. This proves the invariant assertion.

Two monomials in the $T_q/T_p$ coincide precisely when their multiplicities at every left and right position agree. Within each group, any two pairings of these occurrences differ by successive interchanges of two right partners. Each interchange is a minor relation. Distinct Laurent monomials are linearly independent, proving the presentation over $\CC$.

Projection to total width zero maps $A$ to $\CC$, so any set of generators of $\mathcal N$ over $A$ must project to generators of the invariant algebra over $\CC$. Since the relations are quadratic, the cotangent space at the origin has dimension $\sum_P|P_L||P_R|$. This gives the asserted lower bound even for inhomogeneous generators.
\end{proof}

For four copies of one node, cut after the second. There are nine missing divisors and four generators $z_{13},z_{14},z_{23},z_{24}$. Starting from $(-1,0,2,3)$, transfer first from $4$ to $1$, then from $3$ to $1$, and finally from $4$ to $2$. This gives
\[ \mathcal N_{(-1,0,2,3)}=z_{14}z_{13}z_{24}\,A_{(1,1,1,1)}. \]
Reversing the roles of $3$ and $4$ in the last two transfers gives the same product by the relation $z_{13}z_{24}=z_{14}z_{23}$.

\section{Relative elementary divisors}\label{sec:smith}

The determinant in Section~\ref{sec:cut-det} measures vanishing as the relative spectral parameter $Z$ varies at $w=1$. We now keep $Z=1$ and vary $w$ near one. For the lattice inclusion of Theorem~\ref{thm:dual} we describe all successive kernels and express the first obstruction to lifting a kernel vector as a Poisson bracket.

Set $h=w-1$ and work over $\OO=\CC[w^{\pm1}]_{(w-1)}$. Let $\mathcal E$ be the tensor product of the individual theta forms over $\OO$, let $\mathcal D=Q_{\s,\A}\otimes_\A\OO$, and write $P:\mathcal E\to\mathcal D$ for the restriction of $\Psi_{\s}$. By Theorem~\ref{thm:dual} the transpose of $P$ identifies $\mathcal D^\tau$ with $U_{\OO}u_{\rm tens}\subseteq\mathcal E^\tau$, where $u_{\rm tens}$ evaluates on the tensor top. Transposition preserves the elementary divisors.

We may compute $P$ by multiplying pure components in the joined seed. Indeed, under the top-preserving identification, each pure factor of Lemma~\ref{lem:mult} has the same integral form as the corresponding individual module. By Theorem~\ref{thm:dual} at the two translation characters, the two transpose dual lattices are generated by the same top functional. Rotation multiplies each divided power by a Laurent unit. Using the lifts of Lemma~\ref{lem:common}, the product of the tops is the based top monomial times a power of $w$. Hence $P$ reduces to ordinary multiplication of the pure classical components.

\subsection{Successive kernels}
For an $\OO$-module $V$ write $V_0=V/hV$ and denote reduction by $[x]_0$. For $r\ge0$ define
\[ \mathcal K_r=\{[x]_0:Px\in h^r\mathcal D\},\qquad \mathcal R_r=\{[h^{-r}Px]_0:Px\in h^r\mathcal D\}, \]
where $x$ ranges over $\mathcal E$. The spaces $\mathcal K_r$ decrease from $\mathcal E_0$, with $\mathcal K_1=\ker P_0$. The spaces $\mathcal R_r$ increase from $\im P_0$, since replacing $x$ by $hx$ increases the order by one. We set $\mathcal R_{-1}=0$.

\begin{proposition}\label{prop:layers}
For every $r\ge0$ there is a canonical isomorphism of classical loop modules
\[ \mathcal K_r/\mathcal K_{r+1}\longrightarrow\mathcal R_r/\mathcal R_{r-1},\qquad [x]_0+\mathcal K_{r+1}\longmapsto [h^{-r}Px]_0+\mathcal R_{r-1}, \]
where we choose the lift $x$ so that $Px\in h^r\mathcal D$.
The common dimension is the multiplicity of the elementary divisor $h^r$. If $a_j=\dim_\CC\ker(P\bmod h^j)$, then $a_0=0$ and $\dim\mathcal K_j=a_j-a_{j-1}$ for $j\ge1$.
\end{proposition}
\begin{proof}
For $r=0$ the map is induced by $P_0$. For $r>0$ two lifts satisfying $Px\in h^r\mathcal D$ differ by $hy$ with $Py\in h^{r-1}\mathcal D$, so the difference of their images lies in $\mathcal R_{r-1}$. Conversely, if $[h^{-r}Px]_0$ belongs to $\mathcal R_{r-1}$, choose $y$ representing it at order $r-1$. Then $P(x-hy)\in h^{r+1}\mathcal D$. This proves injectivity, and surjectivity and equivariance follow from the definitions. A diagonal entry $h^e$ in Smith form contributes one to $\dim\mathcal K_j$ for $j\le e$, zero for $j>e$, and $\min(j,e)$ to $a_j$.
\end{proof}

Thus the Taylor coefficients of the ordered product determine all
multiplicities by linear algebra, weight by weight. The first equality
$a_j=a_{j-1}$ shows that all elementary divisors have order below $j$.

\subsection{The first derivative}
On the extended classical torus we use the Poisson bracket
\[ \{X^a,X^b\}=2N\Lambda(a,b)X^{a+b}. \]
This is the specialization of the quantum commutator divided by $h$. Let $\pi$ set the auxiliary variables equal to one in the classical algebra.

\begin{proposition}\label{prop:poisson}
For each classical theta function in a pure component, lift its $g$-vector to the extended seed. Given a tensor of basis elements, let $x_1,\ldots,x_m$ be the corresponding theta functions on the extension. Assign to this tensor the element
\[ \frac12\,\pi\left(\sum_{p<q}\{x_p,x_q\}\prod_{j\ne p,q}x_j\right). \]
Extend linearly, restrict to $\ker P_0$ and project to $\mathcal D_0/\im P_0$.
The resulting map is independent of the lifts. It is the composite
\[ \mathcal K_1\twoheadrightarrow\mathcal K_1/\mathcal K_2\xrightarrow{\sim}\mathcal R_1/\mathcal R_0\hookrightarrow\mathcal D_0/\im P_0, \]
where the isomorphism is that of Proposition~\ref{prop:layers} for $r=1$.
\end{proposition}
\begin{proof}
In fixed bases write $P=P_0+hP^{[1]}+O(h^2)$. By Proposition~\ref{prop:layers} we need $P^{[1]}$ on $\ker P_0$ modulo $\im P_0$. Basis changes reducing to the identity add a term $A P_0+P_0 B$, which induces the zero map from kernel to cokernel.

Choose theta representatives in the glued component. In based monomial coordinates their coefficients are invariant under $w\mapsto w^{-1}$, so their derivatives vanish at one. This applies to the target basis as well. The translation character on the target is trivial, so for every $w$ the projection on based monomials simply forgets the auxiliary exponent. Thus on $\ker P_0$ modulo $\im P_0$ it suffices to differentiate the scalar $w^{N\sum_{p<q}\Lambda(a_p,a_q)}$ in the ordered product of monomials of exponents $a_1,\ldots,a_m$. Differentiating and forgetting the auxiliary exponents gives the stated half-sum of brackets.

The twist of Section~\ref{sec:spectral} multiplies each tensor of homogeneous representatives by a scalar unit, hence is a diagonal change of source basis. Normalization at the top likewise gives a unit factor. Changing a lift by an auxiliary exponent $u$ multiplies the classical representative by $X^u$. By compatibility, $\Lambda(u,-)$ is constant on the support of each theta function, since differences of exponents are sums of exchange rows with integral coefficients. Thus the change in the formula after applying $\pi$ is a scalar multiple of the ordinary product, which vanishes in the cokernel.
\end{proof}

The order of the operations matters here. The bracket need not descend to the character quotient, since $\Lambda(z,-)$ in Lemma~\ref{lem:phase} can be nonzero.

\section{Two columns}\label{sec:columns}

For two columns in type $A$ we compute a single diagonal form over a Laurent ring in two variables. Varying the relative spectral parameter at $q=1$ gives the current filtration. Varying $q$ at relative parameter one gives the elementary divisors of $\Psi=\Psi_{(1,1)}$ in Theorem~\ref{thm:module}.

Take columns of heights $1\le k\le l<n$ for $\g=\mathfrak{sl}_n$. Here $q=v=w^N$. Write $[j]=\{1,\ldots,j\}$, $[0]=\varnothing$ and $\omega_0=\omega_n=0$. Index the column bases by subsets of $[n]$. For $1\le i<n$, $F_i$ replaces $i$ by $i+1$, and $F_0$ replaces $n$ by $1$. The $E_i$ reverse these moves. A move gives zero if the old letter is absent or the new one already present. We normalize each nonzero move to have coefficient one. This agrees with the seed modules, since every nontrivial string has length one and the maximal divided powers take upper global basis vectors to the opposite ends of their strings.

Rotate the second column by an indeterminate $Z$. Thus on this column $E_0$ acquires the factor $Z$ and $F_0$ the factor $Z^{-1}$.
Let $\mathcal T$ be the ordinary tensor form over $\mathcal R=\ZZ[q^{\pm1},Z^{\pm1}]$, with coproduct~\eqref{eq:cop}. The divided powers preserve $\mathcal T$ by the coproduct formula.
Let $u$ be the functional equal to one on $[k]\otimes[l]$ and zero on every other column tensor. The submodule of $\mathcal T^\tau$ generated by $u$ under the divided powers is the span of the functionals $uA$, where $A$ ranges over words in divided powers. Denote this span by $\mathcal C$.

\subsection{The highest weight lines}
Set $a=\min(k,n-l)$. For $0\le t\le a$ write $\lambda_t=\omega_{k-t}+\omega_{l+t}$ and $d_t=\dim V(\lambda_t)$. The exterior Pieri rule gives the multiplicity-free decomposition with these highest weights over $\QQ(q,Z)$. Define
\[ m_t=l-k+2t,\qquad r_t=(-q)^{-m_t},\qquad p_t(Z)=\prod_{j=1}^t(1-r_j/Z). \]
The factors of $p_t(Z)$ arise one at a time when we pass between consecutive highest weight lines.

We use a basis $(G_b)$ indexed by the finite tensor crystal. Its transition from column tensors is unitriangular, with integral Laurent corrections of strictly lower right weight. For $i\in I_0$ and $j=\eps_i(b)$ we have $E_i^{(j)}G_b=G_{\widetilde e_i^{\,j}b}$, and higher divided powers kill $G_b$.
Both properties follow from \cite[\S2.1, Theorem~4.1 and Corollary~7.2]{QT} for the finite amalgamation of Grassmannians.
To cover all heights uniformly, take columns of heights $k+1,l+1$ on $n+2$ letters.
Restrict to the sum of weight spaces where the letter $1$ occurs twice and $n+2$ is absent.
Both bases restrict to these spaces, and the colors $2,\ldots,n$ preserve them.
Deleting $1$ and decreasing every other letter by one gives the two properties on our tensor.

Let $D_t=[k-t]$ and $T_t=[l+t]\setminus D_t$.
The highest vertices for the finite colors are
$B_t=(D_t\cup\{l+1,\ldots,l+t\})\otimes[l]$.
Indeed the right column must be highest and the left column an
initial segment in each of $[l]$ and its complement.
Write $H_t=G_{B_t}$. For $1\le t\le a$ let $P_t=F_0F_{n-1}\cdots F_{l+t}F_1\cdots F_{k-t}$, with empty products interpreted as the identity.

\begin{lemma}\label{lem:column-step}
For $1\le t\le a$ we have
\begin{equation}\label{eq:step}
 P_tH_t=(1-r_t/Z)H_{t-1}.
\end{equation}
\end{lemma}
\begin{proof}
For disjoint sets $A,B$ let $\op{inv}(A,B)$ count the pairs $(i,j)\in A\times B$ with $i>j$. We first verify that
\[ H_t=\sum_{\substack{A\subseteq T_t\\ |A|=t}} (-q)^{\op{inv}(A,T_t\setminus A)-t(l-k+t)} (D_t\cup A)\otimes(D_t\cup(T_t\setminus A)). \]
In fact, whenever $i+1$ is on the left and $i$ on the right in $T_t$, interchanging them decreases the inversion count by one. Raising the original pair on the left contributes the scalar $q^{-1}$, so the two terms cancel under $E_i$. This accounts for all nonzero contributions. Thus the sum is a highest weight vector with coefficient one at $B_t$. The vector $H_t$ has the same coefficient by unitriangularity and is killed by all finite raising operators. The two vectors agree since the highest weight line is one-dimensional.

The vacancy at the smallest letter of $T_t$ moves back to $1$ in the column missing that letter, and the largest letter moves to $n$ in its own column. At each finite move the other column contains both or neither of the letters involved. Thus only placements of the two extreme letters in different columns contribute to the final $F_0$. When the largest is on the left, deleting the extreme letters decreases the inversion count by $m_t-1$, exactly the decrease of its maximum. The opposite placement gives the same resulting pair with $m_t-1$ fewer inversions before deletion and contributes a further factor $q^{-1}Z^{-1}$ from $F_0$. Since $(-q)^{1-m_t}q^{-1}=-r_t$, their sum proves \eqref{eq:step}.
\end{proof}

\begin{proposition}\label{prop:column-rank}
At $Z=r_s$, $1\le s\le a$, every $uA$ vanishes on $V(\lambda_t)$ for $t\ge s$. The specialized functionals therefore span a space of dimension at most $\sum_{t<s}d_t$ over $\QQ(q)$.
\end{proposition}
\begin{proof}
Use the normalized affine $R$-matrix to the reversed tensor over $\QQ(q,Z)$ \cite[Example~2.2.2]{KKK}. In reversed order the highest vectors are given by the same sum with $|A|=l-k+t$, normalized so that the term of maximal inversion number has coefficient one. The calculation of~\eqref{eq:step} gives $Z^{-1}(1-r_t Z)$, since the rotated column is now on the left. If $\rho_t$ is the scalar of the normalized map on these highest vectors, intertwining $P_t$ gives
\[ \rho_t Z^{-1}(1-r_t Z)=(1-r_t/Z)\rho_{t-1},\qquad \rho_0=1,\qquad \rho_t=\prod_{j=1}^t\frac{Z-r_j}{1-r_jZ}. \]
The finite intertwiners matching the highest vectors are independent of $Z$. Since $1-r_jr_s\ne0$ for $j,s\ge1$, the normalized map is regular at $Z=r_s$, with kernel the sum of the summands for $t\ge s$. This kernel is affine stable and has zero top projection, so every $uA$ annihilates it.
\end{proof}

\subsection{Diagonalization over the Laurent ring}
Although $\mathcal R$ is not a principal ideal domain, the rank bounds in Proposition~\ref{prop:column-rank} let us diagonalize the inclusion over $\mathcal R$.

\begin{theorem}\label{thm:smith}
There are $\mathcal R$-bases in which the inclusion $\mathcal C\hookrightarrow\mathcal T^\tau$ is diagonal with entries $p_t(Z)$ repeated $d_t$ times. On the finite weight space of weight $\mu$ the multiplicity is $\dim V(\lambda_t)_\mu$.
After setting $Z=1$ and $q=w^N$, the $p_t(1)$ are the invariant factors of $\Psi$ over $\A$. The multiplicity polynomial for their orders at $q=1$ is
\[ \sum_{t=0}^a d_t X^{\epsilon t},\qquad \epsilon=\begin{cases}1& k\equiv l\pmod 2,\\0& k\not\equiv l\pmod 2.\end{cases} \]
\end{theorem}

\begin{proof}
Make repeated passes through the finite colors in a fixed order, raising maximally at each step. Each pass increases the weight unless the vertex is already highest. Finiteness gives a common number of passes after which all vertices are highest. For each starting vertex $b$ record the raising lengths, including trailing zeros. Let $A_b$ be the product of divided powers acting in that order and $B_{t(b)}$ the final vertex. Given the initial weight, the sequence determines the final weight, hence its unique highest vertex. Reversing the path recovers $b$.

Form the matrix $W(Z)$ with rows $uP_1\cdots P_{t(b)}A_b$ in the chosen finite basis. Each row vanishes outside the weight of $b$. Within each weight order the vertices lexicographically by their sequences of raising lengths. At the first differing step a row kills every vector with a smaller sequence, while $A_b$ sends its own vector to $H_{t(b)}$. Thus $W(Z)$ is upper triangular with diagonal entries $p_{t(b)}(Z)$ by \eqref{eq:step}. The vertices with $t(b)=t$ form the crystal of $V(\lambda_t)$.

Append an arbitrary row $uA$ to $W(Z)$. We clear the square part by invertible operations, using the same pivots to clear the appended row. First clear the rows and columns of all unit pivots $p_0=1$. By triangularity, clearing a pivot at index $i$ changes the remaining square only at positions $(j,k)$ with $j<i<k$. Thus all other diagonal entries stay unchanged.

Suppose we have cleared all pivots $p_0,\ldots,p_{s-1}$ and every remaining entry is divisible by $p_{s-1}(Z)$. At $Z=r_s$ the cleared pivots are nonzero over $\QQ(q)$ and exhaust the rank bound of Proposition~\ref{prop:column-rank}. Every remaining entry vanishes there, including those in the appended row. Since $p_{s-1}(r_s)\ne0$, the quotients by $p_{s-1}(Z)$ also vanish. Evaluation at the Laurent unit $r_s$ has kernel $(Z-r_s)=(1-r_s/Z)$ in $\mathcal R$. Hence $p_s(Z)$ divides every remaining entry, and we can clear the pivots $p_s(Z)$ over $\mathcal R$.

The appended row reduces to zero without ever serving as a pivot. Thus the original rows span $\mathcal C$, and triangularity gives independence. Working within each weight gives the stated multiplicities. Each $p_t(1)$ is a nonzero Laurent polynomial in $q$, so the diagonal map stays injective at $Z=1$ and $q=w^N$. Theorem~\ref{thm:dual} identifies the specialized inclusion over $\A$ with the transpose of $\Psi$. The diagonal entries form a divisibility chain. Each factor $1-(-q)^{-m_j}$ has a simple zero at one for even $m_j$ and takes the value two for odd $m_j$.
\end{proof}

\subsection{The two filtrations for columns}\label{sec:column-filtrations}

Let $T=M_{(1,1)}^\vee$, with current filtration $F$ and internal grading $T=\bigoplus_{t\ge0}T[t]$ as in Section~\ref{sec:global}. Recall the increasing filtration $\mathcal R_r$ of $M_{(1,1)}$ from Section~\ref{sec:smith}.

\begin{corollary}\label{cor:columns-fusion}
For either parity of $l-k$, the graded pieces of the current filtration are
\[ \op{gr}_F^t T\simeq V(\lambda_t)\quad(0\le t\le a),\qquad \op{gr}_F^t T=0\quad(t>a) \]
as $\mathfrak{sl}_n$-modules. The filtration by orders of vanishing satisfies
\[ \mathcal R_r=\left(\bigoplus_{t>r}T[t]\right)^{\perp}\quad(r\ge0), \]
where the annihilator is taken in $M_{(1,1)}$.
\end{corollary}

\begin{proof}
First set $q=1$ and keep $Z$ variable. Write $\eta=(-1)^{l-k}=c_k/c_l$. The diagonalization of Theorem~\ref{thm:smith} specializes by invertible operations and $p_t(Z)$ becomes $(1-\eta/Z)^t$. The specialized rows span the cyclic module generated by the tensor top functional. At $q=1$ products of divided powers span the enveloping algebra. The anti-involutions used for the duals $\tau$ and $\dagger$ both map this algebra onto itself. Hence they give the same cyclic span of the top functional, although they act differently on loop degrees.

Write $Z=\eta(1+z)$ near the collision. The two columns are evaluation modules at $c_k$ and $Zc_l=c_k(1+z)$. In the coordinate $t-c_k$ the shifts are $0,zc_k$. Both factors are concentrated in internal degree zero, so Lemma~\ref{lem:rees} identifies the Smith exponents with the degrees of the fusion product. Since the graded fusion product is independent of the two distinct shifts, Theorem~\ref{thm:global} identifies it with $\op{gr}_F T$. The weight multiplicities in Theorem~\ref{thm:smith} give the first assertion.

Now set $Z=1$ and vary $q=w^N$. If the parities differ, multiplication is invertible at $q=1$ and $T=T[0]$, proving the second assertion. For equal parities the order of $p_t(1)$ at $w=1$ is $t$. By Theorem~\ref{thm:smith} and Proposition~\ref{prop:layers},
\[ \mathcal K_r/\mathcal K_{r+1}\simeq\mathcal R_r/\mathcal R_{r-1}\simeq V(\lambda_r)\qquad(0\le r\le a), \]
and $\mathcal K_{a+1}=0$. Here the two columns have the same center, so $F$ is the filtration by internal degree. Each $T[t]$ is therefore $V(\lambda_t)$. Duality twisted by opposition preserves its highest weight. The Pieri decomposition is multiplicity free, so the two submodules $\mathcal R_r$ and $(\bigoplus_{t>r}T[t])^\perp$ both consist of the summands $V(\lambda_t)$ for $t\le r$ and must coincide.
\end{proof}

This proves Theorem~\ref{main:columns}. For equal parities we also have $\mathcal K_r=\bigoplus_{t\ge r}V(\lambda_t)$ in $\mathcal E_0$. In particular the map of Proposition~\ref{prop:poisson} has kernel $\mathcal K_2$ on $\ker P_0$ and identifies $V(\lambda_1)$ with $\mathcal R_1/\mathcal R_0$.

\begin{example}[Two different column heights]
For $\operatorname{Gr}(2,6)$ and $\operatorname{Gr}(3,6)$ the limiting points are distinct. The invariant factors and their multiplicities are
\[ 1\quad(210),\qquad 1+q^{-3}\quad(84),\qquad (1+q^{-3})(1+q^{-5})\quad(6). \]
All three are units in $\OO$, giving rank $300$ at $q=1$. Only the first is a unit in $\A$.
Both local modules are concentrated in degree zero. For the filtration by total current degree, Corollary~\ref{cor:columns-fusion} gives
\[ \op{ch}_x\op{gr}_F M_{(1,1)}^\vee =\op{ch}V(\omega_2+\omega_3)+x\op{ch}V(\omega_1+\omega_4)+x^2\op{ch}V(\omega_5). \]
The graded dimension is $210+84x+6x^2$. Its first moment is $96$, so Theorem~\ref{thm:cut-det} gives $\prod_\mu D_\mu^{\rm cl}(Z)=(1+Z)^{96}$.

Theorem~\ref{thm:kr-divisors} gives $A=\mathcal N$ since the two nodes are different. This recovers the absence of a common prime divisor in the mixed Grassmannian example of \cite[\S7.2]{CT}. There the cyclic column substitution intertwines the six raising derivations and identifies $A$ with the ordinary tensor product. The opposite signs acquired by columns of heights two and three on a full turn make that substitution invertible.
\end{example}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT pro 6.0 and 6.2 Astra to explore proof arguments and draft the paper, and 6.3 Astra to revise the exposition. 
The authors take full responsibility for the mathematical content.

\addtocontents{toc}{\protect\addvspace{12pt plus 2pt}}
\bibliographystyle{amsplain}

\end{document}